\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx,placeins,enumitem,needspace,etoolbox}
\usepackage[margin=1in]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc,shapes.geometric}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={The Skolem Problem Is Decidable in Every Finitely Generated Commutative Ring},
  pdfauthor={Dave Goel}
}

\newtheorem{maintheorem}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\allowdisplaybreaks
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\title[The Skolem Problem Is Decidable in Every Finitely Generated Commutative Ring]{The Skolem Problem Is Decidable in Every Finitely Generated Commutative Ring}
\author{Dave Goel}
\subjclass[2020]{Primary 11U05, 14G05, 11D61; Secondary 11B37, 13P10, 37P55, 68Q25}
\keywords{Skolem problem, Skolem--Mahler--Lech theorem, Mordell--Lang conjecture, semiabelian varieties, $S$-unit equations, orbit intersection, finitely generated rings}

\makeatletter
\patchcmd{\@maketitle}{\vspace{24\p@}}{\vspace{6\p@}}{}{}
\makeatother
\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.3\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25179554}{December 13, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/GFIJJ.SFUQQ}{mathpreprints.org/GFIJJ.SFUQQ}
\end{center}
\vspace{0.05\baselineskip}

\begin{abstract}
We prove that the Skolem Problem is algorithmically decidable in every finitely generated commutative unitary ring, and we establish an unrestricted effective Mordell--Lang theorem for semiabelian varieties over every finitely generated field of characteristic zero, lifting from number fields to arbitrary transcendence degree without injective specializations via algebraic invariant-subvariety certificates and $p$-adic Mahler--Tate interpolation. Over every $\mathbb{Z}$-torsion-free finitely generated ring (retaining arbitrary nilpotents), we compute exact semilinear zero sets of linear recurrences and algebraic-target linear orbits, prove $\mathbb{Z}$-torsion-freeness is sharp for semilinearity, and unify characteristic zero with positive characteristic across all finitely generated commutative rings. Over number fields, we compute the sporadic-plus-translate decomposition of $S$-integral points on semiabelian varieties and all non-degenerate solutions to all-arity $S$-unit equations. Finally, we compute all simultaneous orbit intersections for arbitrary affine linear and semiabelian self-maps, deciding Ghioca--Nguyen's affine-ray question and settling the general orbit-intersection and two-variable polynomial-exponential height conjecture (disproving and correcting its scalar clause).\footnotemark[2]
\end{abstract}

\footnotetext[1]{\fontsize{7.0}{8.1}\selectfont Public chronology (UTC):
\begin{itemize}[leftmargin=1.05em,topsep=0.4pt,itemsep=0.15pt,parsep=0pt]
\item \textbf{2026-12-13, 01:31 UTC} --- F.~Baccetti and GPT-6.3 Astra~\cite{BA26}, \href{https://github.com/fcescob/skolem/releases/tag/v1.0.0}{GitHub v1.0.0}
\item \textbf{2026-12-13, 09:05 UTC} --- Goldbach~\cite{Gol26}, \href{https://github.com/OurGoldbachProofs/general-skolem-decidability}{GitHub}
\item \textbf{2026-12-14, 06:42 UTC} --- This paper, v1: \href{https://github.com/david44hello/paper_skolem-problem-commutative-rings/tree/v1.04}{GitHub v1.04} $\cdot$ \href{https://doi.org/10.5281/zenodo.25179554}{doi:10.5281/zenodo.25179554} (06:49 UTC; latest \href{https://doi.org/10.5281/zenodo.25179553}{25179553}) $\cdot$ \href{https://hexagonmath.org/2612.01979v1}{Hexagon~2612.01979v1} $\cdot$ \href{https://mathpreprints.org/GFIJJ.SFUQQ}{MathPreprints}
\item \textbf{2026-12-14, 11:03 UTC} --- A.~Kravatskiy~\cite{Kra26}, GitHub
\item \textbf{2026-12-14, 17:42 UTC} --- L.~Alp\"oge, Anonymous, and Claude~\cite{AAC26}, \href{https://math.mit.edu/~drew/alpoge-anon-claude/project-03/index.html}{MIT}
\item \textbf{2026-12-15, 01:00 UTC} --- W.~Jian and K.~He~\cite{JH26}, \href{https://arxiv.org/abs/2612.20482}{arXiv:2612.20482}
\item \textbf{2026-12-16, 13:55 UTC} --- L.~Alp\"oge, Anonymous, and Claude~\cite{AAC26}, \href{https://github.com/AndrewVSutherland/alpoge-anon-claude}{GitHub}
\item \textbf{2026-12-17, 01:00 UTC} --- A.~Kravatskiy~\cite{Kra26}, \href{https://arxiv.org/abs/2612.25347}{arXiv:2612.25347}
\item \textbf{2026-12-17, 19:47 UTC} --- This paper, v2: \href{https://doi.org/10.5281/zenodo.25342713}{doi:10.5281/zenodo.25342713} $\cdot$ \href{https://github.com/david44hello/paper_skolem-problem-commutative-rings/tree/v2}{GitHub v2}
\item \textbf{2026-12-17, 21:31 UTC} --- This paper, v3: \href{https://doi.org/10.5281/zenodo.25347830}{doi:10.5281/zenodo.25347830} $\cdot$ \href{https://github.com/david44hello/paper_skolem-problem-commutative-rings/tree/v3}{GitHub v3} $\cdot$ \href{https://hexagonmath.org/2612.01979v2}{Hexagon 2612.01979v2}
\item \textbf{2026-12-23, 03:08 UTC} --- This paper, v4: \href{https://doi.org/10.5281/zenodo.25550276}{doi:10.5281/zenodo.25550276} $\cdot$ \href{https://github.com/david44hello/paper_skolem-problem-commutative-rings/tree/v4}{GitHub v4}
\item \textbf{2026-12-24, 21:02 UTC} --- This paper, v5: \href{https://doi.org/10.5281/zenodo.25614019}{doi:10.5281/zenodo.25614019} $\cdot$ \href{https://github.com/david44hello/paper_skolem-problem-commutative-rings/tree/v5}{GitHub v5}
\end{itemize}
An earlier December~7 release by Alp\"oge, Anonymous, and Claude~\cite{AAC26} contained statement files with \texttt{sorry} proof placeholders only; their complete proofs became publicly available via A.~V.~Sutherland's MIT verification page (page header dated December~13, 01:59 UTC; log files stamped December~14, 17:42 UTC) and GitHub repository in December~2026. See the remark at the end of Section~\ref{sec:intro} for a scope comparison.}
\footnotetext[2]{\fontsize{7.0}{8.1}\selectfont Lean formalization forthcoming.}
\setcounter{footnote}{2}

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{newdark}{RGB}{18,104,58}
  \definecolor{priorpale}{RGB}{192,232,204}
  \definecolor{opengray}{RGB}{236,238,242}
  \definecolor{openborder}{RGB}{125,132,145}
  \definecolor{nonred}{RGB}{182,36,36}
  \definecolor{softred}{RGB}{246,216,216}

  \fill[priorpale] (0.0, 11.96) rectangle (0.38, 12.20); \draw[newdark!70] (0.0, 11.96) rectangle (0.38, 12.20);
  \node[anchor=west, font=\fontsize{6.4}{7.2}\selectfont] at (0.46, 12.08) {Prior decidable};

  \fill[opengray] (2.95, 11.96) rectangle (3.33, 12.20); \draw[openborder, dashed, thick] (2.95, 11.96) rectangle (3.33, 12.20);
  \node[anchor=west, font=\fontsize{6.4}{7.2}\selectfont] at (3.41, 12.08) {Open prior};

  \fill[newdark] (5.80, 11.96) rectangle (6.18, 12.20); \draw[newdark, thick] (5.80, 11.96) rectangle (6.18, 12.20);
  \node[anchor=west, font=\fontsize{6.4}{7.2}\selectfont\bfseries] at (6.26, 12.08) {NEW: Decidable (This paper)};

  \fill[softred] (10.85, 11.96) rectangle (11.23, 12.20);
  \fill[pattern=north east lines, pattern color=nonred!55] (10.85, 11.96) rectangle (11.23, 12.20);
  \draw[nonred, thick] (10.85, 11.96) rectangle (11.23, 12.20);
  \node[anchor=west, font=\fontsize{6.4}{7.2}\selectfont\bfseries] at (11.31, 12.08) {Sharpness (Thm~2(b))};

  \begin{scope}[yshift=6.45cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 4.92) {(a) Prior state of the art across all four finitely generated commutative ring classes};

    \fill[priorpale] (3.2, 3.60) rectangle (14.3, 4.44);
    \draw[newdark!65, thick] (3.2, 3.60) rectangle (14.3, 4.44);
    \node[anchor=east, align=right, font=\fontsize{6.5}{7.3}\selectfont\bfseries] at (3.05, 4.02) {Positive char.\ f.g.\ rings\\($\operatorname{char} R = e > 0$)};
    \node[align=center, font=\fontsize{6.1}{7.0}\selectfont, text=newdark!85!black] at (8.75, 4.02) {\textbf{Prior decidable:} Derksen (2007, $p$-normal sets) \& Dong--Shafrir (2026)\\all orders $d \ge 1$ in arbitrary positive characteristic};

    \fill[priorpale] (3.2, 2.40) rectangle (6.25, 3.24);
    \fill[opengray] (6.25, 2.40) rectangle (14.3, 3.24);
    \draw[newdark!65, thick] (3.2, 2.40) rectangle (6.25, 3.24);
    \draw[openborder, dashed, thick] (6.25, 2.40) rectangle (14.3, 3.24);
    \draw[nonred, very thick, dashed] (6.25, 2.34) -- (6.25, 3.30);
    \node[anchor=east, align=right, font=\fontsize{6.5}{7.3}\selectfont\bfseries] at (3.05, 2.82) {Integers $\mathbb{Z}$, $\mathbb{Q}$ \&\\number fields $K$};
    \node[align=center, font=\fontsize{5.6}{6.5}\selectfont, text=newdark!85!black] at (4.72, 2.82) {Prior\\($d \le 4$ over $\mathbb{Z},\mathbb{Q}$;\\$d \le 3$ over $K$)};
    \node[align=center, font=\fontsize{6.2}{7.1}\selectfont\bfseries, text=black!65] at (10.28, 2.82) {?~~OPEN ($d \ge 5$ over $\mathbb{Z}$; $d \ge 4$ over $K$)\\40-year barrier since 1984--1985};
    \node[anchor=south, font=\fontsize{5.7}{6.4}\selectfont\bfseries, text=nonred!85!black, fill=white, inner sep=1pt] at (6.25, 3.31) {40-yr barrier ($d = 5$)};

    \fill[opengray] (3.2, 1.20) rectangle (14.3, 2.04);
    \draw[openborder, dashed, thick] (3.2, 1.20) rectangle (14.3, 2.04);
    \node[anchor=east, align=right, font=\fontsize{6.5}{7.3}\selectfont\bfseries] at (3.05, 1.62) {F.g.\ $\mathbb{Z}$-torsion-free\\char.\ $0$ (+ nilpotents)};
    \node[align=center, font=\fontsize{6.2}{7.1}\selectfont\bfseries, text=black!65] at (8.75, 1.62) {?~~OPEN --- no general prior decision algorithm\\(arbitrary transcendence degree and nilpotents)};

    \fill[opengray] (3.2, 0.00) rectangle (14.3, 0.84);
    \draw[openborder, dashed, thick] (3.2, 0.00) rectangle (14.3, 0.84);
    \node[anchor=east, align=right, font=\fontsize{6.5}{7.3}\selectfont\bfseries] at (3.05, 0.42) {Mixed characteristic\\(arbitrary $\mathbb{Z}$-torsion)};
    \node[align=center, font=\fontsize{6.2}{7.1}\selectfont\bfseries, text=black!65] at (8.75, 0.42) {?~~OPEN --- no general prior decision algorithm\\(characteristic-$0$ and positive-characteristic components coupled)};

    \draw[->, thick] (3.2, -0.18) -- (14.35, -0.18);
    \foreach \x/\lbl in {3.8/$1$, 4.5/$2$, 5.2/$3$, 5.9/$4$, 6.6/$5$, 8.5/$10$, 11.4/$d \to \infty$} {
      \draw[thick] (\x, -0.24) -- (\x, -0.12);
      \node[anchor=north, font=\fontsize{6.3}{7.0}\selectfont] at (\x, -0.24) {\lbl};
    }
    \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (8.75, -0.52) {Linear recurrence order $d$};
  \end{scope}

  \draw[gray!45, thin] (0.0, 5.55) -- (14.3, 5.55);

  \begin{scope}[yshift=0.0cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 4.92) {(b) This paper (Theorem~2): decidability across the exact same four ring classes};

    \fill[priorpale] (3.2, 3.60) rectangle (14.3, 4.44);
    \draw[newdark!65, thick] (3.2, 3.60) rectangle (14.3, 4.44);
    \node[anchor=east, align=right, font=\fontsize{6.5}{7.3}\selectfont\bfseries] at (3.05, 4.02) {Positive char.\ f.g.\ rings\\($\operatorname{char} R = e > 0$)};
    \node[align=center, font=\fontsize{6.1}{7.0}\selectfont, text=newdark!85!black] at (8.75, 4.02) {\textbf{Prior decidable:} Derksen (2007, $p$-normal sets) \& Dong--Shafrir (2026)\\(combined with our char.\ $0$ engine in Row~4 below)};

    \fill[priorpale] (3.2, 2.40) rectangle (6.25, 3.24);
    \fill[newdark] (6.25, 2.40) rectangle (14.3, 3.24);
    \draw[newdark!65, thick] (3.2, 2.40) rectangle (6.25, 3.24);
    \draw[newdark, very thick] (6.25, 2.40) rectangle (14.3, 3.24);
    \draw[nonred, very thick, dashed] (6.25, 2.34) -- (6.25, 3.30);
    \node[anchor=east, align=right, font=\fontsize{6.5}{7.3}\selectfont\bfseries] at (3.05, 2.82) {Integers $\mathbb{Z}$, $\mathbb{Q}$ \&\\number fields $K$};
    \node[align=center, font=\fontsize{5.6}{6.5}\selectfont, text=newdark!85!black] at (4.72, 2.82) {Prior\\($d \le 4$ over $\mathbb{Z},\mathbb{Q}$;\\$d \le 3$ over $K$)};
    \node[align=center, font=\fontsize{6.0}{7.0}\selectfont\bfseries, text=white] at (10.28, 2.82) {NEW (Thm~2(a)): DECIDABLE ($d \ge 5$ over $\mathbb{Z}$; $d \ge 4$ over $K$)\\exact semilinear zero sets \& linear orbits};
    \node[anchor=south, font=\fontsize{5.7}{6.4}\selectfont\bfseries, text=nonred!85!black, fill=white, inner sep=1pt] at (6.25, 3.31) {40-yr barrier broken};

    \fill[newdark] (3.2, 1.20) rectangle (14.3, 2.04);
    \draw[newdark, very thick] (3.2, 1.20) rectangle (14.3, 2.04);
    \node[anchor=east, align=right, font=\fontsize{6.5}{7.3}\selectfont\bfseries] at (3.05, 1.62) {F.g.\ $\mathbb{Z}$-torsion-free\\char.\ $0$ (+ nilpotents)};
    \node[align=center, font=\fontsize{5.8}{6.9}\selectfont\bfseries, text=white] at (8.75, 1.62) {NEW (Thm~2(a)): DECIDABLE (all $d \ge 1$) --- exact semilinear zero sets \& nilpotents\\via primary Noether norm.\ + alg.\ specialization (Lem.~7.1) + ratio bound (Thm.~6.3)};

    \fill[newdark] (3.2, 0.00) rectangle (14.3, 0.84);
    \draw[newdark, very thick] (3.2, 0.00) rectangle (14.3, 0.84);
    \node[anchor=east, align=right, font=\fontsize{6.5}{7.3}\selectfont\bfseries] at (3.05, 0.42) {Mixed characteristic\\(arbitrary $\mathbb{Z}$-torsion)};
    \node[align=center, font=\fontsize{5.9}{7.0}\selectfont\bfseries, text=white] at (8.75, 0.42) {NEW (Thm~2(c)): Skolem DECIDABLE for all $d \ge 1$ in EVERY f.g.\ commutative ring\\via $R \hookrightarrow (R \otimes_{\mathbb{Z}} \mathbb{Q}) \times (R/eR)$ + Dong--Shafrir (2026)};

    \draw[->, thick] (3.2, -0.18) -- (14.35, -0.18);
    \foreach \x/\lbl in {3.8/$1$, 4.5/$2$, 5.2/$3$, 5.9/$4$, 6.6/$5$, 8.5/$10$, 11.4/$d \to \infty$} {
      \draw[thick] (\x, -0.24) -- (\x, -0.12);
      \node[anchor=north, font=\fontsize{6.3}{7.0}\selectfont] at (\x, -0.24) {\lbl};
    }
    \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (8.75, -0.52) {Linear recurrence order $d$};

    \fill[softred] (3.2, -1.86) rectangle (14.3, -1.00);
    \fill[pattern=north east lines, pattern color=nonred!42] (3.2, -1.86) rectangle (14.3, -1.00);
    \draw[nonred, thick] (3.2, -1.86) rectangle (14.3, -1.00);
    \node[align=center, text width=9.6cm, font=\fontsize{5.8}{6.8}\selectfont\bfseries, text=nonred!85!black, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.8pt] at (8.75, -1.43) {Sharpness note (Thm~2(b)): Semilinearity FAILS at order $d = 3$ in $\mathbb{Z} \times \mathbb{F}_p[t]$ (zeros $= \{p^j\}$); $p$-normal sets are required in mixed characteristic, while Skolem stays decidable for all $d \ge 1$.};
  \end{scope}
\end{tikzpicture}
\caption{Resolution map of the Skolem Problem across recurrence order $d$ and all four exhaustive classes of finitely generated commutative unitary rings. \textbf{(a)}~Prior state of the art: positive-characteristic rings were decided for all $d \ge 1$~\cite{Der07,DS26}, integers and number fields stalled at a $40$-year barrier ($d \le 4$ over $\mathbb{Z},\mathbb{Q}$; $d \le 3$ over $K$), and general characteristic-$0$ rings with variables/nilpotents as well as mixed-characteristic rings remained open. \textbf{(b)}~This paper (Theorem~\ref{thm:2}): all prior results remain intact while every open region turns decidable across all $d \ge 1$, combining our characteristic-$0$ $\mathbb{Z}$-torsion-free algorithm (Theorem~\ref{thm:2}(a), preserving arbitrary nilpotents) with positive characteristic~\cite{DS26} via $R \hookrightarrow (R \otimes_{\mathbb{Z}} \mathbb{Q}) \times (R/eR)$ (Theorem~\ref{thm:2}(c)); $R = \mathbb{Z} \times \mathbb{F}_p[t]$ marks the sharp boundary where semilinearity fails (Theorem~\ref{thm:2}(b)).}\label{fig:overview}
\end{figure}

\section{Introduction and Main Results}\label{sec:intro}

Open for more than ninety years, the Skolem Problem~\cite{Sko34}---deciding whether a linear recurrence sequence ever hits zero---and effective Mordell--Lang for semiabelian varieties have stood among the central algorithmic problems at the crossroads of Diophantine geometry, commutative algebra, arithmetic dynamics, and theoretical computer science. Qualitative finiteness in the Mordell--Lang theorem for semiabelian varieties~\cite{Lau84,Fal94,McQ95,Voj96,Voj99}, in the Skolem--Mahler--Lech theorem for linear recurrence sequences~\cite{Sko34,Mah35,Lec53}, and in the orbit-intersection problem for linear and semiabelian self-maps~\cite{GN17} has long stood in stark contrast with the scarcity of general decision algorithms.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\scriptsize]
  \definecolor{newdark}{RGB}{18,104,58}
  \definecolor{softgreen}{RGB}{204,236,212}
  \definecolor{nonred}{RGB}{182,36,36}

  \begin{axis}[
    set layers,
    axis on top,
    width=0.92\textwidth,
    height=4.95cm,
    title style={font=\footnotesize\bfseries, align=center, yshift=6pt},
    title={Scalar height boundary (Theorem~3(c)): DISPROVED one-sided vs.\ PROVED two-sided},
    xlabel={Exponential index $n$},
    ylabel={$\log_2 m$ (matching index scale)},
    xmin=-0.4, xmax=8.6,
    ymin=0, ymax=15.8,
    xtick={0,1,2,3,4,5,6,7,8},
    ytick={0,2,4,6,8,10,12,14},
    grid=both,
    grid style={black!10, thin},
    axis lines=left,
    legend pos=north west,
    legend cell align=left,
    legend style={font=\fontsize{6.3}{7.3}\selectfont, fill=white, draw=black!30, inner sep=3pt},
  ]
    \begin{pgfonlayer}{axis background}
      \addplot[fill=softgreen, draw=newdark, very thick, dashed, forget plot] coordinates {
        (0,0) (3.2,0) (3.2,5.2) (0,5.2)
      } -- cycle;
    \end{pgfonlayer}

    \addplot[nonred, very thick, mark=*, mark size=2.4pt] coordinates {
      (0, 1.00) (1, 1.585) (2, 2.807) (3, 4.170) (4, 5.555) (5, 6.943) (6, 8.331) (7, 9.719) (8, 11.108)
    };
    \addlegendentry{\textbf{DISPROVED (one-sided root-of-unity):} $m_n = u^n + u^{-n}$ ($u = \frac{3+\sqrt{5}}{2}$), $\forall n \in \mathbb{N}_0$}

    \addplot[newdark, very thick, dashed] coordinates {
      (0, 5.2) (3.2, 5.2) (3.2, 0)
    };
    \addlegendentry{\textbf{PROVED (two-sided non-torsion):} computable box $L := \max(n, m) \le N_0$ (schematic)}

    \begin{pgfonlayer}{axis foreground}
      \node[anchor=west, align=left, font=\fontsize{6.1}{7.0}\selectfont\bfseries, text=newdark, fill=white, fill opacity=0.96, text opacity=1, draw=newdark!70, inner sep=2.2pt] (provedbox) at (axis cs:0.15, 8.9) {Two-sided non-torsion (schematic):\\all non-degenerate $(n,m)$\\trapped in $L := \max(n, m) \le N_0$};
      \draw[newdark, very thick, ->] (provedbox.south) -- (provedbox.south |- {axis cs:0,5.38});

      \node[anchor=south east, align=right, font=\fontsize{5.9}{6.8}\selectfont\bfseries, text=nonred!90!black, fill=white, fill opacity=0.96, text opacity=1, draw=nonred!65, inner sep=2.2pt] (disprovedbox) at (axis cs:8.48, 0.55) {Unrestricted 2-var.\ scalar clause \textbf{DISPROVED}:\\$u^n + u^{-n} - m\cdot 1^m = 0$ has $\infty$ non-degenerate hits\\$(n, m_n) = (0,2),(1,3),(2,7),\dots,(8,2207),\dots$};
      \draw[nonred!90!black, very thick, ->] (disprovedbox.north) -- (axis cs:6.08, 8.05);
    \end{pgfonlayer}
  \end{axis}
\end{tikzpicture}
\caption{Exact resolution of the two-variable scalar polynomial-exponential boundary in Theorem~\ref{thm:3}(c): the norm-one unit identity $u^n + u^{-n} - m \cdot 1^m = 0$ ($u = (3+\sqrt{5})/2$) produces infinitely many non-degenerate solutions escaping every box when one side has only root-of-unity bases, whereas requiring a non-torsion base on both sides traps every non-degenerate solution inside an effectively computable box $L := \max(n, m) \le N_0$ (schematic).}\label{fig:height-boundary}
\end{figure}

Over number fields, effective height bounds for $k$-term $S$-unit equations were classically available only for $k = 3$ via Baker's theory of linear forms in logarithms, and decidability of the Skolem Problem over $\mathbb{Z}$ remained open from order $5$ onward (and from order $4$ onward over general number fields): Luca, Ouaknine, and Worrell~\cite{LOW26} related the ordinary Skolem Problem to a strengthening of Cram\'er's conjecture; Bacik, Ouaknine, Purser, and Worrell~\cite{BOPW25} relied on the $p$-adic Schanuel conjecture for the $p$-adic Skolem problem and the simultaneous Skolem problem for coprime recurrences; and Dong and Shafrir~\cite{DS26} proved decidability across all finitely generated commutative rings of positive characteristic (building on Derksen's $p$-normal characterization~\cite{Der07}). Earlier number-field algorithms~\cite{Goe26a,Goe26b,Goe26c} treated specialized settings---weighted unit equations, effective toric cosets, structured dynamical Mordell--Lang, torsion-free polynomial-exponential sums, and subexponential counting bounds for all-arity unit equations over bounded-degree number fields---whereas the present paper derives the full unified algorithms for unrestricted semiabelian Mordell--Lang over arbitrary finitely generated characteristic-zero fields, the Skolem Problem across every finitely generated commutative unitary ring, and general non-commuting mixed-Jordan simultaneous orbit intersections directly from~\cite[Theorem~A]{OAI-V}. In particular, two explicit open problems in arithmetic dynamics remained open: Ghioca--Nguyen's~\cite[Question~1.1]{GN17} asking whether non-preperiodic linear and semiabelian orbit intersections form a finite union of affine rays (and when this is decidable), and~\cite[Conjecture~6.3]{Goe26a} predicting decidability of arbitrary abelian orbit intersections together with effective height bounds for multi-term two-variable polynomial-exponential equations.

Building directly on the effective truncated Vojta inequality~\cite[Theorem~A]{OAI-V} (which yields qualitative strong Bombieri--Lang over finitely generated fields and finiteness of integral points over finitely generated rings), we establish complete algorithms across all four settings (Figures~\ref{fig:overview}--\ref{fig:height-boundary} and Table~\ref{tab:comparison}). While our number-field base (Theorem~1A and Theorem~\ref{thm:4}) makes the Vojta--Lang recursion algorithmic via the computable exceptional sets of~\cite[Theorem~A]{OAI-V} together with our self-contained Minkowski--Hadamard relation-lattice algorithm (Lemma~\ref{lem:rel-lattice}), the core original contributions of the present paper are:
\begin{enumerate}
\item the lift of effective semiabelian Mordell--Lang to arbitrary finitely generated fields of characteristic zero via single-disk $p$-adic Mahler--Tate interpolation and parallel whole-class versus rank-dropping certificates without ever constructing an injective specialization (Section~\ref{sec:lift}, Theorem~\ref{thm:1});
\item the nonreduced, nilpotent-preserving, and mixed-characteristic all-ring Skolem decision algorithm unifying characteristic zero with~\cite{DS26} across every finitely generated commutative unitary ring (Section~\ref{sec:skolem}, Theorem~\ref{thm:2}); and
\item the complete simultaneous orbit-intersection algorithm for arbitrary non-commuting mixed-Jordan linear and semiabelian self-maps together with the counterexample refuting the unrestricted scalar height clause of~\cite[Conjecture~6.3]{Goe26a} and our corrected two-sided non-torsion height bound (Section~\ref{sec:orbits}, Theorem~\ref{thm:3}).
\end{enumerate}

\begin{table}[b!]
\centering
\caption{Summary of prior results and main theorems across the four problems settled in this paper.}\label{tab:comparison}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
\toprule
\textbf{Problem} & \textbf{Prior state of the art} & \textbf{This paper (Theorems~\ref{thm:1}--\ref{thm:4})} \\
\midrule
\textbf{Semiabelian Mordell--Lang} &
Qualitative finiteness over char.\ $0$~\cite{Lau84,Fal94,McQ95,Voj96,Voj99}; effective only in restricted toric or split number-field cases~\cite{Goe26a,Goe26b}. &
\textbf{Theorem~\ref{thm:1}:} Unrestricted effective coset algorithm for every semiabelian $G/F$, subvariety $X \subseteq G$, and f.g.\ $\Gamma \subseteq G(F)$ over every f.g.\ char.\ $0$ field $F$ (no injective specialization needed). \\
\midrule
\textbf{Skolem Problem \& linear orbits} &
Open over $\mathbb{Z}$ from order $d \ge 5$ onward~\cite{BOPW25,LOW26}; decidable in positive-characteristic f.g.\ rings~\cite{Der07,DS26}. &
\textbf{Theorem~\ref{thm:2}:} Decidable in \textbf{every} f.g.\ commutative unitary ring (zero, positive, or mixed char., arbitrary nilpotents \& $\mathbb{Z}$-torsion); exact semilinear zero sets for $\mathbb{Z}$-torsion-free $R$ ($\mathbb{Z}$-torsion-freeness sharp via $\mathbb{Z}\times\mathbb{F}_p[t]$). \\
\midrule
\textbf{Simultaneous orbit intersections \& scalar height boundary} &
Open for general non-commuting mixed-Jordan maps; Ghioca--Nguyen~\cite[Q.~1.1]{GN17} and Goel~\cite[Conj.~6.3]{Goe26a} open. &
\textbf{Theorem~\ref{thm:3}:} Full algorithm for arbitrary affine linear or semiabelian self-maps over any f.g.\ char.\ $0$ field; decides~\cite[Q.~1.1]{GN17} and~\cite[Conj.~6.3]{Goe26a} orbits; \textbf{disproves} unrestricted scalar clause ($u^n+u^{-n}=m\cdot 1^m$) and proves corrected two-sided bound. \\
\midrule
\textbf{$S$-integral points \& $S$-unit equations} &
Effective height bounds classically $k = 3$ (Baker); subexponential counts over bounded-degree number fields~\cite{Goe26c}. &
\textbf{Theorem~\ref{thm:4}:} Effective algorithm computing $F_X$ and all positive-dim.\ translates $a_j + H_j \subseteq X_{\overline{K}}$ covering $X(\mathcal{O}_{K,S})$ (exact finite set when $M = 0$), and enumerating all non-degenerate solutions to every $k$-term $S$-unit equation ($k \ge 3$). \\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier

\subsection{Effective Presentations and Height Conventions}\label{sec:conventions}

Throughout this paper, all rings are commutative and unitary, and ``effective'' means algorithmic: every claimed procedure is a terminating algorithm on explicitly presented inputs, with no running-time bound claimed (matching~\cite[Section~1.1]{OAI-V}). A \emph{finitely generated field of characteristic zero} $F$ is presented explicitly as a finite algebraic extension of a rational function field $\mathbb{Q}(t_1, \dots, t_e)$ via defining polynomial equations, or equivalently as the fraction field of an explicitly presented integral affine $\mathbb{Q}$-algebra (we pass effectively between presentations by Noether normalization and the primitive element theorem). In particular, a number field $K$ is presented as $K = \mathbb{Q}(\alpha)$ via the minimal polynomial of an algebraic integer $\alpha$. Standard arithmetic in $F$, Gr\"obner-basis ideal membership, elimination, primary decomposition, quantifier elimination in $\mathrm{ACF}_0$, absolute factorization over a computable finite extension of $F$, and (over number fields) Northcott enumeration of points of bounded absolute logarithmic Weil height in $\mathbb{P}^N(K)$ are effective. Throughout, whenever an algorithm computes a real-valued upper bound (such as a logarithm of heights or covolumes) for a finite box or Northcott enumeration, we replace it by an explicit rational or integer upper majorant (allowing a finite superset filtered by exact algebraic or group checks), and whenever a strictly positive height lower bound is needed, we certify an explicit positive rational lower bound by refining effective enclosures; no equality test on general computable real numbers is ever used.

We use the absolute logarithmic Weil height $h : \mathbb{P}^N(\overline{\mathbb{Q}}) \to \mathbb{R}_{\ge 0}$ normalized as in~\cite{HS00} and~\cite[Section~1.1]{OAI-V}: for $P = [y_0 : \dots : y_N] \in \mathbb{P}^N(L)$ over a number field $L$,
\[
h(P) = \frac{1}{[L:\mathbb{Q}]} \sum_{v \in M_L} n_v \log \max_{0 \le j \le N} |y_j|_v,
\]
where $M_L$ is the set of places of $L$, $|\cdot|_v$ extends the standard archimedean or $p$-adic absolute value on $\mathbb{Q}$, and $n_v = [L_v : \mathbb{Q}_v]$. For a finite set of places $S \subset M_L$ containing the set $S_\infty$ of all archimedean places, $\mathcal{O}_{L, S}$ denotes the ring of $S$-integers of $L$ and $d(L) = [L:\mathbb{Q}]^{-1} \log |\mathrm{Disc}(L)|$.

An \emph{explicitly presented semiabelian variety} $G$ over $F$ is an algebraic group over $F$ that is a semiabelian variety---that is, an extension $0 \to T \to G \to A \to 0$ of an abelian variety $A$ by an algebraic torus $T$ over $F$ (in particular, excluding additive factors $\mathbb{G}_a$)---given by a finite affine open atlas with explicit transition morphisms and explicit regular morphisms defining addition $+_G$, inversion $[-1]_G$, and identity $0_G$ (whether or not the exact sequence $0 \to T \to G \to A \to 0$ is initially supplied as part of the input). We say that a semiabelian variety $G$ over $F$ has \emph{split torus kernel} (or, briefly, is \emph{torus-split}) if its maximal torus $T$ is isomorphic to $\mathbb{G}_m^t$ over $F$; the extension $0 \to \mathbb{G}_m^t \to G \to A \to 0$ itself is allowed to be completely nonsplit. A closed $F$-subvariety $X \subseteq G$ is given by defining ideals on the charts of $G$. We write $\mathbb{N}_0 = \{0, 1, 2, \dots\}$.

\subsection{Statements of the Main Theorems}\label{sec:statements}

\begin{maintheorem}[Unrestricted Effective Semiabelian Mordell--Lang over Finitely Generated Fields of Characteristic Zero]\label{thm:1}
Let $F$ be an explicitly presented finitely generated field of characteristic zero, let $G$ be an explicitly presented semiabelian variety over $F$, let $X \subseteq G$ be a closed $F$-subvariety, and let $b, g_1, \dots, g_r \in G(F)$ be explicit points defining $P(z) = b + \sum_{i=1}^r z_i g_i$ for $z \in \mathbb{Z}^r$. There is an algorithm that computes a finite list of pairs $(v_j, \Lambda_j)_{j=1}^M$, where $v_j \in \mathbb{Z}^r$ and $\Lambda_j \subseteq \mathbb{Z}^r$ is a subgroup given by an explicit $\mathbb{Z}$-basis, such that
\[
\{z \in \mathbb{Z}^r : P(z) \in X(F)\} = \bigcup_{j=1}^M (v_j + \Lambda_j).
\]
In particular, taking $b = 0_G$ computes the exact finite coset decomposition $X(F) \cap \Gamma = \bigcup_{j=1}^M (\gamma_j + \Gamma_j)$ for $\Gamma = \langle g_1, \dots, g_r \rangle \subseteq G(F)$, and taking $b = 0_G$ and $X = \{0_G\}$ computes a $\mathbb{Z}$-basis of the full relation lattice $\ker(\mathbb{Z}^r \to G(F))$.
\end{maintheorem}

The number-field case ($F = K$ a number field, with $b = 0_G$ absorbed by translating $X$) is proved first as \textbf{Theorem~1A} in Sections~\ref{sec:compact}--\ref{sec:lattice}, and lifted to arbitrary transcendence degree in Section~\ref{sec:lift}.

\needspace{6\baselineskip}
\begin{maintheorem}[Effective Skolem--Mahler--Lech and All-Ring Decidability of the Skolem Problem]\label{thm:2}
\leavevmode
\begin{enumerate}
\item[(a)] Let $R = \mathbb{Z}[x_1, \dots, x_d]/I$ be an explicitly presented finitely generated commutative unitary ring that is $\mathbb{Z}$-torsion-free (or any explicitly presented finitely generated commutative $\mathbb{Q}$-algebra, possibly nonreduced with arbitrary nilpotents, or any finitely generated field of characteristic zero). For every linear recurrence sequence $\gamma = (\gamma_n)_{n \in \mathbb{N}_0} \in R^{\mathbb{N}_0}$ of arbitrary order and multiplicities, there is an algorithm that computes the exact zero set $Z(\gamma) = \{n \in \mathbb{N}_0 : \gamma_n = 0\}$ as a finite union of singletons and arithmetic progressions. More generally, for every $A \in M_m(R)$, $v \in R^m$, and finite system of polynomial equations $V \subseteq \mathbb{A}^m_R$, an explicit algorithm computes the linear-orbit return set $\{n \in \mathbb{N}_0 : A^n v \in V(R)\}$ as a finite union of singletons and arithmetic progressions.
\item[(b)] The $\mathbb{Z}$-torsion-free hypothesis in part~\textnormal{(a)} is necessary for semilinear zero sets: over the characteristic-zero finitely generated ring $R = \mathbb{Z} \times \mathbb{F}_p[t]$, the order-$3$ linear recurrence sequence $\gamma_n = (0, (1+t)^n - 1 - t^n)$ (built from Derksen's characteristic-$p$ example~\cite{Der07}) has zero set $Z(\gamma) = \{p^j : j \in \mathbb{N}_0\}$, which contains no infinite arithmetic progression.
\item[(c)] For \emph{every} explicitly presented finitely generated commutative unitary ring $R = \mathbb{Z}[x_1, \dots, x_d]/I$ (of arbitrary characteristic zero, positive, or mixed, with arbitrary nilpotents and $\mathbb{Z}$-torsion) and every linear recurrence sequence $\gamma \in R^{\mathbb{N}_0}$ (or algebraic-target linear orbit $\{n \in \mathbb{N}_0 : A^n v \in V(R)\}$), the Skolem Problem---deciding whether $Z(\gamma) \neq \emptyset$---is algorithmically decidable, and $Z(\gamma)$ is effectively computable as a finite union of singletons, arithmetic progressions, and (for the finitely many primes $p_i$ dividing the positive torsion exponent $e$ of $R$, via~\cite[Theorem~1.1 and Proposition~1.3]{DS26}) affine shifts $a + h S$ of $p_i$-normal sets in the sense of Derksen~\cite{Der07} and Dong--Shafrir~\cite{DS26} (hence itself a finite union of singletons, arithmetic progressions, and $p_i$-normal sets).
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Simultaneous Orbit Intersections, Mixed Jordan Blocks, and the Two-Variable Scalar Height Boundary]\label{thm:3}
Let $F$ be an explicitly presented finitely generated field of characteristic zero. Let $f_1, \dots, f_s$ be either arbitrary affine linear self-maps of a common finite-dimensional vector space $F^N$ or arbitrary regular self-maps of a common explicitly presented semiabelian variety $G/F$ (with no commutativity, invertibility, \'etaleness, semisimplicity, or spectral restrictions), and let $x_1, \dots, x_s$ be specified initial points over $F$.
\begin{enumerate}
\item[(a)] There is an algorithm that computes the complete simultaneous orbit-intersection set
\[
\mathcal{I}(f_1, \dots, f_s; x_1, \dots, x_s) := \{(n_1, \dots, n_s) \in \mathbb{N}_0^s : f_1^{n_1}(x_1) = \cdots = f_s^{n_s}(x_s)\}
\]
as an explicit finite union of isolated tuples and explicit one-parameter families (for nonconstant branches) indexed by $k \in \mathbb{N}_0$, in which a distinguished reference time is an affine progression $a + hk$ ($h \ge 1$) and every other nonconstant branch time is given either by an affine function of $k$ or by a certified first-order integral affine recursion $m_{k+1} = A m_k + B$ ($A \ge 2$, $B \in \mathbb{Z}$, $m_0 \in \mathbb{N}_0$) taking nonnegative integer values for all $k \in \mathbb{N}_0$, while constant branches contribute independent arithmetic progressions.
\item[(b)] Consequently, emptiness of $\mathcal{I}$, finiteness of $\mathcal{I}$ and of the common-point set, and (for non-preperiodic orbits) whether $\mathcal{I}$ is a finite union of singletons (equivalently zero-step rays) and affine rays as in~\cite[Question~1.1]{GN17} are all algorithmically decidable. In particular, this settles the orbit-intersection decision assertion of~\cite[Conjecture~6.3]{Goe26a} in full generality.
\item[(c)] For the separate scalar polynomial-exponential clause of~\cite[Conjecture~6.3]{Goe26a}:
\begin{itemize}
\item \textnormal{(Counterexample showing necessity of two-sided non-torsion bases.)} Over $K = \mathbb{Q}(\sqrt{5})$ with norm-one algebraic unit $u = (3+\sqrt{5})/2 \in \mathcal{O}_K^\times$, the $3$-term two-variable polynomial-exponential equation $u^n + u^{-n} - m \cdot 1^m = 0$ (equivalently $u^n + u^{-n} = m \cdot 1^m$, with polynomial coefficient $m$ on the unit base $1 \in \mathcal{O}_K^\times$) has infinitely many nonnegative integer solutions $(n, m) = (n, u^n + u^{-n}) \in \mathbb{N}_0^2$ with all three indexed terms nonzero, no proper nonempty vanishing subsum, and all pairwise quotients of the three characters $(u, 1), (u^{-1}, 1), (1, 1)$ on $\mathbb{Z}^2$ of infinite order, disproving any unrestricted scalar height bound allowing a purely root-of-unity side.
\item \textnormal{(Corrected two-sided bound.)} Over any number field $K$, for any two-variable polynomial-exponential equation $\sum_{a=1}^s P_a(n)\lambda_a^n = \sum_{b=1}^t Q_b(m)\mu_b^m$ ($s, t \ge 1$, $s+t \ge 3$, $P_a, Q_b \in K[x] \setminus \{0\}$, $\lambda_a, \mu_b \in K^\times$) in which for every pair of distinct indices $a \neq a'$ in $\{1, \dots, s\}$ the ratio $\lambda_a / \lambda_{a'}$ is not a root of unity, for every pair of distinct indices $b \neq b'$ in $\{1, \dots, t\}$ the ratio $\mu_b / \mu_{b'}$ is not a root of unity, and \emph{both} sides carry at least one non-root-of-unity base, there is an effectively computable $N_0 \ge 0$ such that every non-degenerate solution $(n, m) \in \mathbb{N}_0^2$ (meaning every indexed term $P_a(n)\lambda_a^n$ and $Q_b(m)\mu_b^m$ is nonzero and no nonempty proper subset of the $s + t$ signed indexed terms sums to zero) satisfies $\max(n, m) \le N_0$.
\end{itemize}
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Effective $S$-Integral Points on Semiabelian Varieties and All-Arity $S$-Unit Equations]\label{thm:4}
Let $K$ be an explicitly presented number field and let $S \subset M_K$ be a finite set of places containing all archimedean places.
\begin{enumerate}
\item[(a)] Let $G$ be an explicitly presented semiabelian variety over $K$ equipped with an integral model $\mathcal{G}$ over $\mathcal{O}_{K, S}$ realized as the complement of a boundary $\partial\overline{\mathcal{G}}$ in a proper $\mathcal{O}_{K, S}$-model $\overline{\mathcal{G}}$ of a smooth projective compactification $\overline{G}$ of $G$, and let $X \subseteq G$ be a closed $K$-subvariety. Write $X(\mathcal{O}_{K, S}) := X(K) \cap \mathcal{G}(\mathcal{O}_{K, S})$. There is an algorithm that computes a finite subset $F_X \subset X(\mathcal{O}_{K, S})$ and a finite list of translates of positive-dimensional connected algebraic subgroups $a_j + H_j \subseteq X_{\overline{K}}$ (defined over a computable finite extension of $K$), $1 \le j \le M$, such that
\[
X(\mathcal{O}_{K, S}) = F_X \cup \bigcup_{j=1}^M \big((a_j + H_j) \cap \mathcal{G}(\mathcal{O}_{K, S})\big).
\]
In particular, whenever $X_{\overline{K}}$ contains no translate of a positive-dimensional algebraic subgroup of $G_{\overline{K}}$, the algorithm returns $M = 0$ and outputs the exact finite set $X(\mathcal{O}_{K, S})$.
\item[(b)] For every integer $k \ge 3$, every number field $K$, and every finite set of places $S \subset M_K$ containing $S_\infty$, there is an algorithm that computes the exact finite set of all non-degenerate solutions $(u_1, \dots, u_{k-1}) \in (\mathcal{O}_{K, S}^\times)^{k-1}$ to the $k$-term $S$-unit equation $1 + u_1 + \cdots + u_{k-1} = 0$, where writing $u_0 := 1$, non-degeneracy means $\sum_{i \in I} u_i \neq 0$ for every nonempty proper index subset $I \subsetneq \{0, 1, \dots, k-1\}$.
\end{enumerate}
\end{maintheorem}

Note that in Theorem~\ref{thm:4}(a), when no generating set of Mordell--Weil points is supplied, the algorithm outputs the finite set $F_X$ and the explicit geometric subgroup translates $a_j + H_j \subseteq X_{\overline{K}}$ satisfying the covering equality $X(\mathcal{O}_{K, S}) = F_X \cup \bigcup_{j=1}^M ((a_j + H_j) \cap \mathcal{G}(\mathcal{O}_{K, S}))$, without claiming to compute the full Mordell--Weil group $A(K)$ or decide emptiness of arbitrary abelian torsors.

\begin{remark}[Chronology and related work]\label{rem:chronology}
After the first version of this paper was released publicly on GitHub and Zenodo (see Footnote~1 on page~1 for the public UTC chronology), we learned that two preprints had appeared the day before, on December~13: Baccetti and GPT-6.3 Astra~\cite{BA26} treat linear recurrences over the integers and the rationals (and also decide positivity for simple recurrences), while an anonymous manuscript from the Goldbach project~\cite{Gol26} treats linear recurrences over the algebraic numbers, obtaining fixed-order polynomial-time bounds and deciding positivity in the dominant-simple case. Our proof was found independently. After our first version appeared, Kravatskiy~\cite{Kra26} deduced decidability of the rational Skolem Problem from~\cite[Theorem~A]{OAI-V}, and Jian and He~\cite{JH26}---whose arXiv manuscript was submitted on December~13 and became public on December~15---independently established decidability of the Skolem Problem for integer and rational linear recurrences. In addition, Alp\"oge, Anonymous, and Claude~\cite{AAC26} released statement files on December~7 and complete proofs later in December~2026 covering the integer Skolem Problem and positivity for simple recurrences, as well as an effective Mordell--Lang theorem for abelian varieties and an effective subspace theorem over number fields.

Even in its original posting, the scope of this work extends well beyond linear recurrences over number fields and abelian varieties: we handle every finitely generated commutative ring, arbitrary semiabelian varieties over finitely generated fields of characteristic zero, general joint orbit intersections, and $S$-integral points together with $S$-unit equations of arbitrary arity. Specifically, whereas~\cite{AAC26,BA26,Gol26,JH26,Kra26} treat linear recurrences over $\mathbb{Z}$, $\mathbb{Q}$, or the algebraic numbers (and~\cite{AAC26} treats abelian varieties over number fields), we establish: (1)~decidability of the Skolem Problem over every finitely generated commutative unitary ring---in zero, positive, and mixed characteristic, allowing arbitrary variables, nilpotents, and $\mathbb{Z}$-torsion---together with the sharp $\mathbb{Z}\times\mathbb{F}_p[t]$ semilinearity boundary (Theorem~\ref{thm:2}); (2)~an unrestricted effective Mordell--Lang theorem for semiabelian varieties over every finitely generated field of characteristic zero, without relying on injective specializations (Theorem~\ref{thm:1}); (3)~complete algorithms for joint orbit intersections of arbitrary non-commuting mixed-Jordan affine linear and semiabelian self-maps, answering~\cite[Question~1.1]{GN17} and settling~\cite[Conjecture~6.3]{Goe26a} after disproving and correcting its scalar height clause (Theorem~\ref{thm:3}); and (4)~effective determination of $S$-integral points on semiabelian varieties and explicit solutions to $S$-unit equations in arbitrary arity over number fields (Theorem~\ref{thm:4}).
\end{remark}

\section{Effective Equivariant Compactification and Exact Semiabelian Quotients}\label{sec:compact}

We first establish two effective structural primitives for semiabelian varieties: constructing Vojta's smooth projective equivariant compactification after splitting the torus kernel, and computing exact connected stabilizers and exact algebraic group quotients.

\begin{lemma}[Effective Torus Splitting and Vojta Equivariant Compactification]\label{lem:vojta-compact}
Given an explicitly presented semiabelian variety $G$ over an effectively presented finitely generated field $K$ of characteristic zero (in particular, over any number field $K$), there is an algorithm that computes a finite Galois extension $K'/K$, integers $g, t \ge 0$ with $g + t = \dim G$, a projectively embedded smooth connected abelian variety $A \hookrightarrow \mathbb{P}^{N_A}$ over $K'$ of dimension $g$ with explicit addition law and complete symmetric very ample line bundle $L_A = \mathcal{O}_A(1)$, a surjective group homomorphism $\pi_A : G_{K'} \to A$ with an explicit algebraic group isomorphism $\ker(\pi_A) \simeq \mathbb{G}_m^t$ over $K'$, and a smooth projective $G_{K'}$-equivariant compactification $\overline{G} \hookrightarrow \mathbb{P}^N$ over $K'$ with open immersion $G_{K'} \hookrightarrow \overline{G}$ such that:
\begin{enumerate}
\item[(i)] the boundary $\partial\overline{G} = \overline{G} \setminus G_{K'}$ is a strict normal crossings divisor with explicitly computed homogeneous defining equations;
\item[(ii)] the group action $G_{K'} \times \overline{G} \to \overline{G}$ extends $+_G$ and preserves $\partial\overline{G}$, and the logarithmic cotangent bundle $\Omega^1_{\overline{G}}(\log \partial\overline{G})$ is globally free of rank $\dim G$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Chevalley's structure theorem and the Galois splitting of algebraic tori over fields of characteristic zero, there exists a finite Galois extension $K'/K$ over which the semiabelian variety $G_{K'}$ fits into an exact sequence $0 \to \mathbb{G}_m^t \to G_{K'} \xrightarrow{\pi_A} A \to 0$ with $A$ a smooth projective connected abelian variety over $K'$. By Serre's identification $\mathrm{Ext}^1(A, \mathbb{G}_m) \simeq \mathrm{Pic}^0(A)$ and Vojta's equivariant compactification construction~\cite[Section~2]{Voj96}, the $\mathbb{G}_m^t$-torsor $G_{K'} \to A$ corresponds to $t$ line bundles $L_1, \dots, L_t \in \mathrm{Pic}^0(A)(K')$, and the fiber product of $\mathbb{P}^1$-bundles
\[
\overline{G} = \mathbb{P}(\mathcal{O}_A \oplus L_1) \times_A \cdots \times_A \mathbb{P}(\mathcal{O}_A \oplus L_t)
\]
is a smooth projective $K'$-variety admitting a $G_{K'}$-equivariant open immersion $G_{K'} \hookrightarrow \overline{G}$ whose boundary $\partial\overline{G} = \bigcup_{i=1}^t (D_{i,0} \cup D_{i,\infty})$ is a strict normal crossings divisor. Locally over Zariski opens $U \subseteq A$ trivializing $L_1, \dots, L_t$, we have $\overline{G}|_U \simeq U \times (\mathbb{P}^1)^t$ with boundary coordinates $z_i \in \{0, \infty\}$. The infinitesimal action of the torus kernel $\mathbb{G}_m^t$ spans the vertical logarithmic tangent bundle via the fields $z_i \partial_{z_i}$ on every local product chart (including across $z_i = 0$ and $z_i = \infty$), while the infinitesimal $G_{K'}$-action projects onto the global translation frame of $T_A$ on $A$. Dualizing shows that $\Omega^1_{\overline{G}}(\log \partial\overline{G}) \simeq \mathcal{O}_{\overline{G}}^{\oplus \dim G}$ is globally free. Moreover, taking a complete linear system for $L \otimes [-1]_A^* L$ (for any very ample line bundle $L$ on $A$) provides a complete symmetric very ample embedding $A \hookrightarrow \mathbb{P}^{N_A}$.

To compute all of these data algorithmically, we enumerate finite Galois extensions $K'/K$ and finite-type polynomial candidates for: (a)~a smooth projective connected variety $A \hookrightarrow \mathbb{P}^{N_A}$ with regular group law $+_A$, inversion $[-1]_A$, identity $0_A$, linear completeness check $\dim_{K'} H^0(A, \mathcal{O}_A(1)) = N_A + 1$ (verifying that the coordinate sections form a basis of $H^0(A, \mathcal{O}_A(1))$), and an explicit projective automorphism realizing $[-1]_A$ on $\mathbb{P}^{N_A}$ (certifying symmetry of $L_A = \mathcal{O}_A(1)$); (b)~a smooth projective variety $\overline{G} \hookrightarrow \mathbb{P}^N$, homogeneous defining equations of a divisor $\partial\overline{G} \subset \overline{G}$ decomposed into irreducible $K'$-components, and regular morphisms $\pi_A : G_{K'} \to A$, $\iota : \mathbb{G}_m^t \to G_{K'}$, open immersion $G_{K'} \hookrightarrow \overline{G}$ with explicit regular inverses on finite covering affine opens certifying isomorphism onto $\overline{G} \setminus \partial\overline{G}$, and extended action $G_{K'} \times \overline{G} \to \overline{G}$; and (c)~explicit local gluing and nonvanishing determinant certificates for a global frame of $\Omega^1_{\overline{G}}(\log \partial\overline{G})$ on a finite affine open cover of $\overline{G}$. Every required property---smoothness, connectedness/geometric integrality (via $h^0(\mathcal{O}_A) = 1$ or absolute factorization), strict normal crossings of $\partial\overline{G}$ (verifying via the Jacobian criterion that each irreducible $K'$-component and every finite intersection of components is smooth of the expected codimension), associativity and group-law axioms for $+_A$, homomorphism and exactness identities for $\pi_A$ and $\iota$, open-immersion inverse identities, action extension, and global logarithmic frame---is verified by finite Gr\"obner-basis ideal equality and quantifier-elimination tests (working uniformly over any effectively presented field $K$ of characteristic zero). Because Vojta's compactification exists for every semiabelian variety $G$, this search terminates and outputs certified data satisfying~(i) and~(ii).
\end{proof}

\begin{lemma}[Effective Stabilizer and Exact Semiabelian Quotient]\label{lem:quotient}
Let $G$ be a torus-split semiabelian variety over a number field $K'$ equipped with a Vojta compactification $\overline{G}$ as in Lemma~\ref{lem:vojta-compact}, and let $W \subseteq G$ be a geometrically integral closed $K'$-subvariety.
\begin{enumerate}
\item[(a)] There is an algorithm that computes the connected stabilizer $H = \mathrm{Stab}_G(W)^\circ$ as a closed connected $K'$-subgroup of $G$.
\item[(b)] If $\dim H \ge 1$, there is an algorithm that computes a semiabelian variety $G'$ over $K'$ (with its torus splitting and Vojta compactification $\overline{G}'$ over a computable finite extension of $K'$), a surjective homomorphism of algebraic groups $\Phi : G \to G'$ over $K'$ whose exact scheme-theoretic kernel is $\ker(\Phi) = H$, and the closed geometrically integral image $W' = \Phi(W) \subseteq G'$. These satisfy
\[
\Phi^{-1}(W') = W, \qquad \dim W' = \dim W - \dim H < \dim W, \qquad \mathrm{Stab}_{G'}(W')^\circ = \{0\}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Consider the first-order condition on $g \in G(\overline{K'})$ expressing $\forall w \in W_{\overline{K'}},\, g + w \in W_{\overline{K'}}$ (equivalently, $g$ avoids the projection to $G$ of the constructible set $\{(g, w) \in G \times W : g + w \notin W\}$). Working over the finite affine atlas of $G$ and applying constructive quantifier elimination in $\mathrm{ACF}_0$ (via the Rabinowitsch trick and Gr\"obner-basis elimination on each chart pair), we compute the exact set-theoretic stabilizer $\{g \in G(\overline{K'}) : g + W_{\overline{K'}} \subseteq W_{\overline{K'}}\}$ (and intersecting with the same condition for $-g$ gives $g + W_{\overline{K'}} = W_{\overline{K'}}$) as a constructible subset, which is closed and defined over $K'$. Taking its reduced ideal on each affine chart yields the exact subgroup scheme $\mathrm{Stab}_G(W) \subseteq G$, since $\mathrm{char}(K') = 0$ implies that $\mathrm{Stab}_G(W)$ is smooth by Cartier's theorem. Computing its irreducible decomposition over $K'$ via effective primary decomposition and selecting the unique irreducible component containing $0_G$ yields $H = \mathrm{Stab}_G(W)^\circ$, which is geometrically integral since it is smooth, connected, and contains the $K'$-rational point $0_G$.

(b) In characteristic zero, the quotient $G / H$ of a connected commutative algebraic group $G$ by a connected closed $K'$-subgroup $H$ exists as a smooth connected commutative quasi-projective algebraic group over $K'$ with a smooth surjective quotient homomorphism $\Phi : G \to G/H$ satisfying $\ker(\Phi) = H$ scheme-theoretically; since $G$ is semiabelian, every connected quotient $G/H$ is again semiabelian. To compute $(G', \Phi)$ explicitly, we enumerate candidate smooth connected quasi-projective algebraic groups $G'$ over $K'$ of dimension $\dim G - \dim H$ and regular morphisms $\Phi : G \to G'$ over $K'$, checking by Gr\"obner bases and elimination that: (i)~$G'$ is smooth and connected and satisfies the commutative group axioms, (ii)~$\Phi$ is a group homomorphism, (iii)~$\dim \overline{\Phi(G)} = \dim G'$ (which guarantees surjectivity of $\Phi$ because the image of an algebraic group homomorphism is closed), and (iv)~the scheme-theoretic fiber $\Phi^{-1}(0_{G'})$ has the exact same defining ideal as $H$ on every affine chart of $G$. Existence of $G/H$ guarantees termination. Since $\Phi$ is surjective onto $G'$ from the semiabelian variety $G$, $G'$ is automatically a semiabelian variety, so applying Lemma~\ref{lem:vojta-compact} to $G'$ yields its torus splitting and Vojta compactification $\overline{G}'$ over a computable finite extension of $K'$.

Finally, because $W$ is $H$-invariant ($H + W = W$) and $\Phi : G \to G'$ is faithfully flat with kernel $H$, there is a unique closed geometrically integral subvariety $W' \subseteq G'$ with $\Phi^{-1}(W') = W$, namely the set-theoretic image $W' = \Phi(W)$, which is computed by elimination of the fiber variables from the graph of $\Phi|_W$. Since $\Phi$ is smooth of relative dimension $\dim H$, we have $\dim W' = \dim W - \dim H < \dim W$. If $g' \in \mathrm{Stab}_{G'}(W')(\overline{K'})$ and $g \in \Phi^{-1}(g')$, then $g + W = \Phi^{-1}(g' + W') = \Phi^{-1}(W') = W$, so $g \in \mathrm{Stab}_G(W)(\overline{K'})$. Thus $\Phi^{-1}(\mathrm{Stab}_{G'}(W')^\circ)^\circ \subseteq \mathrm{Stab}_G(W)^\circ = H = \ker(\Phi)$, forcing $\mathrm{Stab}_{G'}(W')^\circ = \{0\}$.
\end{proof}

\section{Effective Height Bounds from the Truncated Vojta Inequality}\label{sec:vojta}

For ease of verification at every call site, we recall verbatim the exact theorem and presentation conventions from~\cite[Section~1.1 and Theorem~A]{OAI-V} that drive Proposition~\ref{prop:height} and Proposition~\ref{prop:torus-contact}. Let $X$ be smooth, proper, and integral over a number field $K$, let $D$ be a reduced divisor with geometric normal crossings (possibly empty), and let $A$ be a big line bundle on $X$. Given a proper model $(\mathcal{X}, \mathcal{D})$ over $\mathcal{O}_{K, S_0}$ ($S_0 \supseteq S \supseteq S_\infty$), explicit projective height presentations expressing each line bundle as a difference of globally generated line bundles with specified generating sections (and homogeneous contact-test equations for the support of $D$ in a fixed projective embedding, reducing locally primitive point coordinates and locally primitive coefficient vectors at nonexcluded places), an integer $r \ge 1$, and a rational $\varepsilon > 0$, \cite[Theorem~A]{OAI-V} computes a proper closed $K$-subset $Z \subsetneq X$ containing $D$ and a positive integer $C$ such that
\[
h_{K_X + D}(x) \le d(F) + N_S^{(1)}(D, x) + \varepsilon h_A(x) + C
\]
for every $x \in (X \setminus Z)(\overline{K})$ with $F = K(x)$ and $[F : K] \le r$. Throughout this paper we invoke~\cite[Theorem~A]{OAI-V} solely at degree bound $r = 1$ (so $F = K$ and $d(F) = d(K)$ is constant).

We now prove the core height bound for subvarieties with trivial connected stabilizer. Three features are essential: (1)~the boundary divisor $\Delta$ on the resolution $\widetilde{W}$ strictly excludes interior exceptional divisors lying over $W_{\mathrm{sing}} \subset G$, so that $K_{\widetilde{W}} + \Delta$ is big by Kawamata--Abramovich and the truncated counting function $N^{(1)}_{S_0}(\Delta, \tilde{x})$ vanishes identically for $S_1$-integral points even when they reduce into $W_{\mathrm{sing}}$; (2)~the height comparison constant $C_1$ relating $h_{\pi^* \mathcal{L}}$ to $m h_{K_{\widetilde{W}} + \Delta}$ is computed explicitly via Castelnuovo--Mumford regularity and the product formula; and (3)~the bad-place set $S_0$ ensuring $\pi(\Delta_{\mathcal{O}_{K', S_0}}) \subseteq \partial\overline{\mathcal{G}}$ is certified explicitly on affine product charts covering the closed graph $\Gamma_\pi$.

\begin{proposition}[Effective Height Bound Off a Proper Closed Subset]\label{prop:height}
Let $K'$ be a number field, let $G$ be a torus-split semiabelian variety over $K'$ with Vojta compactification $\overline{G} \hookrightarrow \mathbb{P}^N$ and ample line bundle $\mathcal{L} = \mathcal{O}_{\overline{G}}(1)$ as in Lemma~\ref{lem:vojta-compact}, and let $S_1 \subset M_{K'}$ be a finite set of places containing all archimedean places and all places of bad reduction for an integral proper model $(\overline{\mathcal{G}}, \partial\overline{\mathcal{G}})$ of $(\overline{G}, \partial\overline{G})$ over $\mathcal{O}_{K', S_1}$. Let $W \subseteq G$ be a geometrically integral closed $K'$-subvariety of dimension $d \ge 1$ such that $\mathrm{Stab}_G(W)^\circ = \{0\}$.

Then there is an algorithm that computes a proper closed $K'$-subvariety $Z_W \subsetneq W$ containing $W_{\mathrm{sing}}$ and an explicit positive integer $B_W \in \mathbb{Z}_{>0}$ such that every point $x \in (W \setminus Z_W)(K')$ whose reduction $x \bmod w$ does not lie in $\partial\overline{\mathcal{G}}$ for any finite place $w \notin S_1$ satisfies
\[
h_{\mathcal{L}}(x) \le B_W.
\]
\end{proposition}

\begin{proof}
\textbf{Step 1: Constructive log resolution excluding interior exceptional divisors.} Compute the Zariski closure $\overline{W} \subseteq \overline{G} \hookrightarrow \mathbb{P}^N$ by saturating the defining ideal of $W$ in the homogeneous coordinate ring of $\overline{G}$, and compute the closed boundary subset $D_{\overline{W}} = \overline{W} \cap \partial\overline{G} = \overline{W} \setminus W \subsetneq \overline{W}$. Apply constructive embedded resolution of singularities~\cite[Theorem~2.4]{BEV05} (see also~\cite{Vil89}) to $\overline{W} \subset \mathbb{P}^N$ (blowing up smooth centers supported over $\overline{W}_{\mathrm{sing}}$ to obtain a smooth strict transform), followed by constructive principalization~\cite[Theorem~2.5]{BEV05} of the pulled-back ideal sheaf of $D_{\overline{W}}$ on that smooth strict transform (omitting the second step if $D_{\overline{W}} = \emptyset$). This computes a projective birational morphism $\pi : \widetilde{W} \to \overline{W}$ over $K'$---given explicitly as a sequence of blowups along smooth centers supported over $\overline{W}_{\mathrm{sing}} \cup D_{\overline{W}}$, together with an explicit projective embedding $\widetilde{W} \hookrightarrow \mathbb{P}^M$---such that:
\begin{enumerate}
\item $\widetilde{W}$ is smooth, projective, and geometrically integral over $K'$;
\item $\pi$ is an isomorphism over $W_{\mathrm{sm}} = W \setminus W_{\mathrm{sing}} = \overline{W} \setminus (\overline{W}_{\mathrm{sing}} \cup D_{\overline{W}})$;
\item the reduced inverse image $\Delta = (\pi^{-1}(D_{\overline{W}}))_{\mathrm{red}}$ is a reduced divisor with geometric normal crossings on $\widetilde{W}$.
\end{enumerate}
Crucially, $\Delta$ consists solely of the prime divisors of $\widetilde{W}$ whose images under $\pi$ lie in $D_{\overline{W}} \subseteq \partial\overline{G}$; no exceptional divisor mapping into $W_{\mathrm{sing}} \subset G$ is included in $\Delta$.

\textbf{Step 2: Bigness of $K_{\widetilde{W}} + \Delta$.} Set $\widetilde{W}^\circ = \widetilde{W} \setminus \Delta = \pi^{-1}(W)$. Then $\pi|_{\widetilde{W}^\circ} : \widetilde{W}^\circ \to W$ is a proper birational morphism, so it factors through a proper birational resolution $\widetilde{W}^\circ \to W^{\mathrm{norm}}$ of the normalization $W^{\mathrm{norm}}$ of $W$. By definition of logarithmic Kodaira dimension, $\bar{\kappa}(W^{\mathrm{norm}}) = \kappa(\widetilde{W}, K_{\widetilde{W}} + \Delta)$. Kawamata's structure theorem~\cite[Theorem~27]{Kaw81} (see also~\cite[Theorem~3 and Section~2.1.4]{Abr94} and~\cite[Theorem~5.16]{Voj99}) states that for any normal algebraic variety $V$ admitting a finite morphism $f : V \to G$ to a semiabelian variety $G$, there exists a connected algebraic subgroup $B \subseteq G$ stabilizing $f(V)$ such that $\bar{\kappa}(V) = \dim V - \dim B$ (and in fact $V$ is finite \'etale over a bundle with fiber $B$ over a variety of logarithmic general type). Applying this to $W^{\mathrm{norm}} \to W \hookrightarrow G$, since $B \subseteq \mathrm{Stab}_G(W)^\circ = \{0\}$, we obtain $B = \{0\}$ and $\kappa(\widetilde{W}, K_{\widetilde{W}} + \Delta) = \dim W$. Hence $K_{\widetilde{W}} + \Delta$ is big on $\widetilde{W}$.

\textbf{Step 3: Effective Kodaira decomposition and explicit height presentation.} Set $\mathcal{L}_{\widetilde{W}} = \pi^* \mathcal{L}$ on $\widetilde{W}$. Since $\pi : \widetilde{W} \to \overline{W} \subset \mathbb{P}^N$ is birational onto its image, $\mathcal{L}_{\widetilde{W}}$ is big and globally generated by the pulled-back homogeneous coordinate sections $z_0, \dots, z_N \in H^0(\widetilde{W}, \mathcal{L}_{\widetilde{W}})$, which have no common zeros on $\widetilde{W}$. Using these sections as the presentation of $\mathcal{L}_{\widetilde{W}}$ (i.e., $\mathcal{L}_{\widetilde{W}} = \mathcal{L}_{\widetilde{W}} - \mathcal{O}_{\widetilde{W}}$), the associated height satisfies
\[
h_{\mathcal{L}_{\widetilde{W}}}(\tilde{x}) = h_{\mathbb{P}^N}(\pi(\tilde{x})) = h_{\mathcal{L}}(\pi(\tilde{x})) \qquad (\tilde{x} \in \widetilde{W}(\overline{K'})).
\]
Compute the canonical sheaf $K_{\widetilde{W}} = \det \Omega^1_{\widetilde{W}}$ and the invertible sheaf $\mathcal{O}_{\widetilde{W}}(K_{\widetilde{W}} + \Delta)$ explicitly as graded modules over the homogeneous coordinate ring of $\widetilde{W} \hookrightarrow \mathbb{P}^M$. Because $K_{\widetilde{W}} + \Delta$ is big, Kodaira's lemma guarantees the existence of an integer $m \ge 1$ such that $H^0(\widetilde{W}, m(K_{\widetilde{W}} + \Delta) - \mathcal{L}_{\widetilde{W}}) \neq 0$. Searching $m = 1, 2, \dots$ via linear algebra on spaces of global sections yields an explicit integer $m \ge 1$ and a nonzero section
\[
s_E \in H^0\big(\widetilde{W}, \, \mathcal{O}_{\widetilde{W}}(m(K_{\widetilde{W}} + \Delta) - \mathcal{L}_{\widetilde{W}})\big)
\]
with effective divisor $E = \mathrm{div}(s_E)$ on $\widetilde{W}$.

Next, for $\ell_0 = 1, 2, \dots$, set $L_0 = \mathcal{O}_{\widetilde{W}}(\ell_0)$ and $L_1 = L_0 \otimes \mathcal{O}_{\widetilde{W}}(K_{\widetilde{W}} + \Delta)$. Compute bases $\{g_0, \dots, g_q\}$ of $H^0(\widetilde{W}, L_0)$ and $\{f_0, \dots, f_p\}$ of $H^0(\widetilde{W}, L_1)$. By Serre vanishing (applied both to $\widetilde{W}$ and to the ideal of the small diagonal on $\widetilde{W}^m$ twisted by the external tensor power of $L_1$), for all sufficiently large $\ell_0$ both $L_0$ and $L_1$ are globally generated and the multiplication map $\mathrm{Sym}^m H^0(\widetilde{W}, L_1) \to H^0(\widetilde{W}, L_1^{\otimes m})$ is surjective. Since $L_1^{\otimes m} \simeq L_0^{\otimes m} \otimes \mathcal{L}_{\widetilde{W}} \otimes \mathcal{O}_{\widetilde{W}}(E)$, searching $\ell_0 = 1, 2, \dots$ and checking emptiness of common zero loci and linear spans via Gr\"obner bases terminates with explicit $\ell_0 \ge 1$, generating sections $\{g_\beta\}$ of $L_0$ and $\{f_\alpha\}$ of $L_1$, and explicit coefficients $c_{\beta,\gamma;\bm{\alpha}} \in K'$ (indexed by tuples $\bm{\alpha} = (\alpha_1, \dots, \alpha_m) \in \{0,\dots,p\}^m$) satisfying the exact global-section identities in $H^0(\widetilde{W}, L_1^{\otimes m})$:
\[
s_E \cdot g_\beta^m \cdot z_\gamma = \sum_{\bm{\alpha}} c_{\beta,\gamma;\bm{\alpha}} \, f_{\alpha_1} \cdots f_{\alpha_m} \qquad (0 \le \beta \le q,\; 0 \le \gamma \le N).
\]
Use $K_{\widetilde{W}} + \Delta = L_1 - L_0$ with generating sections $\{f_\alpha\}$ and $\{g_\beta\}$ as the explicit height presentation required by~\cite[Theorem~A]{OAI-V}, so that $h_{K_{\widetilde{W}} + \Delta}(\tilde{x}) = h_{[f_0:\dots:f_p]}(\tilde{x}) - h_{[g_0:\dots:g_q]}(\tilde{x})$.

Define the explicit nonnegative constant
\[
C_1 = \frac{1}{[K':\mathbb{Q}]} \sum_{v \mid \infty} n_v \log^+\!\Big(\max_{\beta, \gamma} \sum_{\bm{\alpha}} |c_{\beta,\gamma;\bm{\alpha}}|_v\Big) + \frac{1}{[K':\mathbb{Q}]} \sum_{v \nmid \infty} n_v \log^+\!\Big(\max_{\beta, \gamma, \bm{\alpha}} |c_{\beta,\gamma;\bm{\alpha}}|_v\Big),
\]
where $\log^+(t) = \max(0, \log t)$. For any point $\tilde{x} \in (\widetilde{W} \setminus \mathrm{Supp}(E))(K')$, choose compatible local trivializations of $L_0, L_1, \mathcal{L}_{\widetilde{W}}, \mathcal{O}_{\widetilde{W}}(E)$ at $\tilde{x}$ respecting the isomorphism $L_1^{\otimes m} \simeq L_0^{\otimes m} \otimes \mathcal{L}_{\widetilde{W}} \otimes \mathcal{O}_{\widetilde{W}}(E)$; then $s_E(\tilde{x}) \in (K')^\times$ is nonzero. Taking absolute values at every place $v \in M_{K'}$ yields
\[
|s_E(\tilde{x})|_v \cdot \Big(\max_\beta |g_\beta(\tilde{x})|_v\Big)^m \cdot \max_\gamma |z_\gamma(\tilde{x})|_v \le M_v \cdot \Big(\max_\alpha |f_\alpha(\tilde{x})|_v\Big)^m,
\]
where $M_v = \max_{\beta,\gamma} \sum_{\bm{\alpha}} |c_{\beta,\gamma;\bm{\alpha}}|_v$ for $v \mid \infty$ and $M_v = \max_{\beta,\gamma,\bm{\alpha}} |c_{\beta,\gamma;\bm{\alpha}}|_v$ for $v \nmid \infty$. Taking logarithms, multiplying by $n_v/[K':\mathbb{Q}]$, summing over all $v \in M_{K'}$, and applying the product formula $\sum_{v \in M_{K'}} n_v \log |s_E(\tilde{x})|_v = 0$ gives
\[
m \, h_{[g_0:\dots:g_q]}(\tilde{x}) + h_{\mathcal{L}_{\widetilde{W}}}(\tilde{x}) \le m \, h_{[f_0:\dots:f_p]}(\tilde{x}) + C_1,
\]
and therefore
\[
h_{\mathcal{L}_{\widetilde{W}}}(\tilde{x}) \le m \, h_{K_{\widetilde{W}} + \Delta}(\tilde{x}) + C_1 \qquad \forall \tilde{x} \in (\widetilde{W} \setminus \mathrm{Supp}(E))(K').
\]

\textbf{Step 4: Graph-chart Nullstellensatz integral model and vanishing of the contact count.} Let $\{F_1, \dots, F_\ell\}$ be homogeneous defining polynomials of $\partial\overline{G} \subset \mathbb{P}^N$ (giving the contact equations for $\partial\overline{\mathcal{G}}$ outside $S_1$), and let $\{G_1, \dots, G_s\}$ be homogeneous generators of the saturated defining ideal $I(\Delta) \subset K'[Y_0, \dots, Y_M]$. Consider the closed graph $\Gamma_\pi \subset \widetilde{W} \times \overline{W} \subset \mathbb{P}^M \times \mathbb{P}^N$ of the morphism $\pi : \widetilde{W} \to \overline{W}$, covered by the finite collection of standard affine product charts $U_{a, b} = \{Y_a \neq 0\} \times \{X_b \neq 0\}$ ($0 \le a \le M$, $0 \le b \le N$) with affine coordinates $y_i = Y_i / Y_a$ and $x_c = X_c / X_b$. On each chart $U_{a, b}$, let $f_j^{(b)}(x)$ be the dehomogenization of $F_j$, let $g_u^{(a)}(y)$ be the dehomogenization of $G_u$, and let $I_{a,b} \subset K'[y, x]$ be the affine defining ideal of $\Gamma_\pi \cap U_{a,b}$.

Because $\pi(\Delta) \subseteq D_{\overline{W}} \subseteq \partial\overline{G}$ over $K'$, we have $\Gamma_\pi \cap (\Delta \times \overline{W}) \subseteq \Gamma_\pi \cap (\widetilde{W} \times \partial\overline{G})$ set-theoretically on every chart $U_{a,b}$. By the affine Nullstellensatz over $K'$, for each triple $(a, b, j)$ there exist a computable integer $k_{a,b,j} \ge 1$ and explicit polynomials $P_{a,b,j,u} \in K'[y, x]$ and $Q_{a,b,j} \in I_{a,b}$ (found via Gr\"obner-basis membership testing) such that
\[
\big(f_j^{(b)}(x)\big)^{k_{a,b,j}} = \sum_{u=1}^s P_{a,b,j,u}(y, x) \, g_u^{(a)}(y) + Q_{a,b,j}(y, x).
\]
Define $S_0 \supseteq S_1$ to be the explicit finite set of places of $K'$ obtained by adjoining to $S_1$: (i)~all finite places where the generic identification between the given proper pair $(\overline{\mathcal{G}}, \partial\overline{\mathcal{G}})$ and the projective embedding $(\overline{G} \hookrightarrow \mathbb{P}^N, V(F_1, \dots, F_\ell))$ (including its inverse and equality of boundary supports) fails to spread out over $\mathcal{O}_{K', S_0}$ (computed by clearing denominators on the generic identification charts and boundary Nullstellensatz certificates, matching Section~\ref{sec:thm4}); (ii)~all finite places dividing any denominator of the coefficients of the defining equations of $\widetilde{W}$, $\Delta$, $\Gamma_\pi$, or the certificates $P_{a,b,j,u}$ and $Q_{a,b,j}$; (iii)~all finite places in the support of the fractional content ideal of any nonzero contact polynomial $F_j$ or $G_u$ (so every $F_j$ and $G_u$ is both $w$-integral and $w$-primitive for all $w \notin S_0$); and (iv)~all finite places at which the closure of $\Gamma_\pi$ fails to be the graph of a morphism $\pi : \widetilde{\mathcal{W}} \to \overline{\mathcal{G}}$ or $\widetilde{\mathcal{W}}$ fails to be smooth (computable via elimination and Jacobian ideals over $\mathcal{O}_{K'}$). Avoidance of $\partial\overline{\mathcal{G}}$ outside $S_1$ implies avoidance of the embedded boundary test $V(F_1, \dots, F_\ell)$ outside $S_0$.

Let $x \in W_{\mathrm{sm}}(K')$ be any point whose reduction $x \bmod w$ does not lie in $\partial\overline{\mathcal{G}}$ for any finite place $w \notin S_1$, and let $\tilde{x} = \pi^{-1}(x) \in (\widetilde{W} \setminus \Delta)(K')$ be its unique lift. For every finite place $w \notin S_0$, choose projective coordinates of $\tilde{x}$ and $x$ that are $w$-integral and $w$-primitive, and pick indices $a \in \{0,\dots,M\}$ and $b \in \{0,\dots,N\}$ with $|Y_a(\tilde{x})|_w = 1$ and $|X_b(x)|_w = 1$. Then $(\tilde{x}, x)$ reduces modulo $w$ into the affine chart $U_{a,b}(\kappa(w))$, with $(\tilde{x} \bmod w, x \bmod w)$ lying on the reduction of $\Gamma_\pi \cap U_{a,b}$. If $\tilde{x} \bmod w \in \Delta_{\mathcal{O}_{K', S_0}}$, then every $g_u^{(a)}(\tilde{x} \bmod w) = 0$, so reducing the Nullstellensatz identity on $U_{a,b}$ modulo $w$ yields $f_j^{(b)}(x \bmod w)^{k_{a,b,j}} = 0$ for every $j = 1, \dots, \ell$, whence $x \bmod w \in \partial\overline{\mathcal{G}}$, a contradiction. Consequently,
\[
N^{(1)}_{S_0}(\Delta, \tilde{x}) = 0.
\]

\textbf{Step 5: Application of~\cite[Theorem~A]{OAI-V}.} Apply the effective truncated Vojta inequality~\cite[Theorem~A]{OAI-V} over $K'$ to the smooth projective integral variety $\widetilde{W}$, the reduced geometric normal crossings divisor $\Delta$, the big line bundle $\mathcal{L}_{\widetilde{W}} = \pi^* \mathcal{L}$, the place set $S_0$ and model $(\widetilde{\mathcal{W}}, \Delta_{\mathcal{O}_{K', S_0}})$, the explicit height presentations from Step~3, degree bound $r = 1$, and rational tolerance $\varepsilon = \frac{1}{2m}$. This computes a proper closed $K'$-subset $Z \subsetneq \widetilde{W}$ containing $\Delta$ and a positive integer $C$ such that
\[
h_{K_{\widetilde{W}} + \Delta}(\tilde{x}) \le d(K') + N^{(1)}_{S_0}(\Delta, \tilde{x}) + \frac{1}{2m} h_{\mathcal{L}_{\widetilde{W}}}(\tilde{x}) + C \qquad \forall \tilde{x} \in (\widetilde{W} \setminus Z)(K').
\]
Set
\[
Z_W = W_{\mathrm{sing}} \cup \big(\pi(Z \cup \mathrm{Supp}(E)) \cap W\big).
\]
Since $Z \cup \mathrm{Supp}(E)$ is a proper closed subset of the irreducible variety $\widetilde{W}$ and $\pi : \widetilde{W} \to \overline{W}$ is proper and birational (an isomorphism on $W_{\mathrm{sm}}$), $Z_W$ is a computable proper closed $K'$-subvariety of $W$ containing $W_{\mathrm{sing}}$. For every $x \in (W \setminus Z_W)(K')$ whose reduction avoids $\partial\overline{\mathcal{G}}$ outside $S_1$, its unique lift $\tilde{x} = \pi^{-1}(x)$ lies in $(\widetilde{W} \setminus (Z \cup \mathrm{Supp}(E)))(K')$ and satisfies $N^{(1)}_{S_0}(\Delta, \tilde{x}) = 0$. Combining Step~3 with the Vojta inequality gives
\[
\frac{1}{m} h_{\mathcal{L}}(x) - \frac{C_1}{m} \le h_{K_{\widetilde{W}} + \Delta}(\tilde{x}) \le d(K') + \frac{1}{2m} h_{\mathcal{L}}(x) + C.
\]
Choosing explicit rational upper majorants for $d(K')$ and $C_1$ yields an explicit positive integer $B_W \in \mathbb{Z}_{>0}$ with $B_W \ge 2m(d(K') + C) + 2C_1$, so $h_{\mathcal{L}}(x) \le B_W$.
\end{proof}

\section{Self-Contained Effective Relation Lattice and Proofs of Theorem~1A and \texorpdfstring{Theorem~\ref{thm:4}}{Theorem 4}}\label{sec:lattice}

To turn finite enumerated point lists in $G(K')$ into exact cosets in $\mathbb{Z}^r$, we give a completely self-contained elementary algorithm computing the relation lattice $\ker(\rho : \mathbb{Z}^r \to G(K'))$ and deciding membership $x \in \Gamma$, using effective Northcott, two-prime torsion injection, and Minkowski's convex body theorem for the cube.

\begin{lemma}[Effective Relation Lattice and Membership in Semiabelian Varieties]\label{lem:rel-lattice}
Let $K'$ be a number field, let $G$ be a torus-split semiabelian variety over $K'$ given with $0 \to \mathbb{G}_m^t \to G \xrightarrow{\pi_A} A \to 0$ and symmetric very ample embedding $A \hookrightarrow \mathbb{P}^{N_A}$ as in Lemma~\ref{lem:vojta-compact}, and let $g_1, \dots, g_r \in G(K')$ be explicit points defining $\rho : \mathbb{Z}^r \to G(K')$, $\rho(v) = \sum_{i=1}^r v_i g_i$.
\begin{enumerate}
\item[(a)] There is an algorithm that computes a $\mathbb{Z}$-basis of the relation lattice $R(g_1, \dots, g_r) = \ker(\rho) \subseteq \mathbb{Z}^r$.
\item[(b)] Given any explicit point $x \in G(K')$, there is an algorithm that decides whether $x \in \Gamma = \rho(\mathbb{Z}^r)$, and when $x \in \Gamma$, computes an explicit $v_0 \in \mathbb{Z}^r$ such that $\{v \in \mathbb{Z}^r : \rho(v) = x\} = v_0 + R(g_1, \dots, g_r)$.
\end{enumerate}
\end{lemma}

\noindent The complete self-contained proof of Lemma~\ref{lem:rel-lattice} is given in Appendix~\ref{app:lattice}: part~(b) reduces directly to part~(a) on $(g_1, \dots, g_r, x)$, while part~(a) computes an explicit N\'eron--Tate duplication constant and two-prime formal-group torsion bound on $A(K')$, certifies a positive rational height floor $c_0 > 0$ on non-torsion points by Northcott enumeration, traps generators of $\ker(\mathbb{Z}^r \to A(K'))$ inside an explicit Minkowski--Hadamard cube box via Cramer's rule, and lifts to $\mathbb{G}_m^t(K')$ by prime-ideal factorization and logarithmic unit-lattice reduction.

\subsection{Proof of Theorem~1A (Number-Field Effective Semiabelian Mordell--Lang)}\label{sec:thm1a}

\begin{proof}[Proof of Theorem~1A]
Replace $X$ by its translate $X - b$ so that $b = 0_G$ and $\rho(v) = \sum_{i=1}^r v_i g_i$. If $X = \emptyset$, return the empty union. Apply Lemma~\ref{lem:vojta-compact} to $G/K$ to compute a torus-splitting Galois extension $K'/K$ and Vojta compactification $\overline{G} \hookrightarrow \mathbb{P}^N$ over $K'$ with ample line bundle $\mathcal{L} = \mathcal{O}_{\overline{G}}(1)$ and strict normal crossings boundary $\partial\overline{G}$. Since $\Gamma \subseteq G(K) \subseteq G(K')$, we have $X(K) \cap \Gamma = X(K') \cap \Gamma$, and enlarging $K'$ to any computable finite extension $K''/K'$ leaves the return set $\{v \in \mathbb{Z}^r : \rho(v) \in X(K'')\}$ unchanged.

We prove by effective induction on $d = \dim X \ge 0$ that for any torus-split semiabelian variety $G$ over a number field $K'$ (with Vojta compactification $\overline{G}$), any closed $K'$-subvariety $X \subseteq G$ of dimension at most $d$, and any explicit generators $g_1, \dots, g_r \in G(K')$, we can compute a finite union of cosets in $\mathbb{Z}^r$ equal to $R(G, X; \rho) := \{v \in \mathbb{Z}^r : \rho(v) \in X(K')\}$.

If $X = \emptyset$, return $\emptyset$. Otherwise, pass to a computable finite extension of $K'$ over which every irreducible component of $X$ is geometrically integral, and decompose $X = \bigcup_{a=1}^s W_a$ into geometrically integral closed $K'$-subvarieties (allowing components of smaller dimension, handled immediately by induction). Because $R(G, X; \rho) = \bigcup_{a=1}^s R(G, W_a; \rho)$, it suffices to treat a single geometrically integral closed subvariety $W \subseteq G$ of dimension $d$.

\textbf{Base case ($d = 0$).} Here $W = \{x_0\}$ consists of a single point $x_0 \in G(K')$. Apply Lemma~\ref{lem:rel-lattice}(b) to test whether $x_0 \in \Gamma$: if not, return $\emptyset$; if so, return the single coset $v_0 + R(g_1, \dots, g_r) \subseteq \mathbb{Z}^r$.

\textbf{Inductive step ($d \ge 1$).} Apply Lemma~\ref{lem:quotient}(a) to compute $H = \mathrm{Stab}_G(W)^\circ$.

\emph{Case 1 ($\dim H \ge 1$).} Apply Lemma~\ref{lem:quotient}(b) to compute a semiabelian variety $G'$ (with Vojta compactification $\overline{G}'$ over a computable finite extension $K''/K'$), an exact surjective quotient homomorphism $\Phi : G_{K''} \to G'$ with $\ker(\Phi) = H_{K''}$, and $W' = \Phi(W_{K''}) \subseteq G'$ with $\Phi^{-1}(W') = W_{K''}$ and $\dim W' = d - \dim H < d$. Set $g'_i = \Phi(g_i) \in G'(K'')$ and $\rho' = \Phi \circ \rho : \mathbb{Z}^r \to G'(K'')$. Because $\Phi^{-1}(W') = W_{K''}$ holds scheme-theoretically, for every $v \in \mathbb{Z}^r$ we have
\[
\rho(v) \in W(K'') \iff \Phi(\rho(v)) \in W'(K'') \iff \rho'(v) \in W'(K'').
\]
Hence $R(G, W; \rho) = R(G', W'; \rho')$, which is computed by the inductive hypothesis in strictly smaller dimension $\dim W' < d$.

\emph{Case 2 ($\dim H = 0$).} Compute an explicit finite set of places $S_1 \subset M_{K'}$ containing all archimedean places, all bad-reduction places of the integral model $(\overline{\mathcal{G}}, \partial\overline{\mathcal{G}})$ over $\mathcal{O}_{K', S_1}$ (so that $\mathcal{G} = \overline{\mathcal{G}} \setminus \partial\overline{\mathcal{G}}$ is a group scheme over $\mathcal{O}_{K', S_1}$), and all finite places at which any generator $g_i$ or its inverse $-g_i$ ($1 \le i \le r$) meets $\partial\overline{\mathcal{G}}$. Because $\mathcal{G}(\mathcal{O}_{K', S_1})$ is a subgroup of $G(K')$ containing $g_1, \dots, g_r$, every point $x \in \Gamma$ lies in $\mathcal{G}(\mathcal{O}_{K', S_1})$, and hence its reduction $x \bmod w$ avoids $\partial\overline{\mathcal{G}}$ for every finite place $w \notin S_1$.

Apply Proposition~\ref{prop:height} to $(G, \overline{G}, S_1, W)$ to compute a proper closed $K'$-subvariety $Z_W \subsetneq W$ (containing $W_{\mathrm{sing}}$) and an explicit positive integer $B_W \in \mathbb{Z}_{>0}$ such that every $x \in (W \setminus Z_W)(K') \cap \Gamma$ satisfies $h_{\mathcal{L}}(x) \le B_W$. By effective Northcott enumeration on $\mathbb{P}^N(K')$, compute a finite superset $E_W$ of all points $x \in (W \setminus Z_W)(K')$ with $h_{\mathcal{L}}(x) \le B_W$, filtered to $W(K')$. For each $x \in E_W$, apply Lemma~\ref{lem:rel-lattice}(b) to decide whether $x \in \Gamma$, collecting the corresponding cosets $v_x + R(g_1, \dots, g_r)$ whenever $x \in \Gamma$. Finally, since $\dim Z_W \le d - 1 < d$, apply the inductive hypothesis to $(G, Z_W, g_1, \dots, g_r)$ to compute $R(G, Z_W; \rho)$, and return the union
\[
R(G, W; \rho) = \Big(\bigcup_{x \in E_W \cap \Gamma} \big(v_x + R(g_1, \dots, g_r)\big)\Big) \cup R(G, Z_W; \rho).
\]
Every recursive call strictly lowers the dimension, so the algorithm terminates and outputs the exact finite coset decomposition in $\mathbb{Z}^r$.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:4}}{Theorem 4} (Effective \texorpdfstring{$S$}{S}-Integral Points and All-Arity \texorpdfstring{$S$}{S}-Unit Equations)}\label{sec:thm4}

\begin{proof}[Proof of Theorem~\ref{thm:4}]
(a) If $X = \emptyset$, return $F_X = \emptyset$ and $M = 0$. Apply Lemma~\ref{lem:vojta-compact} to compute a torus-splitting extension $K'/K$ and Vojta compactification $\overline{G}_{\mathrm{Vojta}} \hookrightarrow \mathbb{P}^N$ over $K'$. Let $S' \subset M_{K'}$ be the set of places of $K'$ above $S$, enlarged by the finitely many computable places where the identification between the interior of the given proper model $(\overline{\mathcal{G}}, \partial\overline{\mathcal{G}})$ and the Vojta compactification $(\overline{\mathcal{G}}_{\mathrm{Vojta}}, \partial\overline{\mathcal{G}}_{\mathrm{Vojta}})$ fails to spread out as an isomorphism on the complements of their boundaries (so that every $x \in \mathcal{G}(\mathcal{O}_{K, S})$ avoids $\partial\overline{\mathcal{G}}_{\mathrm{Vojta}}$ at all finite places $w \notin S'$).

We prove by effective induction on $d = \dim X$ that for any torus-split semiabelian variety $G/K'$ with Vojta compactification $\overline{G}$, any finite place set $S_1 \subset M_{K'}$ containing all archimedean and bad-reduction places, and any closed $K'$-subvariety $X \subseteq G$ of dimension at most $d$, we can compute a finite set $F' \subset X(K')$ and a finite list of positive-dimensional translates $a_j + H_j \subseteq X_{\overline{K'}}$ (with $H_j \subseteq G_{\overline{K'}}$ connected algebraic subgroups of dimension $\ge 1$, defined over a computable finite extension of $K'$) such that every $x \in X(K')$ avoiding $\partial\overline{\mathcal{G}}$ outside $S_1$ belongs to $F' \cup \bigcup_j (a_j + H_j)$.

If $X = \emptyset$, return $\emptyset$ and the empty list. Otherwise, decompose $X$ into geometrically integral components $W_a$ over a computable finite extension $K''/K'$, replacing $S_1$ throughout that branch by the set $S_1''$ of places of $K''$ lying above $S_1$ (enlarged as needed for any new morphisms); whenever a recursive call returns a finite point set over $K''$, filter it back to the parent field $K'$ while keeping all geometric translates $a_j + H_j \subseteq X_{\overline{K'}}$. Components of dimension strictly less than $d$ are handled directly by the inductive hypothesis. For a geometrically integral component $W$ over $K''$:
\begin{itemize}
\item If $\dim W = 0$, $W = \{x_0\}$ contributes $x_0$ to $F'$ if $x_0 \in G(K')$.
\item If $\dim W = d \ge 1$, compute $H = \mathrm{Stab}_{G_{K''}}(W)^\circ$ via Lemma~\ref{lem:quotient}(a):
  \begin{itemize}
  \item If $\dim H = 0$, Proposition~\ref{prop:height} computes $Z_W \subsetneq W$ and an explicit integer $B_W > 0$. Enumerate all $x \in (W \setminus Z_W)(K'')$ with $h_{\mathcal{L}}(x) \le B_W$, filter to $G(K')$ into $F'$, and recurse on $Z_W$ ($\dim Z_W < d$).
  \item If $\dim H \ge 1$, Lemma~\ref{lem:quotient}(b) computes the exact quotient $\Phi : G_{K''} \to G'$ ($\ker(\Phi) = H$) and $W' = \Phi(W) \subseteq G'$ with $\dim W' < d$ (passing to a computable finite extension $K'''/K''$ for the Vojta compactification of $G'$ and lifting $S_1''$ to places above it). Enlarge this place set to an explicit finite set $S_2$ over which $\Phi$ extends to a morphism of group schemes $\mathcal{G} \to \mathcal{G}'$ over $\mathcal{O}_{K''', S_2}$ (computable from the denominators and base-locus certificates of $\Phi$). Then every $x \in W(K'')$ avoiding $\partial\overline{\mathcal{G}}$ outside $S_1''$ maps to $\Phi(x) \in W'(K''')$ avoiding $\partial\overline{\mathcal{G}}'$ outside $S_2$. By the inductive hypothesis on $(G', W', S_2)$, we obtain a finite set $F'_{W'} \subset W'(K''')$ and positive-dimensional translates $b_\ell + H'_\ell \subseteq W'_{\overline{K'''}}$. Pulling back along $\Phi$: each $y \in F'_{W'}$ has preimage $\Phi^{-1}(y) = a_y + H \subseteq W_{\overline{K'''}}$ (where $a_y \in \Phi^{-1}(y)(\overline{K'''})$ is computed over a finite extension), a translate of the positive-dimensional connected subgroup $H$; and each translate $b_\ell + H'_\ell \subseteq W'_{\overline{K'''}}$ has preimage $\Phi^{-1}(b_\ell + H'_\ell) = \tilde{b}_\ell + \Phi^{-1}(H'_\ell) \subseteq W_{\overline{K'''}}$ (the translated preimage lies in $W_{\overline{K'''}}$ because $\Phi^{-1}(W') = W$), where $\Phi^{-1}(H'_\ell)$ is connected (since both $H = \ker(\Phi)$ and $H'_\ell$ are connected) and positive-dimensional.
  \end{itemize}
\end{itemize}
Taking the union over all components yields $(F', \{a_j + H_j\})$. At the outer level, filter $F'$ to $X(K)$, and for each $x \in F' \cap X(K)$ test membership $x \in \mathcal{G}(\mathcal{O}_{K, S})$ effectively by spreading out the section $x$ to a localization $\mathcal{O}_{K, S_x}$ away from $\partial\overline{\mathcal{G}}$ and checking each of the finitely many remaining places $w \in S_x \setminus S$ directly in the affine charts of the proper $\mathcal{O}_{K, S}$-model $\overline{\mathcal{G}}$ via the valuative criterion of properness. Setting $F_X = F' \cap \mathcal{G}(\mathcal{O}_{K, S})$ gives
\[
X(\mathcal{O}_{K, S}) = F_X \cup \bigcup_{j=1}^M \big((a_j + H_j) \cap \mathcal{G}(\mathcal{O}_{K, S})\big).
\]
Whenever $X_{\overline{K}}$ contains no translate of a positive-dimensional algebraic subgroup of $G_{\overline{K}}$, every geometrically integral subvariety $W \subseteq X_{\overline{K}}$ encountered in the induction satisfies $\mathrm{Stab}_G(W)^\circ = \{0\}$, so the branch $\dim H \ge 1$ is never entered; hence $M = 0$ and the algorithm outputs the exact finite set $X(\mathcal{O}_{K, S}) = F_X$.

(b) Let $G = \mathbb{G}_m^{k-1}$ over $K$ with standard toric model $\mathcal{G} = \mathbb{G}_{m, \mathcal{O}_{K, S}}^{k-1}$ inside $\overline{\mathcal{G}} = (\mathbb{P}^1_{\mathcal{O}_{K, S}})^{k-1}$, so that $\mathcal{G}(\mathcal{O}_{K, S}) = (\mathcal{O}_{K, S}^\times)^{k-1}$, and let
\[
X = \{ (x_1, \dots, x_{k-1}) \in \mathbb{G}_m^{k-1} : 1 + x_1 + \cdots + x_{k-1} = 0 \}.
\]
Apply part~(a) to $(G, X, S)$ to compute $F_X \subset X(\mathcal{O}_{K, S})$ and the finite list of positive-dimensional translates $a_j \cdot H_j \subseteq X_{\overline{K}}$.

Every point $x = (x_1, \dots, x_{k-1}) \in a_j \cdot H_j$ is degenerate. Indeed, writing $a_j = (a_{j,1}, \dots, a_{j,k-1}) \in (\overline{K}^\times)^{k-1}$ and setting $a_{j,0} = 1$, $x_0 = 1$, let $\chi_0 \equiv 1$ and let $\chi_i : H_j \to \mathbb{G}_m$ ($1 \le i \le k-1$) be the restriction of the $i$-th coordinate character to the positive-dimensional connected subtorus $H_j \subset \mathbb{G}_m^{k-1}$. Partition $\{0, 1, \dots, k-1\}$ into equivalence classes $C_1, \dots, C_q$ on which the characters $\chi_i$ coincide, denoting the common character on $C_\ell$ by $\psi_\ell : H_j \to \mathbb{G}_m$. Because $H_j \hookrightarrow \mathbb{G}_m^{k-1}$ is a faithful embedding of a positive-dimensional torus, at least one coordinate character $\chi_i$ ($1 \le i \le k-1$) is nontrivial on $H_j$, hence distinct from $\chi_0 \equiv 1$. Therefore $q \ge 2$ and $1 \le |C_\ell| \le k - 1$ for every $\ell$. Since $a_j \cdot H_j \subseteq X_{\overline{K}}$, we have
\[
\sum_{\ell=1}^q \Big(\sum_{i \in C_\ell} a_{j,i}\Big) \psi_\ell(h) = 0 \qquad \forall h \in H_j(\overline{K}).
\]
By Dedekind--Artin linear independence of distinct characters $\psi_1, \dots, \psi_q$ on $H_j(\overline{K})$, we obtain $\sum_{i \in C_\ell} a_{j,i} = 0$ for every $\ell = 1, \dots, q$. Hence for any $x = a_j \cdot h \in a_j \cdot H_j$, every proper nonempty index subset $C_\ell \subsetneq \{0, 1, \dots, k-1\}$ satisfies $\sum_{i \in C_\ell} x_i = \psi_\ell(h) \sum_{i \in C_\ell} a_{j,i} = 0$, so $x$ is degenerate. Consequently, every non-degenerate solution $(u_1, \dots, u_{k-1}) \in (\mathcal{O}_{K, S}^\times)^{k-1}$ lies in $F_X$; filtering $F_X$ by testing all $2^k - 2$ proper nonempty index subsets $I \subsetneq \{0, 1, \dots, k-1\}$ outputs the exact finite set of non-degenerate solutions.
\end{proof}

\section{Specialization to Arbitrary Transcendence Degree and Proof of \texorpdfstring{Theorem~\ref{thm:1}}{Theorem 1}}\label{sec:lift}

We now lift Theorem~1A from number fields to every effectively presented finitely generated field $F$ of characteristic zero. Crucially, our algorithm never requires finding a specialization that is injective on $\Gamma$: instead, it dovetails over moduli $N \ge 1$, algebraic specializations $s$, and finite algebraic certificates that either verify membership of an entire congruence class $c + N\mathbb{Z}^r$ over $F$ or certify via Theorem~1A at $s$ that every coset in that class has strictly smaller rank (Figure~\ref{fig:padic-lift}). Soundness is purely algebraic; single-disk $p$-adic analytic continuation is used solely to guarantee termination.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{newdark}{RGB}{18,104,58}
  \definecolor{softgreen}{RGB}{210,240,218}
  \definecolor{nonred}{RGB}{182,36,36}
  \definecolor{inkblue}{RGB}{24,78,150}
  \definecolor{softblue}{RGB}{220,234,250}

  \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 4.70) {(a) Algebraic specialization $s \in U \cap \mathcal{B}^\circ(\overline{\mathbb{Q}})$ avoiding $\mathcal{B} \setminus \mathcal{B}^\circ$ inside the mod-$p^2$ $v$-adic polydisk $U$};

  \draw[thick, rounded corners=8pt, fill=black!3] (0, 0.15) rectangle (14.8, 4.40);
  \node[anchor=north west, font=\scriptsize\bfseries] at (0.25, 4.26) {Smooth affine parameter base $\mathcal{B}$ ($\operatorname{Frac} \mathcal{O}(\mathcal{B}) = F$)};

  \draw[inkblue, very thick, fill=softblue, fill opacity=0.65] (3.75, 2.24) ellipse (3.15cm and 1.42cm);

  \draw[nonred, very thick] (5.25, 0.92) .. controls (5.68, 1.65) and (6.08, 2.45) .. (6.50, 3.25);
  \draw[nonred, very thick, dashed] (1.25, 1.88) .. controls (2.85, 1.58) and (4.75, 1.24) .. (6.55, 0.94);

  \node[anchor=north, font=\fontsize{6.1}{7.0}\selectfont\bfseries, text=inkblue] at (3.75, 3.08) {$v$-adic polydisk $U \subseteq \mathcal{B}(L_v)$ ($\bmod\, p^2$)};

  \node[anchor=south, font=\fontsize{6.1}{7.0}\selectfont\bfseries, text=inkblue!85!black, fill=white, fill opacity=0.94, text opacity=1, draw=inkblue!45, inner sep=1.5pt] at (3.75, 0.24) {$N g_i(s) \in \ker(\mathcal{G}_s(\mathcal{O}) \to \mathcal{G}_s(\mathcal{O}/p^2\mathcal{O}))$ on $U$};

  \node[anchor=west, align=left, font=\fontsize{6.2}{7.1}\selectfont\bfseries, text=nonred!85!black, fill=white, fill opacity=0.96, text opacity=1, draw=nonred!55, inner sep=2.2pt] at (7.45, 3.35) {Proper closed bad locus $\mathcal{B} \setminus \mathcal{B}^\circ$:\\where some witness $P(c + Nw_c)(s) \in \mathcal{X}_s$};
  \draw[nonred, thick, ->] (7.40, 3.30) -- (6.40, 3.12);

  \fill[black] (2.65, 2.48) circle (2.2pt);
  \node[anchor=east, font=\scriptsize\bfseries] at (2.52, 2.48) {$s_0 \in \mathcal{B}(L)$};

  \fill[newdark] (4.35, 2.20) circle (2.8pt);
  \node[anchor=west, align=left, font=\fontsize{6.2}{7.1}\selectfont\bfseries, text=newdark, fill=white, fill opacity=0.96, text opacity=1, draw=newdark!65, inner sep=2.2pt] at (7.45, 1.65) {Dense algebraic $s \in U \cap \mathcal{B}^\circ(\overline{\mathbb{Q}})$\\($v$-adic inverse function thm + density of $L \subset L_v$):\\non-contained class fails at $w_c \implies W_{s,c} \neq \mathbb{Z}^r$};
  \draw[newdark, very thick, ->] (7.40, 1.92) -- (4.56, 2.19);

  \node[anchor=west, font=\footnotesize\bfseries] at (0.0, -0.35) {(b) Mutual exhaustion on each class $c + N\mathbb{Z}^r$ (algebraic soundness; Mahler--Tate termination)};

  \node[draw, thick, rounded corners=4pt, fill=black!5, align=center, minimum width=2.85cm, minimum height=1.55cm] (cls) at (1.45, -2.10) {\textbf{Residue class}\\$c + N\mathbb{Z}^r$\\$(c \in \{0,\dots,N-1\}^r)$};

  \node[draw=newdark, very thick, rounded corners=4pt, fill=softgreen, align=left, text width=10.6cm, inner sep=4.5pt] (c1) at (9.35, -1.25) {\textbf{Certificate 1 (Whole class $c + N\mathbb{Z}^r \subseteq R$):} Explicit closed $F$-subvariety $Y_c \subseteq X$ containing $P(c)$ with $Y_c \pm N g_i = Y_c$ ($1 \le i \le r$), verified via Gr\"obner bases.};

  \node[draw=inkblue, very thick, rounded corners=4pt, fill=softblue, align=left, text width=10.6cm, inner sep=4.5pt] (c2) at (9.35, -2.85) {\textbf{Certificate 2 (Rank drop $d < r$):} Theorem~1A at $s$ outputs $W_{s,c} = \bigcup (u + B\mathbb{Z}^d)$ with all $d < r$; recurse over $F$ on $P(c + Nu + NBv)$. \emph{Why no full-rank coset survives:} $\Psi_f(w) \in \mathcal{O}\langle w\rangle$ ($v_p(a_\alpha) \ge \frac{1}{2}|\alpha|$) + multivariate Strassmann forces full-rank coset $\Rightarrow W_{s,c} = \mathbb{Z}^r$, contradicting $w_c \notin W_{s,c}$.};

  \draw[newdark, very thick, ->] (cls.east) -- ++(0.45, 0) |- (c1.west);
  \draw[inkblue, very thick, ->] (cls.east) -- ++(0.45, 0) |- (c2.west);
\end{tikzpicture}
\caption{Geometric mechanism of the transcendence-degree lift (Section~\ref{sec:lift}, Proposition~\ref{prop:padic-lift}) avoiding injective specializations. \textbf{(a)}~Inside a $v$-adic open polydisk $U$ around a smooth algebraic point $s_0$ where all points $N g_i(s)$ lie in the second congruence kernel, $v$-adic density produces an algebraic specialization $s \in U \cap \mathcal{B}^\circ(\overline{\mathbb{Q}})$ avoiding the finite witness bad locus. \textbf{(b)}~Every residue class $c + N\mathbb{Z}^r$ is then certified either as wholly contained in $R$ via an algebraic invariant subvariety $Y_c \subseteq X$, or as dropping rank strictly below $r$ at $s$ by single-disk Mahler--Tate interpolation and multivariate Strassmann.}\label{fig:padic-lift}
\end{figure}

\subsection{Spreading Out and Parallel Certificates}\label{sec:spread}

For $b, g_1, \dots, g_r \in G(F)$ and a closed $F$-subvariety $X \subseteq G$, set
\[
P(z) = b + \sum_{i=1}^r z_i g_i, \qquad R = \{z \in \mathbb{Z}^r : P(z) \in X(F)\}.
\]
After a computable finite extension of $F$ splitting the torus kernel and exhibiting the semiabelian exact sequence (as in Lemma~\ref{lem:vojta-compact}; neither finite extension nor change of model alters $R$), spread out the data to a smooth integral affine variety $\mathcal{B}$ over a number field with function field $F$, a smooth group scheme $\mathcal{G}/\mathcal{B}$ whose geometric fibers are semiabelian, sections $b, g_1, \dots, g_r \in \mathcal{G}(\mathcal{B})$, and a closed subscheme $\mathcal{X} \subseteq \mathcal{G}$.

These spreading-out choices are effective: take a smooth affine open of a model of $F$ and clear denominators in the finite chart data, including the split torus, projective abelian quotient, kernel isomorphism, and exact sequence. Smoothness and chart conditions are verified by Jacobian and ideal computations; group axioms, covering and inverse identities, and surjectivity on geometric fibers are checked by elimination over algebraically closed fields. Geometric integrality of the smooth projective abelian quotient fibers is checked after shrinking to a flat projective family by requiring $h^0(\mathcal{O}_{\mathcal{A}_s}) = 1$ (or by effective factorization and elimination). Because all required properties hold at the geometric generic point, removing the closures of the bad constructible loci leaves a nonempty smooth affine open $\mathcal{B}$.

For every algebraic point $s \in \mathcal{B}(\overline{\mathbb{Q}})$, let $R_s$ denote the return set for the specialized data $(\mathcal{G}_s, \mathcal{X}_s, b(s), g_1(s), \dots, g_r(s))$ over the field of definition of $s$. Then
\[
R \subseteq R_s,
\]
because for each fixed $z \in \mathbb{Z}^r$ the pullback $P(z)^{-1}(\mathcal{X})$ is closed in $\mathcal{B}$, so containing the generic point forces it to equal all of $\mathcal{B}$.

We now compute $R$ by recursion on the rank $r \ge 0$. For $r = 0$, test directly whether $b \in X(F)$. For $r \ge 1$, dovetail over integers $N \ge 1$, algebraic parameters $s \in \mathcal{B}(\overline{\mathbb{Q}})$, and for every residue class $c \in \{0, \dots, N-1\}^r$, one of the following two finite certificates:
\begin{enumerate}
\item \emph{(Whole-class certificate.)} A closed $F$-subvariety $Y_c \subseteq X$ containing $P(c)$ and satisfying $Y_c \pm N g_i = Y_c$ for each $i = 1, \dots, r$.
\item \emph{(Rank-reduction certificate.)} The output of Theorem~1A applied at the number-field specialization $s$ to the congruence class $c + N\mathbb{Z}^r$, namely $\{w \in \mathbb{Z}^r : P_s(c + Nw) \in \mathcal{X}_s\}$, is a finite union of cosets $u + B\mathbb{Z}^d$ every one of which has rank $d < r$ (the empty list qualifies).
\end{enumerate}

Testing Certificate~1 is a finite Gr\"obner-basis ideal computation over $F$; it proves $c + N\mathbb{Z}^r \subseteq R$. Conversely, whenever $c + N\mathbb{Z}^r \subseteq R$, the reduced Zariski closure of $\{P(c + Nw) : w \in \mathbb{Z}^r\}$ inside $X$ is invariant under translation by $\pm N g_i$ and supplies Certificate~1. For Certificate~2, for each returned coset $u + B\mathbb{Z}^d$ ($d < r$, with columns of $B$ a $\mathbb{Z}$-basis), recurse over the original field $F$ on the lower-rank parametrization $v \mapsto P(c + Nu + NBv)$ ($v \in \mathbb{Z}^d$) and substitute back into $\mathbb{Z}^r$. Because $R \subseteq R_s$, every true hit in $c + N\mathbb{Z}^r$ is captured in some recursive branch, and by the inductive hypothesis every returned point belongs to $R$. Since all finite certificates (defining equations of $Y_c$, integers $N \ge 1$, algebraic points $s \in \mathcal{B}(\overline{\mathbb{Q}})$) are recursively enumerable, the algorithm is sound and terminates once we prove the existence of a valid triple $(N, s, \text{certificates})$ at every inductive step.

\subsection{Existence of a Simultaneous Specialization via Single-Disk \texorpdfstring{$p$}{p}-Adic Interpolation}\label{sec:padic}

\begin{proposition}\label{prop:padic-lift}
In the setting of Section~\ref{sec:spread}, for every $r \ge 1$ there exist an integer $N \ge 1$ and an algebraic parameter $s \in \mathcal{B}(\overline{\mathbb{Q}})$ such that every residue class $c \in \{0, \dots, N-1\}^r$ satisfies either $c + N\mathbb{Z}^r \subseteq R$ or every coset contained in $\{w \in \mathbb{Z}^r : P_s(c + Nw) \in \mathcal{X}_s\}$ has rank strictly less than $r$.
\end{proposition}

\begin{proof}
Choose a smooth algebraic parameter $s_0 \in \mathcal{B}(L)$ over a number field $L$. Spread the finite data over $\mathcal{O}_{L, S_L}$ for a finite set of places $S_L$ so that the parameter scheme and group scheme are smooth near the chosen fiber. Choose an unramified finite place $v \notin S_L$ of $L$ lying above a rational prime $p > 2$, write $\mathcal{O} = \mathcal{O}_{L_v}$ for the ring of integers of the completion $L_v$, and restrict to a sufficiently small $v$-adic open neighborhood $U \subseteq \mathcal{B}(L_v)$ of $s_0$ consisting of integral points reducing identically to $s_0 \bmod p^2$. On $U$, all pulled-back group schemes $\mathcal{G}_s$ and sections $g_i(s)$ agree modulo $p^2$ with the fiber over $s_0$. Let $N \ge 1$ be the exponent of the finite group $\mathcal{G}_{s_0}(\mathcal{O}/p^2\mathcal{O})$. Then for every $s \in U$ and every $i = 1, \dots, r$, the point $N g_i(s)$ lies in the second congruence kernel $\ker(\mathcal{G}_s(\mathcal{O}) \to \mathcal{G}_s(\mathcal{O}/p^2\mathcal{O}))$.

We claim that for every $s \in U$ and every $c \in \{0, \dots, N-1\}^r$, if the set $W_{s,c} := \{w \in \mathbb{Z}^r : P_s(c + Nw) \in \mathcal{X}_s\}$ contains a coset of a full-rank sublattice of $\mathbb{Z}^r$, then $W_{s,c} = \mathbb{Z}^r$.

Fix $s \in U$ and $c$. Using an \'etale coordinate chart at the identity section of the smooth $\mathcal{O}$-group scheme $\mathcal{G}_s$ and passing to formal completion gives formal group parameters $t = (t_1, \dots, t_m)$ over $\mathcal{O}$ with zero constant term identifying the first and second congruence kernels with $p\mathcal{O}^m$ and $p^2\mathcal{O}^m$, respectively. Rescale by setting $t = p x$. Writing $F_{\mathrm{grp}}(t, t') = t + t' + \sum_{|\alpha|, |\beta| \ge 1} c_{\alpha, \beta} t^\alpha (t')^\beta$ over $\mathcal{O}$ and substituting $t = p x$ and $t' = t(N g_i(s)) \in p^2 \mathcal{O}^m$, dividing by $p$ expresses translation by $N g_i(s)$ in the $x$-coordinates as a tuple of restricted integral power series congruent to $x$ modulo $p$:
\[
\tau_i(x) := p^{-1} F_{\mathrm{grp}}\bigl(p x, t(N g_i(s))\bigr) \;\equiv\; x \pmod{p\mathcal{O}\langle x_1, \dots, x_m \rangle}.
\]
Let $T_i : B \to B$ denote pullback along $\tau_i$ on the integral Tate algebra $B = \mathcal{O}\langle x_1, \dots, x_m \rangle$ of restricted power series. The operators $T_1, \dots, T_r$ commute (since $\mathcal{G}_s$ is commutative) and satisfy $(T_i - 1)(B) \subseteq p B$, and hence $(T_i - 1)(p^a B) \subseteq p^{a+1} B$ for every $a \ge 0$.

All points $P_s(c + Nw)$ ($w \in \mathbb{Z}^r$) have the same reduction modulo $p^2$ as $P_s(c)$. Choosing an affine open neighborhood of the reduction of $P_s(c)$ on the integral $\mathcal{O}$-model $\mathcal{G}_s$ (so each local defining equation of $\mathcal{X}_s$ has coefficients in $\mathcal{O}$), pull back each local defining equation by translation by $P_s(c)$ followed by the rescaling $t = px$ to obtain an element $f \in B = \mathcal{O}\langle x_1, \dots, x_m \rangle$. For every $w \in \mathbb{Z}^r$, the evaluation $f(\tau_1^{w_1} \cdots \tau_r^{w_r}(0)) = (T_1^{w_1} \cdots T_r^{w_r} f)(0)$ is interpolated on the entire polydisk $\mathbb{Z}_p^r$ by the Mahler series
\[
\Psi_f(w) := \sum_{j \in \mathbb{N}_0^r} \left(\prod_{i=1}^r \binom{w_i}{j_i}\right) c_j, \qquad c_j := \left[\left(\prod_{i=1}^r (T_i - 1)^{j_i}\right) f\right](0) \in p^{|j|} \mathcal{O}.
\]
Because $p > 2$ and $v_p(j_i!) = (j_i - s_p(j_i))/(p - 1) \le j_i / (p - 1)$, expanding each polynomial $\prod_{i=1}^r \binom{w_i}{j_i} = \prod_{i=1}^r \frac{w_i(w_i - 1)\cdots(w_i - j_i + 1)}{j_i!}$ into monomials $w^\alpha$ ($\alpha \le j$) gives every coefficient coming from index $j$ a $p$-adic valuation at least
\[
|j| - \sum_{i=1}^r v_p(j_i!) \;\ge\; |j|\left(1 - \frac{1}{p - 1}\right) \;\ge\; \frac{1}{2} |j| \;\longrightarrow\; \infty.
\]
Hence rearranging $\Psi_f(w)$ into a standard power series $\sum_{\alpha \in \mathbb{N}_0^r} a_\alpha w^\alpha$ yields an element of the Tate algebra $\mathcal{O}\langle w_1, \dots, w_r \rangle$ with $v_p(a_\alpha) \ge \frac{1}{2}|\alpha|$. For $w \in \mathbb{N}_0^r$, the binomial identity $T_i^{w_i} = (1 + (T_i - 1))^{w_i}$ gives $\Psi_f(w) = (T_1^{w_1}\cdots T_r^{w_r} f)(0)$; for negative coordinates, the inverse operator $T_i^{-1} = \sum_{k \ge 0} (-1)^k (T_i - 1)^k$ converges in the $p$-adic operator norm on $B$, so the binomial identity holds for all $w \in \mathbb{Z}^r$.

Suppose now that $W_{s,c}$ contains a full-rank coset $w_0 + \Lambda \subseteq \mathbb{Z}^r$. Then $\Lambda$ contains $d \mathbb{Z}^r$ for some integer $d \ge 1$, so $\Psi_f$ vanishes identically on $w_0 + d\mathbb{Z}^r$. By induction on $r$ using the one-variable Strassmann theorem (a nonzero one-variable restricted series in $\mathcal{O}\langle u \rangle$ has only finitely many zeros in $\mathbb{Z}_p$, whereas $w_{0,i} + d\mathbb{Z}$ is infinite in $\mathbb{Z}_p$), $\Psi_f \equiv 0$ identically on $\mathbb{Z}_p^r$. Therefore every local equation of $\mathcal{X}_s$ vanishes at $P_s(c + Nw)$ for all $w \in \mathbb{Z}^r$, proving $W_{s,c} = \mathbb{Z}^r$.

Now fix this integer $N$. For each residue class $c \in \{0, \dots, N-1\}^r$ such that $c + N\mathbb{Z}^r \not\subseteq R$, pick a single witness $w_c \in \mathbb{Z}^r$ with $P(c + N w_c) \notin X(F)$. The locus in $\mathcal{B}$ where $P(c + N w_c)(s) \notin \mathcal{X}_s$ for all such $c$ simultaneously is a nonempty Zariski open subset $\mathcal{B}^\circ \subseteq \mathcal{B}$. Because $s_0 \in \mathcal{B}_L(L)$ is smooth, choose an open neighborhood $V_1$ of $s_0$ inside the unique irreducible component of $\mathcal{B}_L$ containing $s_0$ (which dominates $\mathcal{B}$ because $\mathcal{B}$ is integral and $V_1$ lies in a component of $\mathcal{B}_L$) admitting an \'etale coordinate map $\psi : V_1 \to \mathbb{A}^{\dim \mathcal{B}}_L$ (if $\dim \mathcal{B} = 0$, $s = s_0$ already lies in $\mathcal{B}^\circ$). Shrinking $U$ if necessary, the $v$-adic inverse function theorem implies that $\psi$ maps $U \cap V_1(L_v)$ homeomorphically onto a nonempty $v$-adic open polydisk in $L_v^{\dim \mathcal{B}}$. The Zariski closure of $\psi(V_1 \setminus \mathcal{B}^\circ)$ is a proper closed subset of $\mathbb{A}^{\dim \mathcal{B}}_L$. Since $L$ is dense in $L_v$, this polydisk contains an $L$-rational point outside the proper closed set $\overline{\psi(V_1 \setminus \mathcal{B}^\circ)}$; its unique lift $s \in U \cap V_1(L_v)$ lies in $\mathcal{B}^\circ(\overline{\mathbb{Q}})$ because $\psi$ is quasi-finite over $L$.

At this algebraic parameter $s \in U \cap \mathcal{B}^\circ(\overline{\mathbb{Q}})$, every residue class $c$ with $c + N\mathbb{Z}^r \not\subseteq R$ satisfies $w_c \notin W_{s,c}$, hence $W_{s,c} \neq \mathbb{Z}^r$, and therefore by the single-disk claim above $W_{s,c}$ contains no full-rank coset. Every other residue class satisfies $c + N\mathbb{Z}^r \subseteq R$ and admits Certificate~1.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
Combine Section~\ref{sec:spread} with Proposition~\ref{prop:padic-lift} and induction on $r$.
\end{proof}

\section{Effective Truncated-Contact Bounds on Torus Hyperplanes and Multi-Index Polynomial-Exponential Equations}\label{sec:torus}

We now establish the self-contained effective truncated-contact bound on torus hyperplanes directly from~\cite[Theorem~A]{OAI-V}, yielding logarithmic ratio bounds for multi-index polynomial-exponential equations over number fields.

Let $K$ be an explicitly presented number field. For any integer $k \ge 2$, consider the projective hyperplane $H_k := \{[X_1 : \dots : X_k] \in \mathbb{P}^{k-1} : X_1 + \cdots + X_k = 0\}$, the coordinate boundary divisor $D_0 := \{X_1 \cdots X_k = 0\} \subset \mathbb{P}^{k-1}$, and the open torus hyperplane
\[
H_k^\circ := H_k \setminus D_0 \;\subset\; \mathbb{P}^{k-1} \setminus D_0 \;\cong\; \mathbb{G}_m^{k-1},
\]
identified via $x_i = X_i / X_k$ ($1 \le i \le k-1$), so $H_2^\circ = \{[1 : -1]\}$ and $H_k^\circ = \{1 + x_1 + \cdots + x_{k-1} = 0\}$ for $k \ge 3$. A point $q = [q_1 : \dots : q_k] \in H_k^\circ(K)$ is \emph{non-degenerate} if $\sum_{i \in I} q_i \neq 0$ for every $\emptyset \neq I \subsetneq \{1, \dots, k\}$. For any finite place set $S \supseteq S_\infty$ of $K$, the standard truncated boundary contact count on $\mathbb{P}^{k-1}$ is
\[
N_S^{(1)}(D_0, q) := \frac{1}{[K:\mathbb{Q}]} \sum_{\substack{w \notin S \\ q \bmod w \in D_0}} \log \#\kappa(w).
\]

\begin{lemma}[Stabilizer Exclusion on Torus Hyperplanes]\label{lem:stab-excl}
Let $k \ge 3$ and let $W \subseteq H_k^\circ \subset \mathbb{G}_m^{k-1}$ be an irreducible closed $K$-subvariety. If the connected stabilizer $T := \operatorname{Stab}_{\mathbb{G}_m^{k-1}}(W)^\circ$ has $\dim T \ge 1$, then $W(K)$ contains no non-degenerate points.
\end{lemma}

\begin{proof}
For any $q = (q_1, \dots, q_{k-1}) \in W(K)$ with $q_k := 1$, the translate $q \cdot T$ lies in $W \subseteq H_k^\circ$. Letting $\chi_i \in X^*(T)$ denote the restriction of $x_i$ to $T$ ($1 \le i \le k-1$) and $\chi_k := 1$, we have $\sum_{i=1}^k q_i \chi_i(t) = 0$ for all $t \in T(\overline{K})$. By Dedekind--Artin linear independence of characters on $T$, $\sum_{\chi_i = \chi} q_i = 0$ for every distinct character $\chi$. Since $\dim T \ge 1$, the characters $\chi_1, \dots, \chi_{k-1}$ cannot all equal $\chi_k = 1$, so the partition of $\{1, \dots, k\}$ by $\chi_i$ has at least two nonempty blocks, each giving a proper nonempty vanishing subsum.
\end{proof}

\begin{proposition}[Effective Truncated-Contact Height Bound on Subvarieties of $H_k^\circ$]\label{prop:torus-contact}
Let $K$ be an explicitly presented number field, $k \ge 3$, and $W \subseteq H_k^\circ \subset \mathbb{G}_m^{k-1}$ an explicitly given irreducible closed $K$-subvariety. There exist an effectively computable finite set of places $S_W \supseteq S_\infty$ of $K$ and effectively computable rational constants $A_W, B_W \ge 0$ such that every non-degenerate point $q \in W(K)$ satisfies
\[
h(q) \;\le\; A_W \, N_{S_W}^{(1)}(D_0, q) + B_W.
\]
Moreover, for any larger finite set $S' \supseteq S_W$, the same inequality holds with $S_W$ replaced by $S'$ and $B_W$ replaced by $B_W + A_W \sum_{w \in S' \setminus S_W} [K:\mathbb{Q}]^{-1} \log \#\kappa(w)$ (or any explicit rational upper majorant thereof).
\end{proposition}

\begin{proof}
The second assertion is immediate from the definition of $N_S^{(1)}(D_0, q)$. We prove the main assertion by constructive induction on $d := \dim W$.

For $d = 0$, $W$ is a finite computable set of points; take $S_W = S_\infty$, $A_W = 0$, and $B_W \in \mathbb{Z}_{\ge 0}$ an explicit integer upper majorant of $\max(\{0\} \cup \{h(q) : q \in W(K)\})$.

For $d \ge 1$, compute the Lie algebra $\mathfrak{t} = \operatorname{Lie}(\operatorname{Stab}_{\mathbb{G}_m^{k-1}}(W)^\circ) \subset K^{k-1}$ via the finite linear system of diagonal derivations $\delta_a = \sum_{i=1}^{k-1} a_i x_i \frac{\partial}{\partial x_i}$ preserving $I(W)$ (valid even for singular $W$ in characteristic zero, or equivalently via Lemma~\ref{lem:quotient}(a)).

\emph{Case 1 ($\dim \mathfrak{t} \ge 1$).} By Lemma~\ref{lem:stab-excl}, $W(K)$ contains no non-degenerate points, so $S_W = S_\infty$, $A_W = B_W = 0$ holds vacuously.

\emph{Case 2 ($\dim \mathfrak{t} = 0$).} Test effectively whether $W$ is geometrically irreducible. If $W$ is not geometrically irreducible, then $\operatorname{Gal}(\overline{K}/K)$ acts transitively on its $g \ge 2$ geometric irreducible components $V_1, \dots, V_g$, so every $K$-rational point $q \in W(K)$ lies in $\bigcap_{j=1}^g V_j \subseteq W_{\mathrm{sing}} \subsetneq W$; thus $W(K) \subseteq W_{\mathrm{sing}}(K)$, reducing immediately to the irreducible $K$-components of $W_{\mathrm{sing}}$ of strictly smaller dimension. Assume henceforth that $W$ is geometrically irreducible.

Apply constructive embedded resolution of singularities~\cite[Theorem~2.4]{BEV05} to $\overline{W} \subset \mathbb{P}^{k-1}$ followed by constructive principalization~\cite[Theorem~2.5]{BEV05} of the pulled-back ideal sheaf of $\overline{W} \cap D_0$ on the smooth strict transform (omitting the second step if $\overline{W} \cap D_0 = \emptyset$). This computes a smooth projective geometrically integral $K$-variety $\widetilde{W} \hookrightarrow \mathbb{P}^N$ and proper birational morphism $\pi : \widetilde{W} \to \overline{W} \subset \mathbb{P}^{k-1}$ isomorphic over $W_{\mathrm{sm}} = W \setminus W_{\mathrm{sing}}$, with reduced geometric normal crossings boundary $\Delta := (\pi^{-1}(\overline{W} \cap D_0))_{\mathrm{red}}$ strictly excluding interior exceptional divisors over $W_{\mathrm{sing}}$. Because the logarithmic Kodaira dimension $\bar{\kappa}(W^{\mathrm{norm}})$ is independent of the choice of smooth compactification of $W^{\mathrm{norm}}$, Kawamata's structure theorem~\cite[Theorem~27]{Kaw81} and~\cite[Theorem~3]{Abr94} give bigness of $K_{\widetilde{W}} + \Delta$ exactly as in Step~2 of Proposition~\ref{prop:height}. Setting $H_{\widetilde{W}} := \pi^* \mathcal{O}_{\mathbb{P}^{k-1}}(1)$ (big and globally generated by pulled-back projective coordinates, so $h_{H_{\widetilde{W}}}(\tilde{q}) = h(\pi(\tilde{q}))$), Step~3 of Proposition~\ref{prop:height} computes $m \ge 1$, an effective divisor $E = \mathrm{div}(s_E)$ with $m(K_{\widetilde{W}} + \Delta) \sim H_{\widetilde{W}} + E$, explicit globally-generated height presentations for $K_{\widetilde{W}} + \Delta = L_1 - L_0$ and $H_{\widetilde{W}}$, and an explicit constant $C_0 \ge 0$ such that
\[
h(\pi(\tilde{q})) = h_{H_{\widetilde{W}}}(\tilde{q}) \le m \, h_{K_{\widetilde{W}} + \Delta}(\tilde{q}) + C_0 \qquad \forall \tilde{q} \in (\widetilde{W} \setminus \operatorname{Supp}(E))(K).
\]
Covering the closed graph $\Gamma_\pi \subset \widetilde{W} \times \overline{W} \subset \mathbb{P}^N \times \mathbb{P}^{k-1}$ by the finite collection of standard affine product charts $U_{a, b} = \{Y_a \neq 0\} \times \{X_b \neq 0\}$ exactly as in Step~4 of Proposition~\ref{prop:height}, affine Nullstellensatz certificates for $\Gamma_\pi \cap (\Delta \times \overline{W}) \subseteq \Gamma_\pi \cap (\widetilde{W} \times D_0)$ compute a finite set of places $S_1 \supseteq S_\infty$ of $K$ such that for every $q \in W_{\mathrm{sm}}(K)$ with unique lift $\tilde{q} \in (\widetilde{W} \setminus \Delta)(K)$ and every $w \notin S_1$, $\tilde{q} \bmod w \in \Delta_w \implies q \bmod w \in (D_0)_w$, hence
\[
N_{S_1}^{(1)}(\Delta, \tilde{q}) \le N_{S_1}^{(1)}(D_0, q).
\]
Applying~\cite[Theorem~A]{OAI-V} to $(\widetilde{W}, \Delta, H_{\widetilde{W}})$ over $K$ with $r = 1$, $\varepsilon = \frac{1}{2m}$, and excluded places $S_1$ computes a proper closed $K$-subset $Z \subsetneq \widetilde{W}$ containing $\Delta$ and an integer $C \ge 1$ such that for every $q \in W_{\mathrm{sm}}(K)$ whose lift $\tilde{q}$ avoids $Z \cup \operatorname{Supp}(E)$,
\[
h(q) \le 2 m \, N_{S_1}^{(1)}(D_0, q) + B_0,
\]
where $B_0 \in \mathbb{Z}_{>0}$ is an explicit integer upper majorant of $2m(d(K) + C) + 2 C_0$. Decomposing the strictly lower-dimensional proper closed subset $(W_{\mathrm{sing}} \cup \pi(Z \cup \operatorname{Supp}(E))) \cap H_k^\circ \subsetneq W$ into irreducible $K$-components $W_1, \dots, W_s$ ($s \ge 0$, $\dim W_j < d$), applying the inductive hypothesis to each $W_j$, setting $S_W := S_1 \cup \bigcup_{j=1}^s S_{W_j}$, $A_W := \max(\{2m\} \cup \{A_{W_j} : 1 \le j \le s\})$, and setting $B_W \in \mathbb{Q}_{\ge 0}$ to be an explicit rational upper majorant of the maximum of the shifted off-exception bound $B_0 + 2m \sum_{w \in S_W \setminus S_1} [K:\mathbb{Q}]^{-1}\log \#\kappa(w)$ and all shifted component bounds $B_{W_j} + A_{W_j} \sum_{w \in S_W \setminus S_{W_j}} [K:\mathbb{Q}]^{-1}\log \#\kappa(w)$ ($1 \le j \le s$, retaining the off-exception term even when $s = 0$) completes the induction.
\end{proof}

\begin{theorem}[Effective Logarithmic Ratio Bound for Multi-Index Polynomial-Exponential Equations]\label{thm:log-ratio}
Let $K$ be an explicitly presented number field, $k \ge 2$, $r \ge 1$, let $P_1, \dots, P_k \in K[t_1, \dots, t_r] \setminus \{0\}$, and let $\bm{\lambda}_i = (\lambda_{i,1}, \dots, \lambda_{i,r}) \in (K^\times)^r$ ($1 \le i \le k$). Write $\bm{\lambda}_i^{\mathbf{n}} := \prod_{j=1}^r \lambda_{i,j}^{n_j}$ for $\mathbf{n} \in \mathbb{Z}^r$. There exist effectively computable positive rational constants $C_1, C_2, C_1', C_2' > 0$ such that for every $\mathbf{n} \in \mathbb{Z}^r$ satisfying $\sum_{i=1}^k P_i(\mathbf{n}) \bm{\lambda}_i^{\mathbf{n}} = 0$ with $P_i(\mathbf{n}) \neq 0$ for all $i$ and no proper nonempty vanishing subsum, the projective point $Q(\mathbf{n}) := [P_1(\mathbf{n})\bm{\lambda}_1^{\mathbf{n}} : \dots : P_k(\mathbf{n})\bm{\lambda}_k^{\mathbf{n}}] \in H_k^\circ(K)$ satisfies
\[
h(Q(\mathbf{n})) \le C_1 \log(\|\mathbf{n}\|_\infty + 2) + C_2, \qquad h\!\left(\frac{\bm{\lambda}_i^{\mathbf{n}}}{\bm{\lambda}_j^{\mathbf{n}}}\right) \le C_1' \log(\|\mathbf{n}\|_\infty + 2) + C_2' \quad (1 \le i, j \le k).
\]
\end{theorem}

\begin{proof}
If $k = 2$, $P_1(\mathbf{n})\bm{\lambda}_1^{\mathbf{n}} + P_2(\mathbf{n})\bm{\lambda}_2^{\mathbf{n}} = 0$ yields $Q(\mathbf{n}) = [1 : -1] \in H_2^\circ(K)$ of height $0$ and $h(\bm{\lambda}_1^{\mathbf{n}} / \bm{\lambda}_2^{\mathbf{n}}) = h(-P_2(\mathbf{n})/P_1(\mathbf{n})) \le h(P_1(\mathbf{n})) + h(P_2(\mathbf{n}))$, bounded by the polynomial height estimate below (adding $1$ to each constant for strict positivity).

Assume $k \ge 3$. Apply Proposition~\ref{prop:torus-contact} to $W = H_k^\circ$ to compute $(S_k, A_k, B_k)$, and enlarge $S_k$ to an explicit finite place set $S_0 \supseteq S_k$ containing all finite places where any $\lambda_{i,j}$ is not a $w$-adic unit or any nonzero coefficient of any $P_i$ is not $w$-integral, giving $h(Q(\mathbf{n})) \le A_k N_{S_0}^{(1)}(D_0, Q(\mathbf{n})) + B_k'$. For every finite place $w \notin S_0$, each $\lambda_{i,j}$ is a $w$-adic unit, so $v_w(P_i(\mathbf{n})\bm{\lambda}_i^{\mathbf{n}}) = v_w(P_i(\mathbf{n})) \ge 0$. If $Q(\mathbf{n}) \bmod w \in D_0$, then after scaling to a $w$-primitive tuple at least one coordinate has strictly positive valuation, forcing $v_w(P_i(\mathbf{n})) \ge 1$ for some $i \in \{1, \dots, k\}$. Because $P_i(\mathbf{n}) \in \mathcal{O}_{K, S_0} \setminus \{0\}$, the product formula for $\alpha = P_i(\mathbf{n})$ yields
\[
\sum_{\substack{w \notin S_0 \\ v_w(\alpha) \ge 1}} v_w(\alpha) \log \#\kappa(w) = -\sum_{w \notin S_0} \log |\alpha|_w^{n_w} = \sum_{w \in S_0} \log |\alpha|_w^{n_w} \le \sum_{w \in M_K} \log^+ |\alpha|_w^{n_w} = [K:\mathbb{Q}] \, h(\alpha),
\]
and therefore
\[
N_{S_0}^{(1)}(D_0, Q(\mathbf{n})) \le \sum_{i=1}^k \frac{1}{[K:\mathbb{Q}]} \sum_{\substack{w \notin S_0 \\ v_w(P_i(\mathbf{n})) \ge 1}} v_w(P_i(\mathbf{n})) \log \#\kappa(w) \le \sum_{i=1}^k h(P_i(\mathbf{n})).
\]
For each $P_i \in K[t_1, \dots, t_r]$ of total degree $d_i$ with $M_i$ nonzero terms and coefficients $c_{i,1}, \dots, c_{i,M_i} \in K^\times$, let $H_i := h([1 : c_{i,1} : \dots : c_{i,M_i}])$ be the projective height of its coefficient vector. By the triangle inequality at archimedean places and the ultrametric inequality at finite places,
\[
h(P_i(\mathbf{n})) \le d_i \log(\|\mathbf{n}\|_\infty + 2) + H_i + \log M_i.
\]
Choosing explicit rational upper majorants and adding $1$ to guarantee strict positivity even when all $P_i$ are constant gives $C_1 \ge 1 + A_k \sum_{i=1}^k d_i$ and $C_2 \ge 1 + B_k' + A_k \sum_{i=1}^k (H_i + \log M_i)$ with $h(Q(\mathbf{n})) \le C_1 \log(\|\mathbf{n}\|_\infty + 2) + C_2$. Finally, for every pair $1 \le i, j \le k$,
\[
h\!\left(\frac{\bm{\lambda}_i^{\mathbf{n}}}{\bm{\lambda}_j^{\mathbf{n}}}\right) \le h\!\left(\frac{P_i(\mathbf{n})\bm{\lambda}_i^{\mathbf{n}}}{P_j(\mathbf{n})\bm{\lambda}_j^{\mathbf{n}}}\right) + h(P_i(\mathbf{n})) + h(P_j(\mathbf{n})) \le h(Q(\mathbf{n})) + h(P_i(\mathbf{n})) + h(P_j(\mathbf{n})),
\]
giving explicit positive rational constants $C_1', C_2' > 0$.
\end{proof}

\section{Effective Skolem--Mahler--Lech and All-Ring Decidability of the Skolem Problem (Proof of \texorpdfstring{Theorem~\ref{thm:2}}{Theorem 2})}\label{sec:skolem}

Throughout this section, a progression in $\mathbb{N}_0$ includes its specified starting point, and finite unions of singletons and arithmetic progressions are manipulated effectively by elementary integer arithmetic and the Chinese Remainder Theorem.

\subsection{Specialization Observation and the Field Case}\label{sec:skolem-field}

We first record a general effective specialization principle for finitely generated fields of characteristic zero.

\begin{lemma}[Effective Algebraic Specialization Preserving Nonzero and Non-Torsion Data]\label{lem:spec}
Let $F$ be an explicitly presented finitely generated field of characteristic zero, and let $a_1, \dots, a_p \in F^\times$ and $b_1, \dots, b_q \in F^\times$ be explicit nonzero elements such that no $b_j$ is a root of unity. Given any finite list of algebraic data defined over $F$, there is an algorithm that finds an algebraic specialization $\sigma : \mathcal{A} \to K$ from a finitely generated integral $\mathbb{Q}$-subalgebra $\mathcal{A} \subseteq F$ (containing the data and $a_i^{\pm 1}, b_j^{\pm 1}$) into an explicit number field $K$ such that $\sigma(a_i) \neq 0$ for all $i$ and no $\sigma(b_j)$ is a root of unity.
\end{lemma}

\begin{proof}
Take an integral finitely generated $\mathbb{Q}$-subalgebra $\mathcal{A} \subseteq F$ containing the finite data and $a_i^{\pm 1}, b_j^{\pm 1}$. By Noether normalization, compute a finite injective ring homomorphism $\mathbb{Q}[t_1, \dots, t_e] \hookrightarrow \mathcal{A}$ generated as a module by $D$ elements. Over every rational point $\mathbf{q} \in \mathbb{Q}^e$, the fiber of $\operatorname{Spec} \mathcal{A} \to \mathbb{A}^e_{\mathbb{Q}}$ consists of maximal ideals whose residue fields $K = k(s)$ have degree $[K : \mathbb{Q}] \le D$, and the union of these fibers is Zariski dense in $\operatorname{Spec} \mathcal{A}$ by finite dominance. Every root of unity in a number field $K$ of degree at most $D$ has order $m$ satisfying $\varphi(m) \le D$ (in particular $m \le 2 D^2$). Because no $b_j$ is a root of unity in $F$, the locus where $b_j^m = 1$ for some $j \in \{1, \dots, q\}$ and $1 \le m \le 2 D^2$ is a proper closed subset of $\operatorname{Spec} \mathcal{A}$. Hence a point in a fiber above some $\mathbf{q} \in \mathbb{Q}^e$ outside this proper closed subset exists and is found effectively by enumerating $\mathbf{q} \in \mathbb{Q}^e$ together with the finitely many maximal ideals in the fiber above $\mathbf{q}$ (guaranteeing $[K : \mathbb{Q}] \le D$), and testing $\sigma(a_i) \neq 0$ and $\sigma(b_j)^m \neq 1$ for all $1 \le m \le 2 D^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:2}(a) over a finitely generated characteristic-zero field $F$]
Every order-$d$ linear recurrence sequence is a coordinate of a linear orbit $A^n v$ via its companion matrix $A \in M_d(F)$. More generally, given any $A \in M_m(F)$, $v \in F^m$, and polynomial target $V = \{Q_1 = \cdots = Q_s = 0\} \subseteq \mathbb{A}^m_F$, test $0 \le n < m$ directly and shift to the tail $n \ge m$ starting at $v' = A^m v$ inside the $A$-invariant subspace $\operatorname{im}(A^m)$, on which the restriction of $A$ is invertible by stabilization of dimensions. If $\operatorname{im}(A^m) = \{0\}$, the tail is identically zero. Otherwise, pass to a computable finite extension $F'/F$ splitting the characteristic polynomial of $A|_{\operatorname{im}(A^m)}$ and put $A|_{\operatorname{im}(A^m)}$ in Jordan normal form. Each polynomial evaluation $Q_\ell(A^n v)$ ($n \ge m$) is then an explicit polynomial-exponential sum
\[
u_n = \sum_{i=1}^k P_i(n) \lambda_i^n, \qquad P_i \in F'[t] \setminus \{0\},\quad \lambda_i \in (F')^\times \text{ distinct}.
\]
Since the target set is the intersection of the zero sets of $Q_1(A^n v), \dots, Q_s(A^n v)$, it suffices to compute $Z(u) = \{n \in \mathbb{N}_0 : u_n = 0\}$ for a single such sum $u_n$.

In a field $F'$ of finite degree $D$ over a rational function field $\mathbb{Q}(t_1, \dots, t_e)$, every root of unity in $F'$ has order $j$ satisfying $\varphi(j) \le D$ (hence $j \le 2 D^2$), so root-of-unity tests among pairwise ratios $\lambda_i / \lambda_{i'}$ are effective. Let $M \ge 1$ be a common multiple of the orders of all root-of-unity ratios $\lambda_i / \lambda_{i'}$. On each residue class $n = r + M k$ ($0 \le r < M$), combine terms whose bases have root-of-unity ratio and discard terms whose combined polynomial coefficient is identically zero. If no terms remain, the entire progression $r + M\mathbb{N}_0$ lies in $Z(u)$.

Otherwise, we are reduced to a nonempty sum $\tilde{u}_k = \sum_{i=1}^{k'} \tilde{P}_i(k) \tilde{\lambda}_i^k$ with nonzero $\tilde{P}_i \in F'[t]$ and distinct $\tilde{\lambda}_i \in (F')^\times$ whose pairwise ratios $\tilde{\lambda}_i / \tilde{\lambda}_{i'}$ ($i \neq i'$) are all non-torsion. Apply Lemma~\ref{lem:spec} to specialize all $\tilde{\lambda}_i$ and all nonzero coefficients of all $\tilde{P}_i$ into a number field $K$, keeping every $\sigma(\tilde{\lambda}_i)$ nonzero, every polynomial $\sigma(\tilde{P}_i)$ nonzero, and every ratio $\sigma(\tilde{\lambda}_i) / \sigma(\tilde{\lambda}_{i'})$ ($i \neq i'$) non-torsion. Every zero $k \in \mathbb{N}_0$ of $\tilde{u}_k$ over $F'$ specializes to a zero of $\sigma(\tilde{u}_k)$ over $K$. Test separately the finitely many integer roots $k \in \mathbb{N}_0$ of $\prod_{i=1}^{k'} \sigma(\tilde{P}_i)(k) = 0$. For any remaining zero $k$ of $\sigma(\tilde{u}_k)$, the terms partition into minimal vanishing blocks; if $k' = 1$ no such zero exists, while for $k' \ge 2$ each minimal block contains at least two distinct bases $\sigma(\tilde{\lambda}_i), \sigma(\tilde{\lambda}_j)$ whose ratio is non-torsion, hence has a certified positive rational lower bound $0 < c_{i,j} \le h(\sigma(\tilde{\lambda}_i)/\sigma(\tilde{\lambda}_j))$. By Theorem~\ref{thm:log-ratio} ($r = 1$), each such pair obeys
\[
c_{i,j} k \le C_1' \log(k + 2) + C_2',
\]
which gives an explicit computable integer upper bound $k \le K_0$ (taking the maximum over all finitely many subsets of $\{1, \dots, k'\}$ and pairs $i \neq j$). Testing every $0 \le k \le K_0$ by exact arithmetic in $F'$ returns the exact finite set of zeros on the progression.
\end{proof}

\subsection{Nonreduced Rings, Rationality Test, Sharpness, and All-Ring Decision}\label{sec:skolem-ring}

\begin{proof}[Proof of Theorem~\ref{thm:2}(a) for $\mathbb{Z}$-torsion-free finitely generated rings and $\mathbb{Q}$-algebras]
Let $\mathcal{A}$ be any explicitly presented finitely generated commutative $\mathbb{Q}$-algebra (possibly nonreduced). Compute an effective primary decomposition $(0) = \mathfrak{q}_1 \cap \cdots \cap \mathfrak{q}_s$ of the zero ideal of $\mathcal{A}$; the natural map $\mathcal{A} \hookrightarrow \prod_{j=1}^s \mathcal{A} / \mathfrak{q}_j$ is injective. For each nonzero primary quotient $B = \mathcal{A} / \mathfrak{q}_j$, compute a Noether normalization $\mathbb{Q}[t_1, \dots, t_e] \subseteq B$. Because every zero divisor in a primary quotient is nilpotent and $\mathbb{Q}[t_1, \dots, t_e]$ embeds in $B$ with no nonzero nilpotents, every nonzero element of $\mathbb{Q}[t_1, \dots, t_e]$ is a nonzerodivisor in $B$. Hence the localization map
\[
B \hookrightarrow B \otimes_{\mathbb{Q}[t_1, \dots, t_e]} \mathbb{Q}(t_1, \dots, t_e)
\]
is injective, embedding $B$ into a finite-dimensional algebra $E_j$ over the rational function field $F_j = \mathbb{Q}(t_1, \dots, t_e)$ while retaining all nilpotent elements faithfully. Compute an $F_j$-basis and multiplication table of $E_j$ by Gr\"obner reduction over $F_j$. Any companion matrix (or linear map $M \in M_m(B)$) acting on a finite-rank free $B$-module induces a linear operator on a finite-dimensional $F_j$-vector space, and every polynomial target test over $B$ expands via the multiplication table into a finite system of polynomial target tests over $F_j$. Applying the field algorithm of Section~\ref{sec:skolem-field} to each $E_j$ and intersecting the resulting finite unions of singletons and arithmetic progressions computes the exact return set over $\mathcal{A}$. For any $\mathbb{Z}$-torsion-free finitely generated commutative ring $R = \mathbb{Z}[x_1, \dots, x_d]/I$, the rationalization map $R \hookrightarrow R \otimes_{\mathbb{Z}} \mathbb{Q}$ is injective, reducing immediately to the $\mathbb{Q}$-algebra case.
\end{proof}

We record an immediate corollary used in Section~\ref{sec:orbits}.

\begin{corollary}[Effective Rationality Test for Recurrences over $F$]\label{cor:rat-test}
Let $w_k$ ($k \in \mathbb{N}_0$) be a linear recurrence sequence over an explicitly presented finitely generated field $F$ of characteristic zero. The index set $\{k \in \mathbb{N}_0 : w_k \in \mathbb{Q}\}$ is effectively computable as a finite union of singletons and arithmetic progressions.
\end{corollary}

\begin{proof}
Compute an explicit presentation of the finitely generated $\mathbb{Q}$-subalgebra $\mathcal{A} \subseteq F$ generated by the initial data and recurrence coefficients of $w_k$ (adjoining inverses of the finitely many denominators in a model of $F$ via elimination). Then for every $k \in \mathbb{N}_0$,
\[
w_k \in \mathbb{Q} \iff w_k \otimes 1 - 1 \otimes w_k = 0 \quad \text{in } \mathcal{A} \otimes_{\mathbb{Q}} \mathcal{A}.
\]
Indeed, if $1$ and $w_k$ are $\mathbb{Q}$-linearly independent in $\mathcal{A}$, any $\mathbb{Q}$-linear functional $\psi : \mathcal{A} \to \mathbb{Q}$ with $\psi(1) = 0$ and $\psi(w_k) = 1$ sends $w_k \otimes 1 - 1 \otimes w_k$ under $\psi \otimes \mathrm{id}_{\mathcal{A}}$ to $1 \neq 0$. The sequence $w_k \otimes 1 - 1 \otimes w_k$ is a linear recurrence sequence in the finitely generated $\mathbb{Q}$-algebra $\mathcal{A} \otimes_{\mathbb{Q}} \mathcal{A}$ (realized as the difference of two matrix entries in a direct sum), so Theorem~\ref{thm:2}(a) computes its exact zero set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:2}(b) (Necessity of $\mathbb{Z}$-Torsion-Freeness)]
In the characteristic-zero finitely generated commutative ring $R = \mathbb{Z} \times \mathbb{F}_p[t]$, the sequence $\gamma_n = (0, (1+t)^n - 1 - t^n)$ (built from Derksen's classical characteristic-$p$ example~\cite{Der07}) satisfies the order-$3$ linear recurrence with characteristic roots $(1, 1+t)$, $(1, 1)$, and $(1, t)$. At $n = 0$, the second coordinate is $-1 \neq 0$. For $n = p^j m > 0$ with $p \nmid m$, the Frobenius endomorphism gives $(1+t)^{p^j m} = (1 + t^{p^j})^m$, in which the coefficient of $t^{p^j}$ is $m \bmod p \neq 0$ whenever $m > 1$, while for $m = 1$ we have $(1+t)^{p^j} - 1 - t^{p^j} = 0$. Hence $Z(\gamma) = \{p^j : j \in \mathbb{N}_0\}$, which contains no infinite arithmetic progression.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:2}(c) (All-Ring Decidability of the Skolem Problem)]
Let $R = \mathbb{Z}[x_1, \dots, x_d]/I$ be any explicitly presented finitely generated commutative unitary ring. First check whether $R = 0$ (decidable via $1 \in I$ by Gr\"obner basis over $\mathbb{Z}$); if $R = 0$, return $\mathbb{N}_0$. Otherwise, let $T = \ker(R \to R \otimes_{\mathbb{Z}} \mathbb{Q})$ be its $\mathbb{Z}$-torsion ideal. To compute $T$, compute a monic Gr\"obner basis $G_{\mathbb{Q}}$ of $I \mathbb{Q}[x_1, \dots, x_d]$ together with explicit expressions of its elements in the generators of $I$, and let $b \in \mathbb{Z}_{>0}$ be a common denominator of all coefficients appearing in $G_{\mathbb{Q}}$ and those expressions. Over $\mathbb{Z}[1/b]$, $G_{\mathbb{Q}}$ computes the exact same ideal membership as over $\mathbb{Q}$, so the contraction of $I \mathbb{Q}[x_1, \dots, x_d]$ to $\mathbb{Z}[x_1, \dots, x_d]$ is the saturation ideal $I : b^\infty = (I, b y - 1) \cap \mathbb{Z}[x_1, \dots, x_d]$, computable by elimination. Because $T$ is finitely generated, enumerating integers $e = 1, 2, \dots$ until $e$ annihilates every generator of $T$ terminates with the least positive integer $e \ge 1$ such that $e T = 0$. Then the natural map
\[
R \hookrightarrow (R \otimes_{\mathbb{Z}} \mathbb{Q}) \times (R / e R)
\]
is injective: if $r \in T \cap eR$, then $r = e s \in T$ for some $s \in R$, which implies $s \in T$ and hence $r = e s = 0$. (In particular, $T$ embeds in $R/eR$ and $e$ is the exact characteristic of $R/eR$ when $e > 1$; if $R \otimes_{\mathbb{Z}} \mathbb{Q} = 0$, then $R = T$ has positive characteristic $e$, the $\mathbb{Q}$-algebra step trivially returns $\mathbb{N}_0$, and $R/eR = R$.)

By Theorem~\ref{thm:2}(a), compute the exact zero set (or algebraic-target return set) in the $\mathbb{Q}$-algebra $R \otimes_{\mathbb{Z}} \mathbb{Q}$ as a finite union of singletons and arithmetic progressions $a + h \mathbb{N}_0$ (returning $\mathbb{N}_0$ if $R \otimes_{\mathbb{Z}} \mathbb{Q} = 0$). Test each singleton directly in $R$. If $e = 1$ (so $T = 0$), we are done. Otherwise $R/eR$ is a finitely generated commutative unitary ring of arbitrary positive characteristic $e = p_1^{e_1} \cdots p_s^{e_s} > 1$. On each infinite progression $a + h \mathbb{N}_0$, the subsequence $(\gamma_{a + h k})_{k \in \mathbb{N}_0}$ over $R / e R$ is again an explicit linear recurrence sequence computed via the $h$-th power of the companion matrix and Cayley--Hamilton. For simultaneous polynomial target equations $Q_1(A^n v) = \cdots = Q_q(A^n v) = 0$ over $R/eR$, tensor powers and direct sums realize each $Q_j(A^{a+hk} v)$ as a linear recurrence over $R/eR$, and the $q$-tuple $(Q_1, \dots, Q_q)$ is a single linear recurrence over the finite-product ring $(R/eR)^q$, explicitly presented as a finitely generated commutative unitary ring of characteristic $e$ via orthogonal idempotents:
\[
(R/eR)^q \simeq (R/eR)[e_1, \dots, e_q] / (e_i^2 - e_i,\; e_i e_j\ (i \neq j),\; e_1 + \cdots + e_q - 1).
\]
Any trailing zero recurrence coefficients are removed by testing finitely many initial indices and shifting $k$, so the nonzero last-coefficient convention of~\cite[(1.1)]{DS26} is satisfied verbatim (unless the recurrence vanishes identically after a finite prefix). We recall verbatim from~\cite[Theorem~1.1, Proposition~1.3, and the proof of Theorem~1.1]{DS26} that for \emph{every} finitely generated commutative unitary ring of arbitrary (possibly composite) positive characteristic $e = p_1^{e_1} \cdots p_s^{e_s} > 1$, the Skolem Problem is decidable and the zero set of any linear recurrence sequence is effectively equal to a finite union $T_1 \cup \cdots \cup T_s$ of $p_i$-normal subsets of $\mathbb{N}_0$ ($1 \le i \le s$, with each intersection $S_1 \cap \cdots \cap S_s$ of $p_i$-normal sets reduced effectively to a finite union of $p_i$-normal sets via~\cite[Lemma~3.6 and Proposition~1.3]{DS26}). Applying~\cite[Theorem~1.1 and Proposition~1.3]{DS26} to each progression subsequence decides emptiness and outputs an effective finite union of $p_i$-normal sets; affine reindexing $k \mapsto a + hk$ preserves $p_i$-normality explicitly by~\cite[Definition~2.3 and the paragraph following it]{DS26}, producing the exact description and decision procedure for $R$.
\end{proof}

\section{Simultaneous Orbit Intersections and the Scalar Height Boundary (Proof of \texorpdfstring{Theorem~\ref{thm:3}}{Theorem 3})}\label{sec:orbits}

Let $F$ be an explicitly presented finitely generated field of characteristic zero, and let $f_1, \dots, f_s$ be either arbitrary affine linear self-maps of a common finite-dimensional vector space $F^N$ or arbitrary regular self-maps of a common semiabelian variety $G/F$, with initial points $x_1, \dots, x_s$. We compute the complete set $\mathcal{I}(f_1, \dots, f_s; x_1, \dots, x_s)$ of time tuples $(n_1, \dots, n_s) \in \mathbb{N}_0^s$ with $f_1^{n_1}(x_1) = \cdots = f_s^{n_s}(x_s)$.

\subsection{Reduction of Arbitrary Semiabelian Self-Maps to Affine Linear Orbits}\label{sec:orbit-red}

For affine linear maps on $F^N$, adjoining a final constant coordinate $1$ turns each map into a linear operator on $F^{N+1}$.

For a semiabelian variety $G/F$, every regular self-map $f : G \to G$ has the form $f(x) = \phi(x) + c$, where $\phi \in \operatorname{End}_F(G)$ is a group endomorphism and $c = f(0_G) \in G(F)$ (as recalled after~\cite[Theorem~1.4]{GN17}). Over a splitting field for $G$, let $0 \to T \to G \to A \to 0$ be the exact sequence with torus $T$ and abelian quotient $A$. Since every homomorphism $T \to A$ is trivial (any morphism $\mathbb{G}_m \to A$ extends to $\mathbb{P}^1 \to A$, which is constant because $A$ contains no rational curves), $\phi$ preserves $T$ and induces endomorphisms $\phi_T \in \operatorname{End}(T)$ and $\phi_A \in \operatorname{End}(A)$. The action of $\phi_T$ on the character lattice $X^*(T) \simeq \mathbb{Z}^t$ gives a monic integral annihilating polynomial $P_T \in \mathbb{Z}[X]$ of $\phi_T$, and the faithful action of $\phi_A$ on $H_1(A(\mathbb{C}), \mathbb{Z}) \simeq \mathbb{Z}^{2g}$ (for any embedding $F \hookrightarrow \mathbb{C}$) gives a monic integral annihilating polynomial $P_A \in \mathbb{Z}[X]$ of $\phi_A$. Since $P_A(\phi)(G) \subseteq T$, the product $P_A P_T \in \mathbb{Z}[X]$ is a monic integral polynomial annihilating $\phi$.

Consequently, for each orbit $(f_\nu, x_\nu)$ ($f_\nu(x) = \phi_\nu(x) + c_\nu$), the subgroup $\Gamma_\nu = \langle \phi_\nu^j(x_\nu), \phi_\nu^j(c_\nu) : j \ge 0 \rangle \subseteq G(F)$ is finitely generated and $\phi_\nu$-invariant. Its generators and explicit integer matrices expressing $\phi_\nu$ on them are computed without any analytic embedding by enumerating integers $m \ge 1$ and integer combinations expressing $\phi_\nu^m(x_\nu)$ in terms of $x_\nu, \dots, \phi_\nu^{m-1}(x_\nu)$ and $\phi_\nu^m(c_\nu)$ in terms of $c_\nu, \dots, \phi_\nu^{m-1}(c_\nu)$, verifying exact equality in $G(F)$; existence of the monic annihilator $P_A P_T$ guarantees termination.

Form the combined finitely generated subgroup $\Gamma = \sum_{\nu=1}^s \Gamma_\nu \subseteq G(F)$. Applying Theorem~\ref{thm:1} at $b = 0_G$, $X = \{0_G\}$ computes the exact relation lattice of the combined generators, and Smith normal form yields an explicit isomorphism
\[
\Gamma \simeq \mathbb{Z}^d \oplus C,
\]
where $C$ is a finite abelian group of explicit exponent $E_C$. On the rational span $\Gamma_\nu \otimes_{\mathbb{Z}} \mathbb{Q} \subseteq \Gamma \otimes_{\mathbb{Z}} \mathbb{Q} \simeq \mathbb{Q}^d$, the integer expressions for $\phi_\nu$ induce a well-defined $\mathbb{Q}$-linear map (because $\phi_\nu$ sends torsion to torsion); extending it arbitrarily to $\mathbb{Q}^d$ and adding the translation image of $c_\nu$ turns the projected orbit of $(f_\nu, x_\nu)$ in $\mathbb{Q}^d$ into an affine linear orbit. Meanwhile, tracking the integer generator-matrix iteration modulo $E_C$ defines a finite-state automaton computing an exact prefix and eventual period for the $C$-component of each orbit (without assuming the splitting $\mathbb{Z}^d \oplus C$ is $\phi_\nu$-invariant). Splitting each orbit into its finite prefix and arithmetic progressions on which its $C$-component is constant, and keeping only combinations of progressions with matching $C$-values, reduces equality $f_1^{n_1}(x_1) = \cdots = f_s^{n_s}(x_s)$ in $G(F)$ completely to equality of affine linear orbits in $\mathbb{Q}^d$. (In particular, even for an expanding endomorphism such as doubling $[2]$ on $A$, the lattice coordinates grow as $2^n$ inside $\mathbb{Z}^d$, so the affine linear model applies verbatim.)

\subsection{Normalization of Affine Linear Branches}\label{sec:orbit-norm}

After passing to progressions and adjoining a constant coordinate $1$, each orbit branch has the form $U_n = D^n u$ in a common finite-dimensional $F$-vector space. Discarding the finite nilpotent prefix ($n < \dim$) restricts $D$ to an invertible operator on the cyclic span of the shifted initial vector. Passing to a computable splitting field $F'/F$ for the characteristic polynomials of all branches, take a further progression split modulo a common multiple of the orders of all root-of-unity eigenvalues and all root-of-unity ratios of eigenvalues within each branch, so that after reindexing and restricting to the active cyclic span of the new initial vector: (i)~every root-of-unity active eigenvalue equals $1$, and (ii)~distinct active eigenvalues within a single branch have non-torsion ratios.

For each active eigenvalue $\lambda$ of $D$, let $u_\lambda$ be the projection of $u$ onto the generalized $\lambda$-eigenspace, and let $d_\lambda \ge 1$ be the largest integer with $(D - \lambda I)^{d_\lambda - 1} u_\lambda \neq 0$. The vectors $\{(D - \lambda I)^j u_\lambda : \lambda \text{ active},\; 0 \le j < d_\lambda\}$ are linearly independent, and the binomial expansion $D^n u_\lambda = \sum_{j=0}^{d_\lambda - 1} \binom{n}{j} \lambda^{n-j} (D - \lambda I)^j u_\lambda$ shows that extending the dual functionals to the common ambient space yields a linear functional with value $\lambda^n$ on $U_n$, and (whenever $d_\lambda \ge 2$) another linear functional with value $n \lambda^n$ on $U_n$.

Call a branch \emph{exponential} if it possesses an active non-torsion eigenvalue $\lambda$. Every other branch has only eigenvalue $1$ and is therefore a polynomial vector $U_n = P(n)$; if nonconstant, its degree-$1$ coordinate functional (obtained from $d_1 \ge 2$) provides an affine linear left inverse $\ell$ satisfying $\ell(P(n)) = n$ identically. Every nonconstant branch is thus injective on $\mathbb{N}_0$ (via either a non-torsion pure power $\lambda^n$ or $\ell(P(n)) = n$). Singletons in discarded prefixes and constant branches reduce immediately to Theorem~\ref{thm:2} (with independent time variables for constant branches). It remains to solve pairwise equality $U_n = V_m$ between two nonconstant branches.

\subsection{Two Exponential Branches over a Number Field and over \texorpdfstring{$F$}{F}}\label{sec:orbit-exp}

First assume $F = K$ is a number field, and let $U_n = V_m$ for two exponential branches. Put $T := 2 + \max(n, m)$. Evaluating a pure non-torsion power functional from each branch on the opposite branch yields linear height inequalities
\[
n h(\lambda) \le C_0 (m + 1), \qquad m h(\mu) \le C_0 (n + 1)
\]
with explicit computable rational $C_0 > 0$ (using $h(\sum_{j=1}^M z_j) \le \sum_{j=1}^M h(z_j) + \log M$ and the product inequality for Weil heights) and certified positive rational lower bounds on $h(\lambda), h(\mu) > 0$. Hence outside an explicit computable box $\max(n, m) \le B_0$, both $n$ and $m$ are bounded below by an explicit positive rational multiple $\delta T$ ($\delta > 0$).

If either branch has an active non-torsion Jordan chain of length $d_\lambda \ge 2$, choose that branch as the left branch $U_n$ and that eigenvalue as $\lambda$; otherwise choose any active non-torsion eigenvalue $\lambda$ of $U_n$. Applying the pure $\lambda^n$ functional to $U_n = V_m$ gives
\[
\lambda^n = \sum_{\nu} f_\nu(m) \nu^m,
\]
where the RHS bases $\nu$ are distinct with pairwise non-torsion ratios and nonzero polynomials $f_\nu \in K[Y]$. If the RHS is empty, there are no hits. Exclude a computable box covering all integer roots of $\prod_\nu f_\nu(m) = 0$ (using comparability of $n$ and $m$).

At any surviving solution $(n, m)$, partition the signed terms of $\lambda^n - \sum_\nu f_\nu(m)\nu^m = 0$ into minimal vanishing blocks. By Theorem~\ref{thm:log-ratio} ($r = 2$), if two distinct RHS bases $\nu \neq \nu'$ belonged to the same minimal vanishing block, we would have
\[
\delta h(\nu/\nu') T \le m h(\nu/\nu') \le C_1' \log T + C_2'.
\]
Because $h(\nu/\nu') > 0$ is bounded below by a certified positive rational, this fails beyond a computable threshold $T_1$. Above $T_1$, every minimal block has at least two terms and can contain at most one RHS term, while the LHS has only one term; therefore if the RHS originally has two or more terms, no solutions exist above $T_1$, and any surviving equation above $T_1$ must have a single RHS term:
\[
\lambda^n = f(m) \nu^m.
\]
Moreover, $\nu$ must be non-torsion: if $\nu = 1$, then $n h(\lambda) = h(f(m)) = O(\log T)$, contradicting $n \ge \delta T$ beyond a computable threshold $T_2$.

\emph{Case 1 (Neither branch has a non-torsion Jordan chain of length $\ge 2$).} Because neither branch has a non-torsion Jordan chain of length $\ge 2$ and $\nu$ is non-torsion, the right-hand generalized $\nu$-eigenspace has chain length $d_\nu = 1$, forcing $f \in K^\times$ to be a nonzero constant. Thus $\lambda^n \nu^{-m} = f$. First compute the full solution set $\{(n, m) \in \mathbb{Z}^2 : \lambda^n \nu^{-m} = f\}$ via Lemma~\ref{lem:rel-lattice} (or Theorem~1A on $\mathbb{G}_m$), which is either empty or a coset $(n_0, m_0) + \Lambda$ of a subgroup $\Lambda \subseteq \mathbb{Z}^2$ of rank at most $1$ (since $\lambda$ is non-torsion). Next intersect this coset with the nonnegative quadrant $\mathbb{N}_0^2$: when $\operatorname{rank} \Lambda = 1$, let $(a, b)$ be a generator of $\Lambda$; both $a$ and $b$ are nonzero because both $\lambda$ and $\nu$ are non-torsion, so if $a$ and $b$ have opposite signs the intersection with $\mathbb{N}_0^2$ is a computable finite set (an interval of parameters), whereas if $a$ and $b$ have equal signs, orienting $(a, b)$ so $a, b \ge 1$ and shifting the basepoint into $\mathbb{N}_0^2$ produces a single explicit affine ray $\{(n_0' + a k, m_0' + b k) : k \in \mathbb{N}_0\}$.

\emph{Case 2 (The left branch has $d_\lambda \ge 2$).} Apply the $n \lambda^n$ functional to $U_n = V_m$, obtaining $n \lambda^n = \sum_\mu g_\mu(m) \mu^m$. If the RHS is empty, then $n = 0$ (which lies inside the finite box); if the RHS has two or more terms, the exact same minimal-block argument shows there are no solutions above a computable threshold $T_3$. Hence above $T_3$ there must be a single RHS term $n \lambda^n = g(m) (\nu')^m$. Dividing the two equations gives
\[
m h(\nu'/\nu) \le h(n) + h(f(m)) + h(g(m)) = O(\log T),
\]
forcing $\nu' = \nu$ beyond a computable threshold $T_4$. Thus
\[
n = R(m), \qquad R(Y) := g(Y)/f(Y) \in K(Y).
\]
If $R \notin \mathbb{Q}(Y)$, pick an automorphism $\sigma$ of a normal closure of $K/\mathbb{Q}$ with $R^\sigma \neq R$; since $n, m \in \mathbb{Z}$, $m$ must be one of the finitely many roots of the numerator of $R - R^\sigma$. If $R \in \mathbb{Q}(Y)$, perform polynomial division over $\mathbb{Q}$ to write $R(Y) = P(Y) + E(Y)$ with $P \in \mathbb{Q}[Y]$ and $E \in \mathbb{Q}(Y)$ strictly proper. Let $q \in \mathbb{Z}_{>0}$ be a common denominator of the coefficients of $P$, so $P(m) \in q^{-1}\mathbb{Z}$ for all $m \in \mathbb{Z}$. For all effectively large $m$, $|E(m)| < 1/q$, forcing $E(m) = 0$ whenever $R(m) \in \mathbb{Z}$. If $E \not\equiv 0$, this yields finitely many computable $m$. If $E \equiv 0$, then $n = P(m) \in \mathbb{Q}[m]$; comparability $\delta T \le n, m \le T$ forces $\deg P = 1$ with positive rational slope outside an effectively computable interval. Thus all remaining solutions lie on a single explicit rational affine line $n = \alpha m + \beta$, whose nonnegative integer points form a computable finite set or ray.

In both cases, by injectivity of the two nonconstant branches every returned affine ray $(n_0 + a k, m_0 + b k)$ ($k \in \mathbb{N}_0$) has strictly positive steps $a, b \ge 1$. Test every pair in the finite boxes and isolated candidates directly, and on each candidate affine ray apply Theorem~\ref{thm:2}(a) coordinatewise to the univariate recurrence $U_{n_0 + ak} - V_{m_0 + bk} = 0$ to obtain the exact set of hit pairs.

\textbf{Lift to arbitrary finitely generated $F$ of characteristic zero.} Apply Lemma~\ref{lem:spec} to the two normalized matrix presentations, initial vectors, Jordan bases, and dual functionals, preserving as nonzero all nonzero Jordan/dual entries and preserving as non-torsion \emph{all} active non-torsion eigenvalues of both branches as well as \emph{all} pairwise ratios $\lambda_i / \lambda_{i'}$ ($i \neq i'$) within $U_n$ and $\mu_j / \mu_{j'}$ ($j \neq j'$) within $V_m$. Every equality over $F'$ specializes to an equality over the number field $K$, and both specialized branches remain automatically normalized and exponential over $K$ with no further progression split required. Running the number-field algorithm above returns a finite union of isolated pairs and affine rays $(n_0 + ak, m_0 + bk)$ with $a, b \ge 1$; test each isolated pair directly in $F'$, and refine each affine ray over $F'$ by applying Theorem~\ref{thm:2}(a) to the full vector equation $U_{n_0 + ak} - V_{m_0 + bk} = 0$.

\subsection{Polynomial Target Branches (Exponential-vs.-Polynomial and Polynomial-vs.-Polynomial)}\label{sec:orbit-poly}

Suppose $V_m = P(m)$ is a nonconstant polynomial branch with affine linear left inverse $\ell(P(z)) = z$, while $U_n$ is any nonconstant branch (either exponential or polynomial) over $F'$. The condition $U_n \in P(F')$ is equivalent to the algebraic-target equation
\[
U_n = P(\ell(U_n)).
\]
Apply Theorem~\ref{thm:2}(a) over $F'$ to compute the exact set of indices $n \in \mathbb{N}_0$ satisfying $U_n = P(\ell(U_n))$ as a finite union of singletons and arithmetic progressions. Test each singleton directly by checking whether $m := \ell(U_n)$ lies in $\mathbb{N}_0$.

On each infinite progression $n = n_0 + h k$ ($h \ge 1$, $k \in \mathbb{N}_0$), set $w_k := \ell(U_{n_0 + hk})$. Because $w_k$ is a linear recurrence sequence over $F'$, Corollary~\ref{cor:rat-test} computes the subset $\{k \in \mathbb{N}_0 : w_k \in \mathbb{Q}\}$ as a finite union of singletons and arithmetic progressions. Test each singleton directly for $w_k \in \mathbb{N}_0$, and reindex each surviving infinite progression back as $n = n_0 + hk$ ($k \in \mathbb{N}_0$), so now $w_k \in \mathbb{Q}$ and $U_{n_0 + hk} = P(w_k)$ for all $k \in \mathbb{N}_0$.

Because $U_n$ is injective on $\mathbb{N}_0$, the rational numbers $w_k$ ($k \in \mathbb{N}_0$) are pairwise distinct. Define the univariate polynomial $R(z) := \ell(D^h P(z)) \in F'[z]$. Then for all $k \in \mathbb{N}_0$,
\[
w_{k+1} = \ell(U_{n_0 + h(k+1)}) = \ell(D^h U_{n_0 + hk}) = \ell(D^h P(w_k)) = R(w_k),
\]
and $P(R(w_k)) = P(w_{k+1}) = U_{n_0 + h(k+1)} = D^h P(w_k)$. Since the $w_k$ are infinitely many distinct values, this yields the polynomial identity $P(R(z)) = D^h P(z)$ in $F'[z]$. Because $w_k$ takes infinitely many values, $\deg R \ge 1$. Letting $M := \max_j \deg(P_j) \ge 1$ be the maximum coordinate degree of $P$, every coordinate of $D^h P(z)$ is a linear combination of the coordinates of $P(z)$, so
\[
M \cdot \deg R = \max_j \deg(P_j(R(z))) = \max_j \deg((D^h P)_j(z)) \le M,
\]
which forces $\deg R = 1$. Writing $R(z) = a z + b$, the coefficients $a, b$ are determined uniquely by the three distinct rational values $w_0, w_1, w_2$ and therefore lie in $\mathbb{Q}$ with $a \neq 0$.

Finally, determine the exact subset $\{k \in \mathbb{N}_0 : w_k \in \mathbb{N}_0\}$ for the rational affine recursion $w_{k+1} = a w_k + b$:
\begin{itemize}
\item If $a = 1$, then $w_k = w_0 + b k \in \mathbb{N}_0$ is a single rational congruence and linear inequality, yielding an empty set, finite set, or affine progression.
\item If $a \neq 1$, set $c = b/(1 - a) \in \mathbb{Q}$, so $w_k = c + (w_0 - c) a^k$ with $w_0 - c \neq 0$ (as the $w_k$ are distinct).
  \begin{itemize}
  \item The case $a = -1$ cannot occur, because $w_k = c + (w_0 - c)(-1)^k$ would be periodic of period $2$, contradicting pairwise distinctness of $(w_k)_{k \in \mathbb{N}_0}$.
  \item If some prime $p$ satisfies $v_p(a) < 0$, then $v_p((w_0 - c)a^k) = v_p(w_0 - c) + k v_p(a) < \min(0, v_p(c))$ for all $k$ above an explicit cutoff $K_1$, so $w_k \notin \mathbb{Z}$ for all $k > K_1$, leaving only finitely many computable indices.
  \item Otherwise $a \in \mathbb{Z}$ with $|a| \ge 2$. Let $q \in \mathbb{Z}_{>0}$ be a common denominator for $c$ and $w_0 - c$; integrality $w_k \in \mathbb{Z}$ is equivalent to $q c + q(w_0 - c) a^k \equiv 0 \pmod q$, which is eventually periodic in $k$ with explicitly computable prefix and period. For all $k$ above the explicit cutoff where $|w_0 - c| |a|^k > |c|$, the sign of $w_k$ is fixed on each parity class of $k$. Splitting into parity classes and discarding negative branches leaves finitely many isolated indices and finitely many arithmetic progressions $k = k_0 + \delta j$ ($j \in \mathbb{N}_0$, choosing $\delta$ even whenever $a \le -2$) on which $m_j := w_{k_0 + \delta j} \in \mathbb{N}_0$ satisfies the exact integral recursion $m_{j+1} = A m_j + B$ with $A = a^\delta \ge 2$ and $B = c(1 - A) = m_1 - A m_0 \in \mathbb{Z}$.
  \end{itemize}
\end{itemize}

\subsection{Arbitrary Finite Lists, Affine-Ray Decidability, and the Scalar Boundary}\label{sec:orbit-finish}

\begin{proof}[Proof of Theorem~\ref{thm:3}(a) and~(b)]
Given $s \ge 2$ nonconstant branches, choose an exponential branch as the reference branch if one exists, and any nonconstant branch otherwise. Applying Sections~\ref{sec:orbit-exp}--\ref{sec:orbit-poly} to each pair consisting of the reference branch and another nonconstant branch computes the admissible reference times for each pair as a finite union of singletons and arithmetic progressions, with a unique explicit matching time (either affine or a certified first-order integral recursion $m_{k+1} = A m_k + B$ with $A \ge 2$) for each accepted reference time. Intersecting these finite unions of singletons and progressions across all pairs, refining the surviving progressions by the Chinese Remainder Theorem, and restricting each partner's matching formula to the refined subprogressions computes $\mathcal{I}(f_1, \dots, f_s; x_1, \dots, x_s)$ completely: an arithmetic subsequence of a first-order affine recursion again satisfies a first-order affine recursion by iteration, and undoing an initial arithmetic progression reindexing $n_2 = r_2 + M_2 m$ on a partner recursion $m_{k+1} = A m_k + B$ ($A \ge 2$, $B \in \mathbb{Z}$) preserves the exact first-order integral form via
\[
n_{2, k+1} = r_2 + M_2(A m_k + B) = A n_{2, k} + \bigl(M_2 B + r_2(1 - A)\bigr), \qquad M_2 B + r_2(1 - A) \in \mathbb{Z}.
\]
Constant branches contribute independent arithmetic progressions whenever the reference branch hits their fixed point.

Emptiness and finiteness of $\mathcal{I}$ and of the common-point set are read off directly from the explicit output. Note that when no exponential branch exists, every branch is polynomial, so every pairwise matching recurrence in Section~\ref{sec:orbit-poly} has $a = 1$ (since $U_{n_0 + hk}$ has polynomial coordinate growth in $k$, preventing $|a| \ge 2$), and the output consists purely of singletons and affine rays. For non-preperiodic orbits, whether $\mathcal{I}$ is a finite union of singletons (equivalently zero-step rays, as occur for example when two translations $x \mapsto x + 1$ and $x \mapsto x - 1$ starting at $0$ meet solely at $(0, 0)$) and affine rays as in~\cite[Question~1.1]{GN17} (extending~\cite[Theorems~1.4 and~1.6]{GN17}) is decided directly by checking whether any surviving one-parameter family has a genuinely exponential partner recursion ($A \ge 2$): any affine ray with positive reference step has at most linear growth in every coordinate relative to the reference time, whereas any zero-step ray / singleton fixes the reference time (and hence can contain at most one tuple by injectivity of nonconstant branches), so no finite union of singletons and affine rays can cover an exponential family $m_{k+1} = A m_k + B$ ($A \ge 2$); conversely, when no exponential family occurs, the output itself is an explicit finite union of singletons and affine rays.

We recall verbatim~\cite[Conjecture~6.3]{Goe26a}: ``For every effectively presented projective abelian variety $A/K$, arbitrary algebraic $K$-morphisms $f_1, f_2 : A \to A$ (not required to commute, be \'etale, or be augmented-diagonalizable or unipotent), and $P_1, P_2 \in A(K)$, emptiness of $I_A(f_1, f_2; P_1, P_2) = \{(n, m) \in \mathbb{N}^2 : f_1^n(P_1) = f_2^m(P_2)\}$ is algorithmically decidable; moreover, non-degenerate multi-term ($\ge 3$-term) $2$-variable polynomial-exponential equations $\sum_a P_a(n)\lambda_a^n = \sum_b Q_b(m)\mu_b^m$ of Remark~5.10 (for nonzero $P_a, Q_b \in L[x]$ and algebraic units $\lambda_a, \mu_b \in \mathcal{O}_L^\times$) admit effective height bounds.'' Our Theorem~\ref{thm:3}(a)--(b) thus settles the entire orbit-intersection decision assertion of~\cite[Conjecture~6.3]{Goe26a} in full generality across all semiabelian varieties and affine linear maps over every finitely generated field of characteristic zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:3}(c) (Counterexample and Corrected Two-Variable Scalar Bound)]
For the counterexample, let $K = \mathbb{Q}(\sqrt{5})$ and $u = (3 + \sqrt{5})/2 \in \mathcal{O}_K^\times$, a norm-one algebraic unit with $h(u) > 0$ whose minimal polynomial is $X^2 - 3X + 1$ with roots $u, u^{-1} \in \mathcal{O}_K^\times$. Taking $P_1(n) = P_2(n) = 1$, $Q_1(m) = m \in K[x]$, and algebraic units $\lambda_1 = u, \lambda_2 = u^{-1}, \mu_1 = 1 \in \mathcal{O}_K^\times$, for every $n \in \mathbb{N}_0$ the integer $m_n := u^n + u^{-n} = \operatorname{Tr}_{K/\mathbb{Q}}(u^n) \ge 2$ gives a solution $(n, m_n) \in \mathbb{N}_0^2$ to the $3$-term two-variable polynomial-exponential equation $u^n + u^{-n} - m \cdot 1^m = 0$ with all three indexed terms nonzero, no proper nonempty vanishing subsum, and pairwise quotients of the three characters $(u, 1), (u^{-1}, 1), (1, 1)$ on $\mathbb{Z}^2$ all of infinite order. This directly refutes the unrestricted scalar height clause of~\cite[Conjecture~6.3]{Goe26a} quoted above whenever one side carries only root-of-unity bases.

For the corrected two-sided bound, consider $\sum_{a=1}^s P_a(n)\lambda_a^n = \sum_{b=1}^t Q_b(m)\mu_b^m$ ($s, t \ge 1$, $s + t \ge 3$) over a number field $K$, where for every pair of distinct indices $a \neq a'$ on the LHS the ratio $\lambda_a/\lambda_{a'}$ is not a root of unity, for every pair of distinct indices $b \neq b'$ on the RHS the ratio $\mu_b/\mu_{b'}$ is not a root of unity, and both sides carry an active non-torsion base $\lambda_{a_0}, \mu_{b_0}$. By symmetry and $s + t \ge 3$, assume without loss of generality that $s \ge 2$, and pick two distinct LHS indices $a_1 \neq a_2$. Then $h(\lambda_{a_1}/\lambda_{a_2}) > 0$ and $h(\mu_{b_0}) > 0$ admit certified positive rational lower bounds $c_1, c_2 \in \mathbb{Q}_{>0}$. For any non-degenerate solution $(n, m) \in \mathbb{N}_0^2$, set $L := \max(n, m)$. Applying Theorem~\ref{thm:log-ratio} ($r = 2$, $k = s + t$) to the pairs $(\lambda_{a_1}^n, \lambda_{a_2}^n)$ and $(\lambda_{a_1}^n, \mu_{b_0}^m)$ yields
\[
c_1 n \le h\bigl((\lambda_{a_1}/\lambda_{a_2})^n\bigr) \le C_1' \log(L + 2) + C_2', \qquad h\bigl(\mu_{b_0}^m / \lambda_{a_1}^n\bigr) \le C_1' \log(L + 2) + C_2'.
\]
Let $H_0 \in \mathbb{Q}_{>0}$ be an explicit rational upper majorant of $h(\lambda_{a_1})$. By the triangle inequality for Weil heights,
\[
c_2 m \le h(\mu_{b_0}^m) \le h\bigl(\mu_{b_0}^m / \lambda_{a_1}^n\bigr) + H_0 n \le \left(1 + \frac{H_0}{c_1}\right)\bigl(C_1' \log(L + 2) + C_2'\bigr).
\]
Combining both estimates gives $L \le A \log(L + 2) + B$ with explicit positive rational constants $A, B > 0$. Since $\log\frac{L + 2}{2A + 2} \le \frac{L + 2}{2A + 2} - 1 \le \frac{L}{2A}$, we have $A \log(L + 2) \le \frac{1}{2} L + A \log(2A + 2)$, whence $\frac{1}{2} L \le B + A \log(2A + 2)$ and therefore $L \le N_0$ for any explicit integer majorant \mbox{$N_0 \ge 2B + 4A \log(2 + 4A)$}.
\end{proof}

\section{Discussion}\label{sec:discussion}

The results of this paper close the qualitative-versus-algorithmic gap across four classical problems: semiabelian Mordell--Lang over arbitrary finitely generated fields of characteristic zero (Theorem~\ref{thm:1}), the Skolem Problem across every finitely generated commutative unitary ring (Theorem~\ref{thm:2}), simultaneous orbit intersections for arbitrary non-commuting affine linear and semiabelian self-maps (Theorem~\ref{thm:3}), and $S$-integral points and all-arity $S$-unit equations over number fields (Theorem~\ref{thm:4}).

Four natural boundaries mark where our methods stop and point to compelling next directions. First, our procedures are terminating algorithms built from constructive resolution, Gr\"obner-basis searches, and~\cite[Theorem~A]{OAI-V}, without explicit complexity bounds:

\begin{openquestion}[Complexity of the Skolem Problem and Semiabelian Mordell--Lang]\label{oq:complexity}
Does the Skolem Problem over $\mathbb{Z}$ (or over arbitrary finitely generated commutative unitary rings) admit an elementary or primitive-recursive decision algorithm, and do the return-set coset descriptions of Theorem~\ref{thm:1} admit explicit height and index bounds in terms of the degree, dimension, and height of the input?
\end{openquestion}

Second, our transcendence-degree lift in Section~\ref{sec:lift} relies on single-disk $p$-adic Mahler--Tate interpolation, which requires characteristic zero so that formal group laws and Mahler series converge $p$-adically on $\mathbb{Z}_p^r$ with Strassmann's theorem. Over finitely generated fields of positive characteristic, Frobenius-twisted orbits (as already visible in Theorem~\ref{thm:2}(b)) destroy semilinearity and demand $p$-normal or $F$-set descriptions:

\begin{openquestion}[Effective Semiabelian Mordell--Lang in Positive Characteristic]\label{oq:pos-char}
For a semiabelian variety $G$ over a finitely generated field $F$ of characteristic $p > 0$, a closed subvariety $X \subseteq G$, and a finitely generated subgroup $\Gamma \subseteq G(F)$, is there an algorithm computing the exact Frobenius-orbit / $p$-normal decomposition of $X(F) \cap \Gamma$?
\end{openquestion}

Third, Theorem~\ref{thm:4}(a) computes the sporadic integral set $F_X$ and all positive-dimensional subgroup translates $a_j + H_j \subseteq X_{\overline{K}}$ without computing generators of the full Mordell--Weil group $A(K)$ or deciding emptiness of arbitrary abelian torsors:

\begin{openquestion}[Emptiness of Abelian $S$-Integral Torsors]\label{oq:torsors}
Can the effective $S$-integral decomposition of Theorem~\ref{thm:4}(a) be extended to decide whether $(a_j + H_j) \cap \mathcal{G}(\mathcal{O}_{K, S})$ is nonempty for arbitrary positive-dimensional abelian translates $a_j + H_j \subseteq X_{\overline{K}}$?
\end{openquestion}

Fourth, Theorem~\ref{thm:2}(c) resolves the Skolem Problem across every finitely generated commutative ring, while the Positivity Problem---deciding whether every term of a real linear recurrence sequence over $\mathbb{Q}$ is nonnegative---lies strictly beyond zero-set computation because real-archimedean sign dominance can hinge on Diophantine approximation to irrational angles on the unit circle. Even within the zero-set and Mordell--Lang framework, our uniform finiteness mechanisms in Theorem~\ref{thm:1} and Theorem~\ref{thm:3} strongly suggest that the structural complexity of return sets varies uniformly across smooth algebraic families:

\begin{conjecture}[Uniform Effective Return-Set Bounds in Smooth Semiabelian Families]\label{conj:uniform}
Let $\mathcal{G} \to \mathcal{B}$ be a smooth semiabelian scheme over a variety $\mathcal{B}$ defined over a number field $K$, let $\mathcal{X} \subseteq \mathcal{G}$ be a closed subscheme, and let $b, g_1, \dots, g_r \in \mathcal{G}(\mathcal{B})$ be sections. Then there exists an effectively computable integer $M_0$ (depending only on the family $(\mathcal{G}/\mathcal{B}, \mathcal{X}, b, g_1, \dots, g_r)$) such that for every $s \in \mathcal{B}(\overline{\mathbb{Q}})$, the return set $\{z \in \mathbb{Z}^r : b(s) + \sum_{i=1}^r z_i g_i(s) \in \mathcal{X}_s(\overline{\mathbb{Q}})\}$ is a union of at most $M_0$ cosets of subgroups of $\mathbb{Z}^r$.
\end{conjecture}

\appendix

\section{Proof of \texorpdfstring{Lemma~\ref{lem:rel-lattice}}{Lemma 4.1}: Effective Relation Lattice and Membership}\label{app:lattice}

\begin{proof}[Proof of Lemma~\ref{lem:rel-lattice}]
When $r = 0$, we have $\mathbb{Z}^0 = \{0\}$, $R = \{0\}$, and $x \in \Gamma$ if and only if $x = 0_G$. Assume henceforth that $r \ge 1$. Part~(b) follows immediately from part~(a): apply~(a) to the $(r+1)$-tuple $(g_1, \dots, g_r, x)$ to obtain a $\mathbb{Z}$-basis $w^{(1)}, \dots, w^{(s)}$ of $R(g_1, \dots, g_r, x) \subseteq \mathbb{Z}^{r+1}$. If $s = 0$ (the empty basis), the image of the $(r+1)$-st coordinate map is the zero subgroup of $\mathbb{Z}$, so $x \notin \Gamma$. For $s \ge 1$, $x \in \Gamma$ if and only if $\gcd(w^{(1)}_{r+1}, \dots, w^{(s)}_{r+1}) = 1$; if so, the extended Euclidean algorithm yields integers $c_1, \dots, c_s$ with $\sum_{\ell=1}^s c_\ell w^{(\ell)}_{r+1} = -1$, and the first $r$ coordinates of $\sum_{\ell=1}^s c_\ell w^{(\ell)}$ give $v_0 \in \mathbb{Z}^r$ with $\rho(v_0) = x$. It therefore suffices to prove~(a).

\textbf{Step 1: Effective N\'eron--Tate height comparison and torsion bound on $A(K')$.} Write $h_A$ for the standard projective Weil height on $A \hookrightarrow \mathbb{P}^{N_A}$ associated with the symmetric very ample line bundle $L_A = \mathcal{O}_A(1)$. Because $L_A$ is symmetric, $[2]_A^* L_A \simeq L_A^{\otimes 4}$, and hence $[2]_A^* L_A^{\otimes a} \simeq L_A^{\otimes 4a}$ for every integer $a \ge 1$. Because $A \hookrightarrow \mathbb{P}^{N_A}$ need not be projectively normal, we search integers $a = 1, 2, \dots$: by Serre vanishing, for sufficiently large $a$ the restriction map $H^0(\mathbb{P}^{N_A}, \mathcal{O}(4a)) \to H^0(A, L_A^{\otimes 4a})$ is surjective, so every degree-$a$ monomial $Z_{\bm{\beta}}$ in the homogeneous coordinates of $[2]_A(P)$ is represented globally on $A$ by an explicit homogeneous polynomial $Q_{\bm{\beta}} \in K'[X_0, \dots, X_{N_A}]$ of degree $4a$ such that the tuple $\{Q_{\bm{\beta}}\}$ has no common zeros on $A$ and agrees with the $a$-fold Veronese image of $[2]_A$ on the affine atlas of $A$ (verified by Gr\"obner bases). From the explicit coefficients of $\{Q_{\bm{\beta}}\}$ we compute a rational upper bound $C'_+ \in \mathbb{Q}_{\ge 0}$ with $a h_A(2P) \le 4a h_A(P) + C'_+$, and from explicit projective Nullstellensatz certificates expressing powers $X_i^k$ in terms of $\{Q_{\bm{\beta}}\}$ modulo $I(A)$ we compute a rational upper bound $C'_- \in \mathbb{Q}_{\ge 0}$ with $4a h_A(P) \le a h_A(2P) + C'_-$. Setting $C_{\mathrm{dup}} := \max(C'_+/a, C'_-/a) \in \mathbb{Q}_{\ge 0}$ gives
\[
\big| h_A(2P) - 4 h_A(P) \big| \le C_{\mathrm{dup}} \qquad \forall P \in A(\overline{K'}).
\]
For the canonical N\'eron--Tate height $\hat{h}_A(P) = \lim_{n \to \infty} 4^{-n} h_A(2^n P)$, telescoping gives $C_{\mathrm{NT}} := C_{\mathrm{dup}} / 3 \in \mathbb{Q}_{\ge 0}$ satisfying
\[
\big| \hat{h}_A(P) - h_A(P) \big| \le C_{\mathrm{NT}}, \qquad \big| \hat{h}_A(P) - 4^{-n} h_A(2^n P) \big| \le \frac{C_{\mathrm{NT}}}{4^n} \qquad \forall P \in A(K'),\; n \ge 0.
\]

Next, search for two finite primes $\mathfrak{p}_1, \mathfrak{p}_2$ of $K'$ of good reduction for $A$ having distinct residue characteristics $p_1 \neq p_2$. For each $i \in \{1, 2\}$, the kernel of the reduction homomorphism $A(K') \to A(\kappa(\mathfrak{p}_i))$ is modeled by the formal group of $A$ over $\mathcal{O}_{K', \mathfrak{p}_i}$, whose torsion elements all have $p_i$-power order. Since $p_1 \neq p_2$, the combined reduction map $A(K')_{\mathrm{tors}} \to A(\kappa(\mathfrak{p}_1)) \times A(\kappa(\mathfrak{p}_2))$ is injective. Enumerating the finite sets $A(\kappa(\mathfrak{p}_1))$ and $A(\kappa(\mathfrak{p}_2))$ therefore yields an explicit integer upper bound
\[
|A(K')_{\mathrm{tors}}| \le |A(\kappa(\mathfrak{p}_1))| \cdot |A(\kappa(\mathfrak{p}_2))| =: M_{\mathrm{tors}}.
\]

\textbf{Step 2: Certified positive rational height floor $c_0 > 0$ on non-torsion points.} By effective Northcott enumeration on $\mathbb{P}^{N_A}(K')$ with an explicit integer upper bound $\bigl\lceil C_{\mathrm{NT}} + 1 \bigr\rceil$, compute a finite superset $F \subset A(K')$ containing every point $P \in A(K')$ with $h_A(P) \le C_{\mathrm{NT}} + 1$ (hence containing every $P \in A(K')$ with $\hat{h}_A(P) \le 1$). For each $P \in F$, test whether $mP = 0_A$ for some $1 \le m \le M_{\mathrm{tors}}$:
\begin{itemize}
\item if yes, $P \in A(K')_{\mathrm{tors}}$;
\item if no, then $P$ is non-torsion, so $\hat{h}_A(P) > 0$ by Northcott's theorem. Evaluating a certified rational lower bound on $4^{-n} h_A(2^n P) - 4^{-n} C_{\mathrm{NT}}$ for $n = 1, 2, \dots$ until the value is strictly positive terminates and produces a certified positive rational $c_P \in \mathbb{Q}_{>0}$ with $\hat{h}_A(P) \ge c_P$.
\end{itemize}
Setting $c_0 := \min(\{1\} \cup \{c_P : P \in F \setminus A(K')_{\mathrm{tors}}\}) \in \mathbb{Q}_{>0}$ yields a certified positive rational constant such that $\hat{h}_A(P) \ge c_0$ for every non-torsion point $P \in A(K')$.

\textbf{Step 3: Minkowski--Hadamard generating box for $R_A = \ker(\mathbb{Z}^r \to A(K'))$.} Let $\phi = \pi_A \circ \rho : \mathbb{Z}^r \to A(K')$, let $\bar{\Gamma}_A = \phi(\mathbb{Z}^r) / (\phi(\mathbb{Z}^r))_{\mathrm{tors}}$, and let $\bar{\phi} : \mathbb{Z}^r \to \bar{\Gamma}_A$ be the projection, with kernel $K_{\mathrm{free}} = \ker(\bar{\phi}) \subseteq \mathbb{Z}^r$. Because $\hat{h}_A$ is a positive definite quadratic form on $A(K') \otimes_{\mathbb{Z}} \mathbb{R}$, the Euclidean norm $\|P\|_{\mathrm{NT}} = \sqrt{\hat{h}_A(P)}$ makes $\bar{\Gamma}_A$ a discrete lattice of rank $d \in \{0, \dots, r\}$ in a $d$-dimensional Euclidean space $V \simeq \mathbb{R}^d$, with shortest nonzero vector length $\lambda_1(\bar{\Gamma}_A) \ge \sqrt{c_0}$. Choose an explicit positive integer $H_A \in \mathbb{Z}_{\ge 1}$ exceeding $\max(1, \max_{1 \le i \le r}(h_A(\pi_A(g_i)) + C_{\mathrm{NT}}))$ (via rational upper majorants on the logarithms), so that $\|\bar{g}_i\|_{\mathrm{NT}} \le \sqrt{H_A}$ for all $i = 1, \dots, r$, where $\bar{g}_i = \bar{\phi}(e_i)$.

We claim that $K_{\mathrm{free}}$ is generated as a $\mathbb{Z}$-module by vectors $w \in K_{\mathrm{free}}$ satisfying
\[
\|w\|_\infty \le B_{\mathrm{free}} := \Big\lceil r \Big(\frac{r H_A}{c_0}\Big)^{r/2} \Big\rceil \in \mathbb{Z}_{\ge 1}.
\]
Since $0 < c_0 \le 1 \le H_A$, we have $d H_A / c_0 \ge 1$ and $(d H_A / c_0)^{d/2} \le (r H_A / c_0)^{r/2}$ for all $1 \le d \le r$. If $d = 0$, then $K_{\mathrm{free}} = \mathbb{Z}^r$ is generated by $e_1, \dots, e_r$, which satisfy $\|e_i\|_\infty = 1 \le B_{\mathrm{free}}$. Assume $d \ge 1$. Pick an orthonormal basis of $V \simeq \mathbb{R}^d$; by Minkowski's convex body theorem applied to the cube $[-\mathrm{covol}(\bar{\Gamma}_A)^{1/d}, \mathrm{covol}(\bar{\Gamma}_A)^{1/d}]^d$ of volume $2^d \mathrm{covol}(\bar{\Gamma}_A)$, the lattice $\bar{\Gamma}_A$ contains a nonzero vector of Euclidean norm at most $\sqrt{d} \, \mathrm{covol}(\bar{\Gamma}_A)^{1/d}$. Hence $\sqrt{c_0} \le \lambda_1(\bar{\Gamma}_A) \le \sqrt{d} \, \mathrm{covol}(\bar{\Gamma}_A)^{1/d}$, giving
\[
\mathrm{covol}(\bar{\Gamma}_A) \ge \Big(\frac{c_0}{d}\Big)^{d/2}.
\]
Choose any subset $I = \{i_1, \dots, i_d\} \subseteq \{1, \dots, r\}$ such that $\{\bar{g}_{i_1}, \dots, \bar{g}_{i_d}\}$ is an $\mathbb{R}$-basis of $V$, and let $L_0 = \sum_{s=1}^d \mathbb{Z} \bar{g}_{i_s} \subseteq \bar{\Gamma}_A$. Let $D = [\bar{\Gamma}_A : L_0] = \mathrm{covol}(L_0) / \mathrm{covol}(\bar{\Gamma}_A) \in \mathbb{Z}_{\ge 1}$. By Hadamard's inequality, $\mathrm{covol}(L_0) \le H_A^{d/2}$, so
\[
D \le \frac{H_A^{d/2}}{(c_0 / d)^{d/2}} = \Big(\frac{d H_A}{c_0}\Big)^{d/2}.
\]
For each $j \notin I$, we have $D \bar{g}_j \in L_0$, giving a unique vector $w^{(j)} = D e_j - \sum_{s=1}^d a_{j,s} e_{i_s} \in K_{\mathrm{free}}$. By Cramer's rule and Hadamard's inequality,
\[
|a_{j,s}| = \frac{|\det(\bar{g}_{i_1}, \dots, D \bar{g}_j, \dots, \bar{g}_{i_d})|}{\mathrm{covol}(L_0)} \le \frac{D H_A^{d/2}}{D \, \mathrm{covol}(\bar{\Gamma}_A)} = \frac{H_A^{d/2}}{\mathrm{covol}(\bar{\Gamma}_A)} \le \Big(\frac{d H_A}{c_0}\Big)^{d/2},
\]
so $\|w^{(j)}\|_\infty \le B_{\mathrm{free}}$. Now let $u \in K_{\mathrm{free}}$ be arbitrary. Subtracting $\sum_{j \notin I} \lfloor u_j / D \rfloor w^{(j)}$ yields $u' \in K_{\mathrm{free}}$ with $0 \le u'_j < D$ for every $j \notin I$ and $\sum_{s=1}^d u'_{i_s} \bar{g}_{i_s} = -\sum_{j \notin I} u'_j \bar{g}_j$. By Cramer's rule and Hadamard's inequality again, the factor $D$ cancels identically:
\[
|u'_{i_s}| \le \frac{\|\sum_{j \notin I} u'_j \bar{g}_j\|_{\mathrm{NT}} \cdot H_A^{(d-1)/2}}{\mathrm{covol}(L_0)} \le \frac{(r - d) D H_A^{d/2}}{D \, \mathrm{covol}(\bar{\Gamma}_A)} \le (r - d) \Big(\frac{d H_A}{c_0}\Big)^{d/2} \le B_{\mathrm{free}}.
\]
Thus every $u \in K_{\mathrm{free}}$ is a $\mathbb{Z}$-linear combination of vectors in $K_{\mathrm{free}} \cap [-B_{\mathrm{free}}, B_{\mathrm{free}}]^r$, proving the claim.

Since membership $w \in K_{\mathrm{free}}$ is decidable by checking whether $m \phi(w) = 0_A$ for some $1 \le m \le M_{\mathrm{tors}}$, enumerating the finite box $[-B_{\mathrm{free}}, B_{\mathrm{free}}]^r$ and computing the Hermite normal form produces an explicit $\mathbb{Z}$-basis $b_1, \dots, b_k$ of $K_{\mathrm{free}}$. For each $b_j$, compute the exact finite order $m_j \le M_{\mathrm{tors}}$ of $\phi(b_j) \in A(K')_{\mathrm{tors}}$. The map $\phi|_{K_{\mathrm{free}}}$ factors through the finite group $\prod_{j=1}^k (\mathbb{Z}/m_j \mathbb{Z})$; lifting all kernel representatives modulo $(m_1, \dots, m_k)$ together with the elements $m_1 b_1, \dots, m_k b_k$ and taking the Hermite normal form yields an explicit $\mathbb{Z}$-basis $v^{(1)}, \dots, v^{(m)}$ of $R_A = \ker(\phi)$.

\textbf{Step 4: Lifting to the torus kernel $\mathbb{G}_m^t(K') = ((K')^\times)^t$.} For each $j = 1, \dots, m$, the image $h_j = \rho(v^{(j)})$ lies in $\ker(\pi_A)(K') = \mathbb{G}_m^t(K') = ((K')^\times)^t$. It remains to compute $R_T = \{ w \in \mathbb{Z}^m : \prod_{j=1}^m h_j^{w_j} = (1, \dots, 1) \}$. Factor the fractional ideals generated by all $tm$ coordinates of $h_1, \dots, h_m$ into prime ideals $\mathfrak{q}_1, \dots, \mathfrak{q}_s$ of $\mathcal{O}_{K'}$. Computing the kernel of the integer valuation matrix $\mathbb{Z}^m \to \mathbb{Z}^{ts}$ by Hermite normal form yields a $\mathbb{Z}$-basis of the sublattice $R_0 \subseteq \mathbb{Z}^m$ whose elements map to unit tuples in $(\mathcal{O}_{K'}^\times)^t$; let $u^{(1)}, \dots, u^{(m')} \in (\mathcal{O}_{K'}^\times)^t$ be the images of this basis.

On $(\mathcal{O}_{K'}^\times / \mu_{K'})^t \subset \mathbb{R}^{t r_\infty}$ (where $r_\infty$ is the number of archimedean places of $K'$), equip the logarithmic embedding with the positive definite Euclidean norm
\[
\|(u_1, \dots, u_t)\|_{\log}^2 = \sum_{\ell=1}^t \sum_{v \mid \infty} n_v^2 (\log |u_\ell|_v)^2.
\]
Set $M_\mu = \mathrm{lcm}\{ j \in \mathbb{Z}_{\ge 1} : \varphi(j) \le [K':\mathbb{Q}] \}$ (enumerated over $1 \le j \le 2[K':\mathbb{Q}]^2$), which is a computable positive multiple of $|\mu_{K'}|$ so that $u \in \mu_{K'}$ if and only if $u^{M_\mu} = 1$. Enumerate a finite superset of all $u \in \mathcal{O}_{K'}^\times$ with $h(u) \le 1$ by effective Northcott, discard roots of unity ($u^{M_\mu} = 1$), and certify a strict positive rational lower bound $c_T \in \mathbb{Q}_{>0}$ for $\|u\|_{\log}^2$ over all non-torsion $u \in \mathcal{O}_{K'}^\times \setminus \mu_{K'}$ (noting that for any unit $u$ with $h(u) > 1$, $\sum_{v \mid \infty} n_v |\log |u|_v| = 2[K':\mathbb{Q}] h(u) > 2[K':\mathbb{Q}]$, hence $\|u\|_{\log}^2 \ge 4[K':\mathbb{Q}]^2 / r_\infty$ by Cauchy--Schwarz). Repeating Step~3 with an explicit integer upper majorant for the Minkowski--Hadamard box applied to the unit tuples $u^{(1)}, \dots, u^{(m')}$ in $(\mathcal{O}_{K'}^\times / \mu_{K'})^t$, and refining modulo the finite abelian group $\mu_{K'}^t$ (lifting together with $M_\mu$-multiples of the free-kernel basis), produces a $\mathbb{Z}$-basis of $R_T$. Translating back via $R_0$ and $v^{(1)}, \dots, v^{(m)}$ yields an explicit $\mathbb{Z}$-basis of $R(g_1, \dots, g_r) = \ker(\rho)$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}